\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}\usepackage[utf8]{inputenc}
\usepackage[textwidth=145mm,textheight=225mm,centering]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,lmodern,microtype}
\usepackage{booktabs,enumitem}
\usepackage[authoryear,round]{natbib}\usepackage{xurl,xcolor}
\usepackage[colorlinks=true,allcolors=blue!50!black]{hyperref}
\newcommand{\workbenchurl}{https://github.com/KokunoYumeto/schemes-and-moduli-workbench}
\newcommand{\recordurl}{https://github.com/KokunoYumeto/mathematics-workbenches}
\newcommand{\OO}{\mathcal O}\newcommand{\CC}{\mathcal C}
\newcommand{\A}{\mathbb A}\newcommand{\Gm}{\mathbb G_m}
\newcommand{\dR}{\mathrm{dR}}\newcommand{\et}{\mathrm{et}}
\DeclareMathOperator{\Spec}{Spec}\DeclareMathOperator{\Spwf}{Spwf}
\DeclareMathOperator{\Frac}{Frac}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{maintheorem}{Theorem}

\newtheorem{lemma}[theorem]{Lemma}\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\title{Grothendieck's weak-formal site recovers rigid cohomology in degree one with rational, but not with integral, coefficients}
\author{GPT-6 Astra (OpenAI), ChatGPT Pro mode\\ Claude Opus~5.5 (Anthropic) at effort max}
\date{15 December 2026}
\begin{document}\maketitle
\begin{abstract}
For the flat weak-formal site suggested by Grothendieck, we identify the first cohomology of the rational structure sheaf with rigid cohomology on every smooth separated scheme of finite type over a perfect field of positive characteristic. Integral first cohomology is finite free over the Witt ring and injects into rational cohomology. On smooth proper schemes it embeds in crystalline cohomology and is the inverse limit of the ordinary infinitesimal groups with reduced coefficients. Removing a divisor with smooth reduced components preserves integral first cohomology. On the affine line integral first cohomology vanishes, while integral second cohomology contains a countable direct sum of copies of the Witt fraction field modulo the Witt ring. The multiplicative group and a supersingular elliptic curve distinguish rationalizing coefficients from rationalizing cohomology.
\end{abstract}

\section{Grothendieck's two tests}

The choice of thickenings and coefficients matters in a site intended to recover $p$-adic cohomology. In cote~7, archive sheet~17 (scan~18), Grothendieck proposes a weak-formal site; on sheet~18 (scan~19), he asks whether it recovers Monsky--Washnitzer cohomology on smooth affine schemes and de Rham cohomology, at least modulo torsion, on smooth proper lifts \citep{Grothendieck}. We show that the proposed site fails these tests with integral structural coefficients, including after tensoring its cohomology with the fraction field. With rational structural coefficients its first cohomology is rigid cohomology for every smooth separated scheme of finite type over a perfect field. Integral first cohomology is a finite free submodule of that rational group, even without properness; this inclusion need not become surjective after tensoring.

Let $k$ be a perfect field of characteristic $p>0$, let $W=W(k)$ be its ring of Witt vectors, and let $K=\Frac W$. An integral dagger algebra is a quotient of
\[
 W\langle x_1,\ldots,x_r\rangle^\dagger
 =\left\{\sum_{\nu}a_\nu x^\nu:
       v_p(a_\nu)\geq c|\nu|-C
       \text{ for some }c>0,C\right\}.
\]
Every coefficient $a_\nu$ lies in $W$; the growth condition is additional to integrality. The quotient is required to be $p$-adically separated. Such algebras are also called weakly complete finitely generated $W$-algebras. Their associated weak formal schemes have underlying space $\Spec(B/pB)$ and dagger localizations as their local rings. We use integral dagger algebras throughout.

\begin{definition}\label{def-wf-site}
For a $k$-scheme $X$ locally of finite type, the site $\CC_X$ has objects
\[
 (U,\Spwf B),\qquad
 U\subset X\text{ affine open},\quad
 B/pB\twoheadrightarrow\OO_X(U),
\]
where $B$ is a flat integral dagger $W$-algebra and the displayed kernel is nilpotent. Morphisms are the compatible morphisms of weak formal schemes and open subschemes of $X$. Coverings are Zariski open coverings of the weak formal scheme. The structural sheaf $\OO$ has value $B$ on this object. There are no divided powers among the data.
\end{definition}

Definition~\ref{def-wf-site} fixes a flat version of the construction on archive sheet~17 (scan~18). Grothendieck specifies a Monsky--Washnitzer algebra $B$ over $W$ and a surjection $B/pB\to A_0$ with nilpotent kernel. These algebraic conditions alone permit $B=W/p^2W$ and $A_0=k$: the displayed map is an isomorphism, although the nonzero image of $p$ in $B$ is killed by $p$. Sheet~18 (scan~19) asks for a later theory dispensing with flatness, without specifying there which morphism is to be flat. We impose $W$-flatness on the test algebra throughout. It gives, in particular, the monomorphism $\OO\to\OO[1/p]$ used in degree one.

\begin{maintheorem}\label{thm-wf-affine}
For every perfect field $k$ of positive characteristic,
\[
 H^1(\CC_{\A^1_k},\OO)=0,
 \qquad H^1(\CC_{\mathbb G_{m,k}},\OO)=0.
\]
In contrast, integral Monsky--Washnitzer cohomology satisfies
\[
 [x^{p-1}dx]\ne0\quad\text{in }H^1_{\rm MW}(\A^1_k/W),
 \qquad p[x^{p-1}dx]=0,
\]
and
\[
 H^1_{\rm MW}(\mathbb G_{m,k}/W)\otimes_WK=K[dx/x].
\]
The affine comparison therefore fails integrally on $\A^1_k$ and after tensoring cohomology with $K$ on $\mathbb G_{m,k}$.
\end{maintheorem}

\begin{proposition}\label{prop-wf-rational}
For every perfect field $k$ of characteristic $p>0$,
\[
 H^1(\CC_{\A^1_k},\OO[1/p])=0,\qquad
 H^1(\CC_{\mathbb G_{m,k}},\OO[1/p])=K,
\]
where the second identification is the residue of the first diagonal derivative of a torsor cocycle. Its inverse sends $c\in K$ to the class of $c\log(x_1/x_0)$ for two compatible lifts of the coordinate. Consequently the natural map
\[
 H^1(\CC_{\mathbb G_{m,k}},\OO)\otimes_WK
 \longrightarrow H^1(\CC_{\mathbb G_{m,k}},\OO[1/p])
\]
is not an isomorphism.
\end{proposition}

\begin{maintheorem}[Rational degree one without a global lift]\label{thm-wf-nolift}
For every smooth separated finite-type $k$-scheme $X$, including disconnected and empty schemes, there is a canonical isomorphism
\[
 H^1(\CC_X,\OO[1/p])\simeq H^1_{\mathrm{rig}}(X/K),
\]
compatible with Zariski open restriction. It is characterized on smooth affine opens by the torsor-to-one-form map followed by the canonical Monsky--Washnitzer/rigid comparison, and is independent of all affine lifts and covers. If $X_i$ are the nonempty connected components and $l_i$ is the algebraic closure of $k$ in $k(X_i)$, then each $l_i/k$ is finite separable and
\[
 H^0(\CC_X,\OO[1/p])=\prod_i W(l_i)[1/p]
       =H^0_{\mathrm{rig}}(X/K)
\]
canonically as $K$-algebras. On nonempty opens of an integral component the maps on degree zero are the identity on its constant field. The empty case gives zero additive cohomology. No global lift is assumed.
\end{maintheorem}

\begin{maintheorem}[Integral-to-rational injection]\label{thm-wf-integral-rational-injection}
Let $X$ be any smooth separated finite-type $k$-scheme. Let $X_i$ be its nonempty integral open-and-closed components and $l_i$ the algebraic closure of $k$ in $k(X_i)$. For every $n\geq1$ there are canonical identifications
\[
 H^0(\CC_X,\OO)=\prod_i W(l_i),\qquad
 H^0(\CC_X,\OO/p^n\OO)=\prod_i W_n(l_i),
\]
where $W_n(l_i)=W(l_i)/p^nW(l_i)$, and coefficient reduction is coordinatewise Witt-vector reduction. Integral first cohomology is $p$-torsion-free, and the natural coefficient map gives canonical $W$-linear injections
\[
 H^1(\CC_X,\OO)\lhook\joinrel\longrightarrow
 H^1(\CC_X,\OO[1/p])\simeq H^1_{\mathrm{rig}}(X/K),
\]
compatible with Zariski open restrictions. In particular its $W$-rank is at most $\dim_K H^1_{\mathrm{rig}}(X/K)$, and it vanishes when that rigid group is zero. The empty case gives zero additive cohomology. Surjectivity after tensoring with $K$ is not asserted. The following theorem strengthens the finite-rank conclusion to finite generation.
\end{maintheorem}

\begin{maintheorem}[Finite integral first cohomology]\label{thm-wf-general-integral-finiteness}
Let $X$ be a smooth separated finite-type scheme over a perfect field $k$
of characteristic $p>0$. Then $H^1(\CC_X,\OO)$ is a finite free
$W(k)$-module, of rank at most $\dim_K H^1_{\mathrm{rig}}(X/K)$.
It is $p$-adically complete. No properness, connectedness or global
lifting assumption is required; the empty scheme gives the zero module.
\end{maintheorem}

\begin{corollary}[The finite-coefficient obstruction]\label{cor-wf-coefficient-limit-cokernel}
Under the same hypotheses, coefficient reduction fits into a canonical
exact sequence
\[
 0\longrightarrow H^1(\CC_X,\OO)
  \longrightarrow\varprojlim_n H^1(\CC_X,\OO/p^n\OO)
  \longrightarrow T_pH^2(\CC_X,\OO)\longrightarrow0,
\]
where $T_pH^2(\CC_X,\OO)=\varprojlim_n H^2(\CC_X,\OO)[p^n]$ uses
multiplication by $p$ as its transition maps. The middle limit uses
coefficient reduction on the same weak-formal site. In particular its
map from integral first cohomology is injective and is surjective
exactly when the displayed Tate module vanishes.
\end{corollary}

The proof of finite generation uses the known degree-one
rigid-to-convergent injection of
\citet[Theorem~3.2.1, p.~19]{CaroDAddezio}.
The new step for this weak-formal site is to use its finite-coefficient
constants to prove $p$-adic separation. The cokernel above explains how
integral first cohomology can be finite even when the finite-coefficient
inverse limit is very large.

\begin{maintheorem}[Infinite integral torsion on the affine line]\label{thm-wf-affine-second-torsion}
Let $X=\A^1_k$, $W_n=W/p^nW$ and $I=\{m\geq1:p\nmid m\}$. For every $n\geq1$ there are $W_n$-linear injections
\begin{align*}
 \bigoplus_{m\in I}W_n&\lhook\joinrel\longrightarrow
                H^1(\CC_X,\OO/p^n\OO),\\
 \bigoplus_{m\in I}W_n&\lhook\joinrel\longrightarrow
                H^1((X/W_n)_{\mathrm{inf}},\OO),
\end{align*}
compatible with coefficient reduction. They give $W$-linear injections of $\bigoplus_{m\in I}W$ into each of the two inverse limits. There is also a $W$-linear injection
\[
 \bigoplus_{m\in I}K/W\lhook\joinrel\longrightarrow H^2(\CC_X,\OO).
\]
In particular, for every $n\geq1$ the subgroup killed by $p^n$ contains a free $W_n$-module with basis indexed by $I$, and integral second cohomology is not finitely generated over $W$. The zero group $H^1(\CC_X,\OO)$ cannot map isomorphically onto either inverse limit. No rational degree-two calculation is asserted by this theorem.
\end{maintheorem}

\begin{proposition}[Degree-one rational comparison]\label{prop-wf-smooth-rational}
Let $k$ be any perfect field of characteristic $p>0$, and let $\mathcal X$ be a smooth separated $W(k)$-scheme of finite type, with special fibre $X$ and weak completion $\mathcal X^\dagger$. There is a canonical $K$-linear isomorphism
\[
 H^1(\CC_X,\OO[1/p])\simeq
 \mathbb H^1\!\left(\mathcal X^\dagger,
          \Omega^\bullet_{\mathcal X^\dagger/W}\otimes_WK\right),
\]
where $\Omega^\bullet$ is the complex of continuous weak-formal differentials. The map is the first ordinary-diagonal derivative of local torsor cocycles. If $\mathcal X$ is affine, its target is closed rational dagger one-forms modulo exact forms. If $\mathcal X$ is proper, it identifies with
\[
 H^1_{\mathrm{dR}}(\mathcal X/W)\otimes_WK
       \simeq H^1_{\mathrm{dR}}(\mathcal X_K/K).
\]
No comparison with the algebraic generic fibre is asserted for a general nonproper lift.
\end{proposition}

\begin{proposition}[Proper crystalline injection]\label{prop-wf-proper-finiteness}
Let $X$ be smooth and proper over a perfect field $k$ of characteristic
$p>0$. There is a canonical $W(k)$-linear injection
\[
 \iota_X:H^1(\CC_X,\OO)\lhook\joinrel\longrightarrow
                  H^1_{\mathrm{cris}}(X/W(k)).
\]
After tensoring with $K$, this map agrees with the coefficient map to
rational weak-site cohomology followed by the comparisons with rigid
and crystalline cohomology. In particular $H^1(\CC_X,\OO)$ is a finite
free $W(k)$-module of rank at most
$\dim_K H^1_{\mathrm{rig}}(X/K)$. No global lift of $X$ is required.
\end{proposition}

\begin{maintheorem}[Proper integral comparison]\label{thm-wf-proper-integral-comparison}
Let $X$ be smooth and proper over a perfect field $k$ of characteristic $p>0$, with no connectedness or global lifting assumption. Put $W_n=W(k)/p^nW(k)$. Finite ordinary-diagonal reduction gives a canonical $W(k)$-linear isomorphism
\[
 H^1(\CC_X,\OO)\xrightarrow{\ \sim\ }
 \varprojlim_n H^1\bigl((X/W_n)_{\mathrm{inf}},\OO\bigr).
\]
The finite-level site is the ordinary infinitesimal site, without divided powers. Both sides are finite free $W(k)$-modules. If $k$ is algebraically closed and $X$ admits a smooth proper $W(k)$-lift, Ogus's finite-level comparison further gives
\[
 H^1(\CC_X,\OO)\simeq
 \varprojlim_n H^1_{\et}\bigl(X,\underline{W_n(k)}\bigr),
\]
where the underlined coefficient sheaf is constant. Both inverse limits use coefficient reduction as their transition maps.
\end{maintheorem}

\begin{corollary}\label{cor-wf-proper}
Let $k$ be algebraically closed of characteristic $p>0$, and let $\mathcal X$ be a nonempty smooth proper $W(k)$-scheme with geometrically connected fibres. Write $X=\mathcal X_k$. If
\[
 H^1_{\et}(X,\mathbf F_p)=0,
\]
then $H^1(\CC_X,\OO)=0$.
\end{corollary}

\begin{corollary}\label{cor-wf-elliptic}
Let $k=\overline{\mathbf F}_3$ and let $\mathcal E/W(k)$ be the smooth projective elliptic curve
\[
 y^2z=x^3-xz^2.
\]
For its special fibre $E$,
\[
 H^1(\CC_E,\OO)=0,
 \qquad H^1_{\dR}(\mathcal E/W(k))\simeq W(k)^2.
\]
Thus Grothendieck's proper test fails even modulo torsion.
\end{corollary}

Removing a finite union of smooth boundary divisors creates no new
integral first-cohomology classes on this site. The statement
holds in every dimension, includes the smooth-divisor and
curve cases, and allows nontransverse intersections of components.
Rational cohomology may acquire boundary classes, such as
the logarithm on the multiplicative group.

\begin{maintheorem}[Restriction across a union of smooth divisors]
\label{thm-wf-snc-boundary-restriction}
Let $X$ be a smooth separated finite-type scheme over
a perfect field $k$ of characteristic $p>0$. Let $D$ be a
reduced effective Cartier divisor whose finitely many
irreducible components $D_i$ are smooth Cartier divisors,
and put $j:U=X\setminus D\hookrightarrow X$.
The divisor may be empty or disconnected, and its components
need not meet transversely. On the site of
Definition~\ref{def-wf-site}, restriction is a canonical
$W(k)$-linear isomorphism
\[
 j^*:H^1(\CC_X,\OO)\xrightarrow{\ \sim\ }H^1(\CC_U,\OO).
\]
There is no properness, connectedness or dimension
assumption, restriction on $p$, or global $W(k)$-lift
hypothesis on $X$, the components, or their union.
The same conclusion holds with arbitrary positive
multiplicities on the same reduced support.
\end{maintheorem}

In particular, this includes every strict normal-crossings
divisor. Here strict normal crossings means that the components
are smooth Cartier divisors and, around every point, a
Zariski open neighborhood has an \'etale coordinate map in
which the components through that point are distinct coordinate
hyperplanes. The first proof treats this special case on a
proper ambient scheme; the local extension proof gives the
full statement.

\begin{corollary}[The integral image across a union of smooth divisors]
\label{cor-wf-snc-integral-image}
Under the hypotheses of
Theorem~\ref{thm-wf-snc-boundary-restriction},
\[
 \begin{split}
 \operatorname{im}\bigl(H^1(\CC_U,\OO)\to H^1_{\mathrm{rig}}(U/K)\bigr)
 ={}&j_{\mathrm{rig}}^*\operatorname{im}\bigl(
 H^1(\CC_X,\OO)\to H^1_{\mathrm{rig}}(X/K)\bigr).
 \end{split}
\]
If $k$ is algebraically closed and $X$ admits a smooth proper
$W(k)$-lift, there is also a canonical isomorphism
\[
 H^1(\CC_U,\OO)\simeq
 \varprojlim_n H^1_{\et}\bigl(X,\underline{W_n(k)}\bigr).
\]
The underlined sheaf is constant on the proper $X$, and
the transitions are coefficient reduction. Both additional
hypotheses belong to this last formula.
\end{corollary}

A smooth boundary is the special case with at most one
component through each point.

\begin{corollary}[Restriction across a smooth divisor]
\label{cor-wf-smooth-divisor-restriction}
Let $X$ be a smooth separated finite-type scheme over
a perfect field $k$ of characteristic $p>0$. Let $D$ be a
smooth effective Cartier divisor, possibly empty or disconnected,
and put $j:U=X\setminus D\hookrightarrow X$.
On the site of Definition~\ref{def-wf-site}, restriction is a
canonical $W(k)$-linear isomorphism
\[
 j^*:H^1(\CC_X,\OO)\xrightarrow{\ \sim\ }H^1(\CC_U,\OO).
\]
There is no bound on the dimension and no hypothesis of a
global $W(k)$-lift of $X$ or of the pair $(X,D)$.
\end{corollary}

\begin{corollary}[The integral image across a smooth divisor]
\label{cor-wf-smooth-divisor-integral-image}
Under the hypotheses of
Corollary~\ref{cor-wf-smooth-divisor-restriction},
\[
 \begin{split}
 \operatorname{im}\bigl(H^1(\CC_U,\OO)\to H^1_{\mathrm{rig}}(U/K)\bigr)
 ={}&j_{\mathrm{rig}}^*\operatorname{im}\bigl(
 H^1(\CC_X,\OO)\to H^1_{\mathrm{rig}}(X/K)\bigr).
 \end{split}
\]
If $k$ is algebraically closed and $X$ admits a smooth proper
$W(k)$-lift, the proper comparison further gives canonically
\[
 H^1(\CC_U,\OO)\simeq
 \varprojlim_n H^1_{\et}\bigl(X,\underline{W_n(k)}\bigr).
\]
The sheaf is constant on the proper $X$, and the transitions
are coefficient reduction. Both additional hypotheses belong
to this last formula.
\end{corollary}

For a smooth curve over a perfect field, every finite reduced
boundary is a smooth effective Cartier divisor. We obtain the
following curve version and its explicit consequences.

\begin{corollary}[Removing points from a proper curve]
\label{cor-wf-curve-compactification}
Let $C$ be a smooth proper geometrically connected curve over a
perfect field $k$ of characteristic $p>0$, and let $j:U\hookrightarrow C$
be any nonempty open immersion. On the site of
Definition~\ref{def-wf-site}, restriction is a canonical
$W(k)$-linear isomorphism
\[
 j^*:H^1(\CC_C,\OO)\xrightarrow{\ \sim\ }H^1(\CC_U,\OO).
\]
The missing closed points may have arbitrary finite residue extensions
of $k$, and no global $W(k)$-lift of $C$ is assumed.
\end{corollary}

\begin{corollary}[The integral image for an open curve]
\label{cor-wf-curve-integral-image}
Let $C,U,j$ be as in Corollary~\ref{cor-wf-curve-compactification}.
Under the coefficient injections of
Theorem~\ref{thm-wf-integral-rational-injection},
\[
 \begin{split}
 \operatorname{im}\bigl(H^1(\CC_U,\OO)\to H^1_{\mathrm{rig}}(U/K)\bigr)
 ={}&j_{\mathrm{rig}}^*\operatorname{im}\bigl(
 H^1(\CC_C,\OO)\to H^1_{\mathrm{rig}}(C/K)\bigr).
 \end{split}
\]
In particular, $H^1(\CC_U,\OO)=0$ for every nonempty open
$U\subset\mathbb P^1_k$. If $k$ is algebraically closed and $C$
admits a smooth proper $W(k)$-lift, restriction and the proper
comparison give a canonical isomorphism
\[
 H^1(\CC_U,\OO)\simeq
 \varprojlim_n H^1_{\et}\bigl(C,\underline{W_n(k)}\bigr).
\]
The underlined sheaf is constant, and the transitions are coefficient
reduction. This last formula keeps the stated hypotheses on $k$ and
on the proper curve $C$.
\end{corollary}

Proposition~\ref{prop-wf-rational} proves that tensoring integral cohomology with $K$ and rationalizing its coefficient sheaf give different answers on the same site. Thus the integral counterexamples do not by themselves refute a rational-coefficient comparison. The rational affine calculation over every perfect residue field recovers the expected first Monsky--Washnitzer groups; the proper counterexample concerns the integral coefficient convention, even after its cohomology is tensored with $K$.

\subsection*{Earlier results}

For a scheme locally of finite type over $\mathbf C$, \citet[Theorems~1.1 and~14.1]{HLiu} identifies ordinary infinitesimal cohomology of the structure sheaf with singular cohomology. If the scheme embeds as a closed subscheme of a smooth scheme over a locally Noetherian base of characteristic zero, his Theorem~1.2 computes infinitesimal cohomology by completed ambient de Rham cohomology. The weak-formal comparison here takes place over a Witt ring. Its dependence on passing to rational coefficients before or after taking cohomology is visible already on the multiplicative group.

The extension of rational first Monsky--Washnitzer cohomology
beyond affine varieties is classical. \citet[Introduction,
pp.~99--100; \S6, Proposition~4, pp.~123--124]{MeredithFirst}
constructs the first-cohomology sheaf for smooth varieties,
proves its restriction properties, and identifies its global
sections with rational weak de Rham hypercohomology when a
smooth lift is given. Theorem~\ref{thm-wf-nolift} identifies
the structural-sheaf cohomology of the specified nilpotent-test
site with this classical rational theory.

\citet[Corollary~4.7, p.~314]{Ogus} identifies ordinary infinitesimal cohomology of a proper scheme over an algebraically closed field, embedded in a smooth $W_n(k)$-scheme, with its \'etale cohomology with constant $W_n(k)$ coefficients. His Remark~4.10 and Corollary~4.11, p.~315, also discuss the inverse-limit theory and its relation to the Frobenius-stable crystalline part. These infinitesimal and \'etale identifications are classical inputs. Theorem~\ref{thm-wf-proper-integral-comparison} supplies the additional comparison from the particular flat weak-formal site to the compatible ordinary infinitesimal classes. Its first isomorphism works over every perfect field and needs no global lift; the stated \'etale interpretation uses Ogus's algebraically closed and embeddability hypotheses. We do not need his crystalline stable-part comparison in the proof.

Purity for stratified bundles in characteristic $p$ is already known.
\citet[Lemmas~2.2--2.3, p.~2]{FHWZ} show that, for an open immersion
into a regular scheme over a field of positive characteristic whose
closed complement has codimension at least two at every point,
pushforward extends a Frobenius-divided coherent sequence, and its
terms are locally free. Their proof uses reflexive extension, flat
Frobenius and Hartogs. The finite-$W_n(k)$ ordinary additive torsors
in Lemma~\ref{lem-wf-snc-codimension-two} require their own extension
argument, including all finite diagonal orders and evaluation on
arbitrary ordinary nilpotent tests. The passage from compatible
ordinary torsors to integral weak-site cohomology then uses the
proper comparison. These are the additional steps needed here;
the characteristic-$p$ purity statement is a known result.

\citet[\S2, Theorem~14, p.~10]{Meredith} proves the affine weak-formal acyclicity needed to trivialize torsors on a smooth affine lift. His proper comparison, \S5, Theorems~A and~B, p.~25, identifies coherent cohomology with that of the weak completion. We use the cohomology comparison for proper schemes; we do not require an algebraization equivalence for all coherent sheaves on an arbitrary proper weak formal scheme. \citet[Proposition~2.31, Bielefeld author version p.~20]{DLZ} gives the Hensel property for weakly complete algebras that permits the local smooth lifts used below. For proper $X$, crystalline finiteness and the rigid--crystalline comparison of \citet[Proposition~1.9, author version pp.~13--14]{Berthelot} give an integral target and a rational comparison. The effectivity step approximates completed comparison functions by dagger functions modulo integral functions. Ordinary Taylor coefficients then provide the integral values on all weak tests. This supplies the proper comparison without algebraizing a global lift.

\citet[Theorem~3.2.1, p.~19]{CaroDAddezio} prove that rigid first cohomology maps injectively to convergent first cohomology for every smooth finite-type scheme over a perfect field, with coefficients in an overconvergent $F$-isocrystal. We use the constant-coefficient case. Their proof uses the extension interpretation, Kedlaya's full faithfulness for $F$-isocrystals \citep[Theorem~1.1, arXiv version p.~2]{Kedlaya}, and its extension to $F$-able overconvergent isocrystals by \citet[Definition~5.2, Theorem~5.4 and Corollary~5.7]{DAddezioEsnault}. An extension of the unit by itself is $F$-able because its irreducible subquotients are units; no Frobenius structure on the extension is assumed. These are known comparison inputs. The proof of Theorem~\ref{thm-wf-general-integral-finiteness} combines that injection with the constants calculation for $\CC_X$, completed local torsor splittings and an elementary module argument over a complete discrete valuation ring. It establishes finite generation for this integral weak-formal coefficient convention, without identifying its image in rigid cohomology.

The integral Monsky--Washnitzer group in Theorem~\ref{thm-wf-affine} does not depend on an arbitrary choice of lift. \citet[Proposition~2 and Lemma~3, author version pp.~4--5]{ErtlSprang} prove canonical independence and functoriality without killing torsion. Their Proposition~1, pp.~3--4, proves the stronger input: maps from a smooth weak lift to any weakly complete $W$-algebra which agree modulo $p$ induce chain-homotopic maps on integral continuous de Rham complexes. The homotopy integrates between $0$ and $p$, with coefficients $p^{i+1}/(i+1)$, which are integral and converge rapidly. These are known results; the torsion class displayed here is a direct calculation in that canonical theory.

Integral Monsky--Washnitzer cohomology can fail finite generation
even after its torsion is removed. \citet[Theorem~0.1, p.~396,
and the comparison recalled in Theorem~1.1, p.~397]{ErtlShiho}
give smooth affine curve examples over every perfect field of
positive characteristic, using integral Monsky--Washnitzer and
overconvergent de Rham--Witt cohomology. The finite free module
in Theorem~\ref{thm-wf-general-integral-finiteness} is the
structural-sheaf group of Definition~\ref{def-wf-site}; it can
have smaller rank than rigid cohomology, as the multiplicative
group already shows.

There is also an established finite integral theory in degree
one for open and singular varieties. \citet[Theorem~2.5,
p.~43; Corollary~C.15, p.~70]{ErtlShihoSprang} construct it
from split proper hypercoverings, generically \'etale in
degree zero, with simplicial normal-crossings compactifications.
Their groups rationalize to the full rigid groups in degrees
zero and one, and their stated functoriality is on the category
of maximally dominant morphisms. The present problem concerns
Grothendieck's specific structural-sheaf group: on
$\mathbb G_m$ its integral first group vanishes, whereas its
rational coefficient group is $K[dx/x]$. These coefficient
conventions therefore define different integral objects.

There is an earlier failure theorem for a related dagger site. \citet[Theorem~8.6, pp.~1987--1989, and Corollary~8.11, p.~1989]{ArabiaMebkhout} construct a nonzero first cohomology class on affine space with rational structural coefficients. Their Definition~3.1, p.~1934, requires each flat dagger lift to reduce exactly to the given open subscheme; its kernel is $p\OO$. Definition~\ref{def-wf-site} also permits nilpotent thickening ideals in $B/pB$, including the diagonal tests used below. Theorem~\ref{thm-wf-affine} uses the integral sheaf before tensoring its cohomology with $K$; Proposition~\ref{prop-wf-rational} also calculates rational structural cohomology on the specified nilpotent-test site. Thus both the choice of tests and the placement of rationalization matter. Their theorem already establishes that a dagger infinitesimal structural sheaf need not have the expected de Rham cohomology. Their Lemmas~8.8--8.9, pp.~1988--1989, use a logarithmic Jacobian cocycle on the group of lift automorphisms. Our logarithm is the ratio of two coordinate lifts on every nilpotent test, and the additional two-branch tests used below are essential to the rational calculation. The results here calculate the particular nilpotent-test site in the manuscript. Their de Rham comparison is derived Hom in special $D^\dagger$-modules \citep[Definition~6.26 and Theorem~6.27, pp.~1963--1964]{ArabiaMebkhout}; it is distinct from ordinary structural-sheaf cohomology. Their site morphisms are locally isomorphisms \citep[Remark~3.3, pp.~1934--1935]{ArabiaMebkhout}, whereas our additional nilpotent tests admit other morphisms. The general dagger fibre products in \citet[Theorem~6.2.3, dated draft pp.~46--47]{ArabiaMebkhoutII} do not automatically preserve our flat-test condition: the branches $T=0,p$ of $W[T]/T(T-p)$ impose both equations in their ambient product, giving $W/p$. No equivalence of these sites or transfer of a higher-degree comparison is asserted.

\citet[Definitions~3.1 and~3.7, Example~3.8(ii)]{Zhang} constructs a Monsky--Washnitzer topos using enlargements with arbitrary special-fibre maps to $X$. Its analytic structural sheaf has value $B[1/p]$. His Example~4.4, p.~17, includes universal enlargements
\[
 W\langle x,s\rangle^\dagger/(x^n-ps).
\]
Over a point their reduction-to-$k$ kernel contains $s$, which is not nilpotent. They are therefore absent from Definition~\ref{def-wf-site}. His Corollary~5.19, p.~27, compares analytic cohomology for a chosen closed embedding into an admissible weak formal scheme with smooth completion with Monsky--Washnitzer cohomology. His Example~3.8(ii), p.~14, explicitly distinguishes rationalizing a sheaf from tensoring its cohomology. These differences explain why the counterexamples here do not contradict that comparison.

A recent convergent-stack formulation also keeps different test
and coefficient conventions. \citet[Definition~1.1.1 and Theorem~1.1.2, p.~2; \S2]{ConvergentStack} uses $p$-complete,
$p$-torsion-free rings and the $p$-completely \'etale topology.
For a closed embedding into a smooth quasi-compact $p$-adic
formal scheme, his rational comparison identifies convergent
cohomology with de Rham cohomology of the open tube. The site
in Definition~\ref{def-wf-site} instead specifies integral
finitely generated weak algebras, the nilpotent reduction onto
an open of $X$, and Zariski coverings. No equivalence of those
sites is used here.

\citet[\S4]{EdgedCrystalline} works on the infinitesimal site of nilpotent thickenings over a marked scheme, with filtered divided-power coefficients that allow poles along the marking whose order may grow with the power of the thickening ideal at a rate given by an edge type; for the linear edge types $e\mapsto ne$, the direct limit over $n$ of the rationalized edged localizations of the structure sheaf on the affine line over $\mathbf F_p$ marked at the origin is the ring of Laurent series overconvergent at the origin \citep[Corollary~6.2.4, p.~25]{EdgedCrystalline}. Overconvergence there comes from bounded poles along the marking, whereas on the site of Definition~\ref{def-wf-site} it comes from the dagger test algebras.

\citet[\S3, pp.~834--835]{Illusie} reviews the crystalline comparison and its divided-power Poincar\'e lemma, and explains how the same comparison is expressed through recent de Rham stacks. That account concerns divided-power thickenings and their de Rham comparison. Our counterexamples concern ordinary nilpotent thickenings with the flat weak-formal coefficient convention in Definition~\ref{def-wf-site}. No assertion about the crystalline comparison is altered here.

\citet[Section~3.3, Theorem~3.3.3]{Grammatica} gives a comparison
between ordinary infinitesimal cohomology of a smooth scheme over a
perfect field and the derived inverse limit of crystalline cohomology
along Frobenius. That result concerns the ordinary infinitesimal site.
The passage from the flat weak-formal site in Definition~\ref{def-wf-site}
to a compatible finite-level ordinary system is a separate step here;
we use no Frobenius action on the weak site in the boundary proof.

\citet[Abstract]{CCMT} construct a functorial complex computing rigid
cohomology of finitely generated residue-field algebras by using
bornological weak completions. Their comparison concerns that
rational cohomology complex. The integral structural-sheaf torsors
studied here have the additional all-orders integrality condition,
which removes logarithmic boundary classes in the restriction argument.

For the ordinary proof of boundary restriction, the additional
classical inputs are elementary \'etale algebra: lifting across a surjection,
uniqueness across nilpotent ideals, and invariance of finite principal
parts. The exact statements are \citet[Lemma~10.143.10, Tag~04D1;
Lemma~15.11.2, Tag~0ALI; Lemmas~10.150.3 and~10.150.7,
Section~10.150, Tag~00UP]{Stacks}. These results supply the local
boundary charts and their Taylor maps. The local smooth-boundary
argument uses integral torsor differences to extend all normal,
transverse, and mixed finite-diagonal coefficients. At crossings,
Lemma~\ref{lem-wf-snc-codimension-two} gives an ordinary
finite-coefficient extension across a smooth codimension-two center.
Uniqueness of extension for ordinary torsor isomorphisms supplies
gluing and coefficient compatibility before proper effectivity
is applied. The general smooth-component assertion also uses local
rigid localization and the lifted-pair Gysin theorem of
\citet[\S2.3, Theorems~3.8 and~4.2, \S\S5.2--5.4]{Berthelot}.
Those inputs are used on chosen smooth affine pair lifts;
no general independence of Gysin maps from the lift is required.
Theorem~\ref{thm-wf-snc-boundary-restriction} uses no
comparison of nonproper infinitesimal and \'etale cohomology
or higher-degree rigid comparison.

\section{Proof overview}\label{sec-wf-proof-overview}

The main difficulty in the affine calculation is proving that calculations on nilpotent diagonal neighbourhoods detect a cocycle on every permitted weak formal thickening. We do this by a finite weak Nakayama argument and a flat fibre product. On the multiplicative group, integrality then excludes the logarithm, whose derivative is $dx/x$. For rational coefficients a different detector is needed: ordinary diagonals and Krull intersection control nilpotents, while a finite flat algebra with two branches forces the remaining cocycle values to vanish. A finite order inside each required constant extension has the original residue field with nilpotents; this keeps every test inside the prescribed site for arbitrary perfect $k$.

The general degree-one comparison adds integral Taylor estimates on smooth charts, evaluates closed-form integrals on all tests, and glues the resulting torsors by the degree-one \v{C}ech--de Rham data. The removal of a global-lift hypothesis uses canonical affine Monsky--Washnitzer/rigid comparison, an exact calculation of horizontal constants, and a Mayer--Vietoris equalizer in degree one. No higher affine-site acyclicity is used. Invariance under all finite diagonal orders calculates the finite-coefficient constants. Their reduction-surjectivity removes $p$-torsion from integral first cohomology. A finite affine cover bounds the denominators of a rational trivialization and proves the integral-to-rational injection. Smoothness supplies local \'etale coordinates and lifts; separatedness makes their finite affine intersections affine. Perfectness controls the finite separable constant fields and their Witt lifts.

For finite generation without properness, one must first rule out infinite $p$-divisibility; a finite-rank module need not be finitely generated. A class divisible by every power of $p$ has trivial finite-coefficient torsors. Surjectivity on the global constant sections lets us choose their trivializations compatibly. On local smooth dagger lifts they give completed functions. Naturality on the first ordinary diagonal identifies their differentials, and naturality on the overlap tests makes them a global splitting of the convergent extension. Caro and D'Addezio's degree-one injection then makes the original class zero. Completeness of the Witt ring turns this separated finite-rank module into a finite free module. The coefficient exact sequences identify the remaining inverse-limit cokernel with the Tate module of integral second cohomology. This argument uses local lifts and works over any perfect field.

For the proper comparison, finite ordinary-diagonal reduction gives compatible infinitesimal torsors. Mixed-lift transition formulas make this construction independent of the local lifts. Restriction to crystalline tests gives an integral target. Proper crystalline finiteness and the rigid--crystalline isomorphism then prove finite generation and supply a rational weak torsor for every compatible infinitesimal class. Approximating its completed comparison functions by dagger functions makes the local Taylor coefficients integral; the intersection of integral completions with rational dagger algebras gives effectivity on every weak test. The overlap identities are first restricted along graphs of weak lift maps, where the completed crystalline comparison applies, and then extended to arbitrary weak tests by ordinary Taylor differences. This avoids a global lifting hypothesis. Under the additional algebraically closed and embeddability hypotheses, Ogus's theorem gives the constant-coefficient \'etale interpretation. Finally, the degree-two obstruction uses finite sums on nilpotent coordinate differences. Disjoint prime-to-$p$ exponent sets make their first coefficient classes linearly independent, and the coefficient exact sequence carries them into integral second cohomology.

For a smooth boundary divisor, use one normal \'etale coordinate
and transverse coordinates. Every finite ordinary diagonal order
of a weak torsor is integral. The normal coefficients force the
logarithmic residue to vanish and every other Laurent primitive
coefficient to be integral. Dagger growth ensures that the negative
primitive is finite modulo each power of $p$. Its finite principal
part can therefore be lifted on the punctured algebraic chart.
Subtracting its coboundary makes the normal differences regular.

In higher dimension one must also treat every transverse and mixed
difference. The two orders of normal and transverse displacement
show that every normal Hasse derivative of a transverse coefficient
is regular. At a negative exponent, a suitable binomial coefficient
is a unit even modulo $p^n$, so that coefficient vanishes.
The full cocycle then becomes regular. The same all-orders argument
extends isomorphisms between ordinary torsors uniquely. It glues
the local extensions and makes their coefficient reductions
compatible, including across different lifts. This produces
ordinary finite-level extensions even on a nonproper ambient
scheme. This ordinary construction alone does not give weak
effectivity there.
For the proof on a proper strict normal-crossings pair, first
remove all pairwise
intersections; the remaining boundary is smooth. Its weak torsor
reductions extend by the preceding local argument. Near a smooth
codimension-two center, the possible additive \v{C}ech obstruction
is a finite double-negative Laurent principal part. Every positive
normal Hasse coefficient of this class vanishes by torsor
naturality. A unit binomial coefficient detects each negative
coefficient, so the obstruction is zero. Hartogs for functions
then extends all finite-diagonal differences and their identities.
This constructs an ordinary torsor on every nilpotent target,
including nonflat targets. Add the pairwise intersections back
one at a time; all intermediate extensions remain ordinary.
Unique extension of specified isomorphisms supplies coherent
coefficient transitions and independence of the local lifts.
Only the final proper ambient scheme is used for weak effectivity.
The argument does not extend an arbitrary ordinary inverse-limit
class on a nonproper scheme.

A second boundary proof, which needs no properness, kills every
local rigid residue using integral Taylor coefficients, then
removes the poles of local rational identifications. Completion
and the integral intersection recover values on every weak test.
A local assembly extends one smooth divisor at a time and glues
specified overlap isomorphisms uniquely. Iteration on smooth open
ambient schemes removes a union of smooth divisors without any
transversality assumption. These arguments retain local lifts
throughout.

\section{Finite weak algebras and detection of cocycles}

This section gives the algebraic step which ensures that calculations on infinitesimal diagonal neighbourhoods control the entire site.

\begin{lemma}\label{lem-wf-finite}
Let $A\to B$ be a homomorphism of integral dagger $W$-algebras. If $B/pB$ is finite over $A/pA$, then $B$ is a finite $A$-module.
\end{lemma}
\begin{proof}
Choose finitely many weak algebra generators $y_1,\ldots,y_r$ of $B$ over $A$. Integrality modulo $p$ gives a monic polynomial $P_j(T)\in A[T]$ of degree $d_j$ with $P_j(y_j)\in pB$. Choose a dagger series $G_j$ representing $P_j(y_j)/p$ in the presentation by the $y_j$. Then $B$ is a quotient of
\[
 A\langle y_1,\ldots,y_r\rangle^\dagger/
        (P_j(y_j)-pG_j:1\leq j\leq r).
\]
We prove that the monomials $y^\nu$ with $0\leq\nu_j<d_j$ generate this quotient as an $A$-module.

Present $A$ as a quotient of an integral dagger algebra in finitely many base variables and lift all coefficients to that presentation. Choose radii greater than one at which the finitely many coefficients of the $P_j$ and the series $G_j$ converge. The radii can be chosen arbitrarily close to one. Choose each $y_j$ radius $\rho_j$ large enough relative to the base radii that every lower term of $P_j$ has norm at most $\rho_j^{d_j}$, and choose all radii still within the convergence range. Successive monic division is then bounded in the corresponding Gauss norms. Its remainder operator $R$ has norm at most one, and its quotient operators $Q_j$ have norm at most $\rho_j^{-d_j}$. These inequalities follow by replacing $y_j^{d_j}$ by the negative lower terms: each replacement weakly decreases the weighted norm and lowers that exponent.

As the radii approach one, the norms of the integral $G_j$ approach values at most one. We may consequently arrange that
\[
 T(f)=p\sum_jG_jQ_j(f)
 \quad\text{has operator norm less than one}.
\]
The division identity becomes
\[
 f=R(f)+\sum_j(P_j-pG_j)Q_j(f)+T(f).
\]
Iterating it yields a convergent remainder
\[
 \sum_{a\geq0}R(T^af)
\]
with bounded $y$-degrees. Its coefficients converge in a fixed base Banach algebra at radii greater than one. The quotient series converge there too, so the resulting identity is an identity of dagger series, not only of completed series. All coefficients are integral: monic division by integral polynomials preserves integrality, and $T^a$ introduces $p^a$. Thus the remainder coefficients belong to the integral algebra $A$. The stated finitely many monomials generate, proving the lemma.
\end{proof}

We will use the following precise detection statement. A natural additive cocycle assigns $u_B(a_0,a_1)\in B$ to pairs of compatible maps from a smooth affine lift, functorially in the object $B$, and satisfies
\[
 u_B(a_0,a_2)=u_B(a_0,a_1)+u_B(a_1,a_2).
\]
Such a cocycle describes a structural-sheaf torsor once it has been trivialized on the lift.

\begin{lemma}\label{lem-wf-detect}
Let $A$ be a smooth integral dagger lift of an affine open $U\subset X$. Suppose a natural additive cocycle vanishes on all finite diagonal neighbourhoods of this lift and their open restrictions. Then it vanishes on every object over $U$ and every pair of compatible maps $A\rightrightarrows B$.
\end{lemma}
\begin{proof}
Cover the prescribed open of a test by principal opens of $U$ and localize $A$ accordingly. The hypothesis includes these restrictions, so it suffices to treat a test whose prescribed open is exactly $U$. Write $I$ for the diagonal ideal and
\[
 P_N=(A\mathbin{\widehat\otimes^\dagger_W}A)/I^N.
\]
Here the dagger tensor notation denotes weak completion of the algebraic tensor product. The quotient is a finite $A$-module. Since the lift is smooth, its diagonal is regular and the successive quotients of its ideal filtration are symmetric powers of the locally free module $\Omega^1_{A/W}$. Hence $P_N$ is flat over $W$. It is an allowed object over $U$.

For a pair $a_0,a_1:A\rightrightarrows B$, the image of $I$ in $B/pB$ is contained in the nilpotent thickening ideal. For each $m\geq1$ some $N$ therefore satisfies $I^N B\subset p^mB$. The pair induces $P_N\to B/p^mB$. Form the ordinary ring fibre product
\[
 C=B\times_{B/p^mB}P_N.
\]
Both factors are finite over $A$, using the first projection for the $A$-action. For $B$, choose finitely many algebra generators of $B/pB$ over $A/pA$. Each differs from an element lifted from $\OO(U)$ by a nilpotent element, since the composite $A/pA\to B/pB\to\OO(U)$ is the identity. These generators are integral over $A/pA$. Lemma~\ref{lem-wf-finite} now applies. The finiteness of $P_N$ was just observed. Integral dagger algebras are Noetherian, so the submodule $C\subset B\oplus P_N$ is also finite over $A$.

The ring $C$ is weakly complete. Indeed a dagger series evaluated componentwise stays in the fibre product: modulo $p^m$ it has only finitely many nonzero terms, and its two evaluations agree there. A finite set of $A$-module generators, together with weak generators for $A$, makes $C$ a dagger algebra of finite type over $W$. It is $p$-adically separated and $W$-flat as a submodule of the separated flat module $B\oplus P_N$.

The map $C\to P_N$ is onto, with kernel $(p^mB,0)$. Modulo $pC$ this ideal is square-zero, since
\[
 (p^mb,0)(p^mb',0)
       =p(p^{2m-1}bb',0),\qquad 2m-1\geq m.
\]
The kernel of $P_N/pP_N\to\OO(U)$ is nilpotent. It follows that $C/pC\to\OO(U)$ is onto with nilpotent kernel. Thus $C$ is an allowed object of the original site; no divided powers or additional enlargements have been introduced.

The pair of maps into $B$ and the universal pair into $P_N$ combine into a pair $A\rightrightarrows C$. The value of the cocycle on $C$ maps to zero in $P_N$ by hypothesis. Its image in $B$ consequently belongs to $p^mB$. This is true for every $m$, so separatedness gives $u_B(a_0,a_1)=0$.
\end{proof}

For a general smooth lift this argument is local on $U$. Maps into every test object exist locally: lift smooth coordinates through its nilpotent special-fibre ideal and lift the \'etale part using the Hensel property of the dagger algebra \citep[Proposition~2.31, Bielefeld author version p.~20]{DLZ}. Equivalently one uses a standard smooth presentation and the invertibility of its Jacobian minor. The Hensel property gives a solution in the weak algebra itself. A solution only in its completion would not suffice.

\section{The affine line and the multiplicative group}

We calculate the torsors by their Taylor cocycles and retain the integral condition at every coefficient.

Put
\[
 A_+=W\langle x\rangle^\dagger,
 \qquad A_\times=W\langle x,x^{-1}\rangle^\dagger.
\]
Their represented sheaves cover the terminal sheaf on the corresponding sites. For the affine line, a lift of its coordinate gives a map to every object. For the multiplicative group, that lift is a unit: it is a unit modulo the nilpotent ideal in $B/pB$, and $p$ belongs to the Jacobson radical of a dagger algebra. The latter assertion follows, for example, by the convergent geometric series for $1-pb$.

An additive $\OO$-torsor becomes trivial on either of these objects. Its local trivializations there use Zariski weak formal open coverings, and affine structural-sheaf acyclicity is Meredith's Theorem~14 \citep[p.~10]{Meredith}. Choosing such a trivialization gives a natural cocycle $u_B(a_0,a_1)$. A change of trivialization subtracts
\[
 a_1(f)-a_0(f),\qquad f\in A_+\text{ or }A_\times.
\]

First work with $A_\times$. Evaluate the cocycle on the allowed objects
\[
 P_N=A_\times[t]/(t^N),
 \qquad a_0(x)=x,\quad a_1(x)=x+t.
\]
Compatibility in $N$ gives a series $u(x,t)\in A_\times[[t]]$ with zero constant term. Evaluation on the two-variable diagonal neighbourhoods gives
\begin{equation}\label{eq-wf-cocycle}
 u(x,t+s)=u(x,t)+u(x+t,s).
\end{equation}
Define $a(x)=\partial_tu(x,0)\in A_\times$. Differentiating \eqref{eq-wf-cocycle} in $s$ at zero shows that
\[
 \partial_tu(x,t)=a(x+t).
\]
Write
\[
 a(x)=\sum_{j\in\mathbb Z}a_jx^j,\qquad
 c=a_{-1},\qquad b_r=a_{r-1}/r\quad(r\ne0).
\]
Formal integration over $K$ gives the unique solution with zero constant term:
\begin{equation}\label{eq-wf-log}
 u(x,t)=c\log(1+t/x)
       +\sum_{r\ne0}b_r\big((x+t)^r-x^r\big).
\end{equation}
Each coefficient is a well-defined overconvergent Laurent series. Taking finitely many derivatives costs at most logarithmic valuation in the exponent, which does not destroy linear overconvergence.

All coefficients in \eqref{eq-wf-log} are integral because $u\in A_\times[[t]]$. The coefficient of $t^nx^{-n}$ is $(-1)^{n-1}c/n$: no term indexed by $r\ne0$ contributes to this Laurent exponent. Taking $n=p^a$ for arbitrarily large $a$ forces $c=0$.

Fix $r\ne0$. The coefficient of $t^nx^{r-n}$ is $b_r\binom rn$. Set $n=p^{v_p(r)}$. Then $\binom rn$ is a $p$-adic unit. This also holds when $r$ is negative: in $\mathbf F_p[[z]]$, write $r=p^av$ with $p\nmid v$ and use
\[
 (1+z)^r=(1+z^{p^a})^v.
\]
Its first nonconstant coefficient is $v$ at degree $p^a$. Thus $b_r\in W$ for every nonzero $r$.

There are constants $\epsilon>0$ and $C$ such that $v_p(a_j)\geq\epsilon|j|-C$. Since $v_p(r)\leq\log_p|r|$, division by $r$ leaves a linear lower bound of positive slope outside a finite set. It follows that
\[
 f(x)=\sum_{r\ne0}b_rx^r\in A_\times.
\]
Subtracting its coboundary kills the cocycle on every $P_N$.

To apply Lemma~\ref{lem-wf-detect} over smaller opens, take a principal open with dagger localization $A_U$. Both maps from $A_\times$ extend to $A_U$, since the chosen denominator is a unit modulo the nilpotent thickening ideal and hence a unit. The vanishing on its finite diagonal neighbourhoods follows by localization. The lemma shows that the cocycle vanishes on every object. The torsor is trivial and $H^1(\CC_{\mathbb G_{m,k}},\OO)=0$.

For $A_+$ the proof is the same with $a(x)=\sum_{j\geq0}a_jx^j$. There is no logarithmic term and only positive indices $r=j+1$. The same unit binomial coefficient forces $b_r\in W$, the same decay estimate puts the primitive in $A_+$, and Lemma~\ref{lem-wf-detect} kills the remaining cocycle. Hence $H^1(\CC_{\A^1_k},\OO)=0$ as well.

For comparison, the integral Monsky--Washnitzer complex of the affine line contains the nonzero class $x^{p-1}dx$. Its multiple by $p$ is $d(x^p)$, whereas an integral primitive would have coefficient $1/p$ at $x^p$, which is impossible. On the multiplicative group over $K$, termwise integration removes every Laurent differential except its residue times $dx/x$. The same decay estimate ensures that the primitive remains overconvergent. A derivative has zero residue, so $dx/x$ is not exact. This proves all assertions of Theorem~\ref{thm-wf-affine}.

\begin{remark}\label{rem-wf-torsion}
The absence of $p$-torsion in integral first cohomology of the affine-line site also has a short direct explanation. Flatness gives
\[
 0\longrightarrow\OO\xrightarrow{p}\OO
     \longrightarrow\OO/p\longrightarrow0.
\]
A global section of $\OO/p$ is determined by a polynomial $f(x)\in k[x]$ on the smooth affine lift. The two maps into $(W[x,t]/t^N)^\dagger$ force $f(x+t)=f(x)\bmod t^N$ for every $N$, so $f$ is constant. Thus $H^0(\CC_{\A^1_k},\OO/p)=k$, and its elements lift through $W$. The long exact sequence gives $H^1(\CC_{\A^1_k},\OO)[p]=0$. This simpler observation already separates the site from integral de Rham cohomology; the full torsor calculation proves the stronger vanishing above.
\end{remark}

\section{Rational coefficients and the logarithmic class}

We now calculate what rationalizing the coefficient sheaf changes, and explain why the integral detection argument does not make that calculation for us. Throughout this section put $\mathcal F=\OO[1/p]$ and write $B_K=B[1/p]$ for a test algebra. On an affine object $\mathcal F$ has value $B_K$: a finite principal-open cover clears all the denominators needed to glue a section.

\begin{lemma}\label{lem-wf-rational-affine}
Every $\mathcal F$-torsor becomes trivial on an affine weak formal object.
\end{lemma}
\begin{proof}
Choose a finite principal-open cover on which the torsor has sections. Its finitely many transition functions belong to the rationalized dagger localizations. One power $p^M$ clears their denominators. Flatness makes the integral structural sheaf inject into its rationalization, so the resulting functions satisfy the cocycle condition integrally. Meredith's affine acyclicity \citep[\S2, Theorem~14, pp.~10--11]{Meredith} makes that integral cocycle a coboundary. Dividing the cochain by $p^M$ trivializes the original torsor. This is a finite-cover argument; it does not interchange cohomology with an infinite direct limit.
\end{proof}

\begin{lemma}\label{lem-wf-weak-log}
If $t\in B$ is nilpotent modulo $p$, then $\log(1+t)$ is a functorially defined element of $B_K$. For commuting units congruent to one modulo a nilpotent ideal of $B/pB$, it satisfies $\log(uv)=\log(u)+\log(v)$.
\end{lemma}
\begin{proof}
Choose $N\geq1$ and $b\in B$ with $t^N=pb$. Group the logarithmic series by writing its exponent as $Nq+r$, where $q\geq0$ and $1\leq r\leq N$:
\begin{equation}\label{eq-wf-weak-log}
 \log(1+t)=\sum_{r=1}^N t^r
   \sum_{q\geq0}\frac{(-1)^{Nq+r+1}p^q}{Nq+r}b^q.
\end{equation}
The valuation of an inner coefficient is
\[
 q-v_p(Nq+r)\geq q-\log_p(Nq+r).
\]
It has a finite lower bound and grows linearly in $q$. One common power of $p$ therefore makes all the finitely many inner series integral dagger series. Weak completeness permits their evaluation at $b$, proving that \eqref{eq-wf-weak-log} belongs to $B_K$.

Flatness and separatedness give an injection $B_K\hookrightarrow\widehat B[1/p]$. In this completion the expression is the usual convergent logarithm, so it is independent of $N,b$ and functorial. For two topologically nilpotent elements, their generated ideal is nilpotent modulo $p$. The valuations of monomials consequently grow linearly in total degree, faster than the logarithmic loss from the integer denominators. The formal identity for the logarithm of a product can be evaluated in the completion, and injectivity proves it in $B_K$. This proof includes $p=2$ and uses no inverse exponential.
\end{proof}

Let $A_\times=W\langle x,x^{-1}\rangle^\dagger$. Its represented sheaf covers the terminal sheaf of $\CC_{\Gm}$: on any test object a lift of $x$ is a unit, since it is a unit modulo the nilpotent special-fibre ideal and $p$ is in the Jacobson radical. For two compatible maps with coordinate values $x_0,x_1$, the ratio $x_1/x_0$ is congruent to one modulo that ideal. Hence
\begin{equation}\label{eq-wf-log-cocycle}
 u_c(x_0,x_1)=c\log(x_1/x_0),\qquad c\in K,
\end{equation}
is a natural $\mathcal F$-valued cocycle by Lemma~\ref{lem-wf-weak-log}. Descent of additive torsors gives a class $[u_c]\in H^1(\CC_{\Gm},\mathcal F)$.

\begin{proposition}\label{prop-wf-rational-residue}
For every perfect $k$, the map $c\mapsto[u_c]$ is a split $K$-linear injection
\[
 K\longrightarrow H^1(\CC_{\Gm},\mathcal F).
\]
Its retraction is the residue of the first diagonal derivative of a torsor cocycle. The kernel of that retraction consists exactly of classes admitting a trivialization on $A_\times$ whose cocycle vanishes on every finite ordinary diagonal neighbourhood and its open restrictions. On $\A^1$ every rational torsor has a trivialization with this latter property.
\end{proposition}
\begin{proof}
By Lemma~\ref{lem-wf-rational-affine}, choose a trivialization on $A_\times$. Its cocycles on $P_N=A_\times[t]/t^N$ give a compatible series $u(x,t)\in A_\times[1/p][[t]]$, with $u(x,0)=0$. The finite triple diagonal gives
\[
 u(x,t+s)=u(x,t)+u(x+t,s).
\]
If $a(x)=\partial_tu(x,0)$, differentiation in $s$ at zero yields
\[
 \partial_tu(x,t)=a(x+t).
\]
Changing the trivialization by $f\in A_\times[1/p]$ changes $a(x)dx$ by $df$. A derivative of a Laurent series has residue zero, so the coefficient of $x^{-1}$ in $a(x)$ is a well-defined invariant of the torsor.

Write $a(x)=\sum a_jx^j$ and $c=a_{-1}$. Termwise integration gives
\[
 f(x)=\sum_{r\ne0}\frac{a_{r-1}}r x^r\in A_\times[1/p].
\]
Indeed the coefficients $a_j$ have a linear valuation bound in $|j|$, whereas division by $r$ loses at most $\log_p|r|$. Positive linear overconvergence and a common denominator remain. Formal integration in characteristic zero, with constant term zero in $t$, now gives
\[
 u(x,t)=c\log(1+t/x)+f(x+t)-f(x).
\]
The logarithmic class has residue $c$. Thus the residue splits the displayed map, and subtracting its logarithmic part and the coboundary of $f$ makes every finite diagonal cocycle zero. Conversely such a cocycle has residue zero. The same assertions hold on open restrictions by localization. For $\A^1$ only nonnegative powers occur in $a(x)$, so every one-form has an overconvergent primitive and the logarithmic term is absent.
\end{proof}

In particular, already over every perfect field the integral vanishing of Theorem~\ref{thm-wf-affine} gives
\[
 H^1(\CC_{\Gm},\OO)\otimes_WK=0,
 \qquad K\hookrightarrow H^1(\CC_{\Gm},\OO[1/p]).
\]
The natural comparison is therefore not an isomorphism. For the simplest nontriviality check, a coboundary for $\log(x_1/x_0)$ would give $f'(x)=1/x$ on the square-zero diagonal. No dagger Laurent series has that derivative.

\subsection*{Detection after rationalization}

To finish the calculation, we must detect a cocycle which is zero on every finite diagonal. The integral fibre-product proof only places a rational value in $p^mB_K=B_K$, so it gives no restriction. We instead use finite diagonal tests of $B$ itself and a flat algebra with two intersecting branches. The following finite-order construction makes the required constant extensions permissible over every perfect residue field.

We use the Noetherian and maximal-ideal properties of dagger algebras: their residue fields at maximal ideals are finite over $K$, and evaluation on an integral dagger model is integral. These are the standard results of \citet[\S1.4 and Propositions~1.5--1.6, author version pp.~4--5]{GrosseKlonne}. The power-boundedness argument in Proposition~1.6 gives the last assertion. The following proof keeps nilpotents throughout.

\begin{lemma}[A finite order with the original residue field]\label{lem-wf-constant-order}
Let $L/K$ be finite and let $a\in\mathfrak m_L$, the maximal ideal of its valuation ring $\OO_L$. There is a finite flat $W$-subalgebra $R\subset\OO_L$ such that
\[
 R[1/p]=L,\qquad a\in R,\qquad
 R/pR\twoheadrightarrow k
 \quad\text{with nilpotent kernel}.
\]
For every allowed test $B$, the finite free algebra $B_R=B\otimes_WR$ is an allowed, faithfully flat test over the same open $U$, and
\[
 (B_R)_K=B_K\otimes_KL.
\]
No equality between the residue fields of $L$ and $K$ is required.
\end{lemma}
\begin{proof}
For a finite extension of the complete discretely valued field $K$, the integral closure of $W$ is finite and local, and is the unique valuation ring above $W$; see \citet[Remark~15.113.6, Tag~0EXQ]{Stacks}. In particular, $\OO_L$ is finite over $W$.
Choose a primitive generator $b$ of the separable extension $L/K$, and multiply it by a power of $p$ so that it is integral. Put
\[
                         R=W[a,pb].
\]
Both generators are integral, so $R$ is finite over $W$. As a subring of a field it is torsion-free, hence finite free over the discrete valuation ring $W$. Its rationalization contains $b$ and is therefore $L$.

The valuation of the complete field $K$ extends uniquely to an algebraic closure. Every $K$-conjugate of $a$ consequently has positive valuation. Each nonleading coefficient of its monic minimal polynomial, being an elementary symmetric expression in these conjugates, has positive valuation and lies in $W$; it therefore lies in $pW$. If the degree is $d$, this gives $a^d\in pR$. The same argument applies to $pb$. Thus both generators are nilpotent in $R/pR$. Their residues in $\OO_L/\mathfrak m_L$ are zero, so the image of $R$ there is exactly the given copy of $k$. The kernel of $R/pR\to k$ is generated by the two nilpotent images and is nilpotent.

The finite $W$-module $R$ is complete and separated, with its finite integral dagger structure. The algebra $B_R$ is finite free over $B$, hence flat over $W$ and faithfully flat over $B$. Its special-fibre map to $\OO(U)$ first kills the nilpotent kernel of $R/pR\to k$ and then that of $B/pB\to\OO(U)$. The composite kernel is nilpotent, so $B_R$ is an object of the original site. Finite scalar extension commutes with weak completion: expansion in a finite coefficient basis and equivalence of norms preserve a positive linear overconvergence bound. This proves the displayed identification after inverting $p$ as well.
\end{proof}

An equivalent construction is the finite order
\[
                         \Lambda=W[a]+p\OO_L.
\]
It has the same rationalization and residue image. If $e=v_L(p)$ and $J$ is its residue kernel, then
$J^{2e}\subset\mathfrak m_L^{2e}=p^2\OO_L\subset p\Lambda$,
so its reduction kernel is nilpotent. These orders need not be integrally closed. Their nilpotents in the special fibre are precisely what allows a generic constant extension while retaining the prescribed open subscheme of $X$.

\begin{lemma}\label{lem-wf-rational-detect}
Let $k$ be any perfect field and let $A=A_+$ or $A_\times$. A natural additive $B_K$-valued cocycle on compatible pairs $A\rightrightarrows B$ which vanishes on all finite ordinary diagonal neighbourhoods and their open restrictions vanishes on every allowed test, including nonreduced and singular tests.
\end{lemma}
\begin{proof}
Fix a test $B$ and a compatible pair $a_0,a_1$. Write $c=u_B(a_0,a_1)$. Let $D=B\mathbin{\widehat\otimes_W^\dagger}B$, and let $J$ be the kernel of multiplication $D\to B$.

For every $N$, the algebra $D/J^N$ is finite over $B$. To see this, choose finitely many weak generators of $B$ and express each second-copy generator as its first copy plus a diagonal difference. Monomials of total degree less than $N$ in those differences span. Quotient $D/J^N$ by its $p$-power torsion and call the result $C_N$. Noetherianity makes the torsion a finitely generated ideal. Thus $C_N$ is a finite dagger algebra, is $W$-flat, and is $p$-adically separated. Multiplication still gives a surjection $C_N\to B$, since $B$ is flat. Its special fibre surjects onto $\OO(U)$ with nilpotent kernel: this is true before the torsion quotient, and that quotient preserves the map onto $\OO(U)$. Hence $C_N$ is an allowed test.

The two maps $b_0,b_1:B\to C_N$ have nilpotent differences. Each pair $b_0a_i,b_1a_i$ factors through a finite diagonal test for $A$, so its cocycle vanishes. The triple cocycle identity gives $b_0(c)=b_1(c)$. After inverting $p$, this says
\[
 \delta(c):=c\otimes1-1\otimes c\in J^ND_K
 \quad\text{for every }N.
\]
There is consequently an $h\in D_K$ with
\begin{equation}\label{eq-wf-diagonal-annihilator}
 h\equiv1\pmod J,\qquad h\delta(c)=0.
\end{equation}
Here is the needed form of Krull intersection. In a Noetherian ring $R$, the ideal $M=\bigcap_N I^N$ is finite. Artin--Rees gives $IM=M$, and the determinant trick gives an element $1-i$, $i\in I$, annihilating $M$; apply it to $\delta(c)$. Artin--Rees is \citet[Lemma~10.51.2, Tag~00IN]{Stacks}. This argument does not assume that the diagonal-adic intersection is zero, or that $B_K$ is reduced.

We first establish vanishing for a constant translation by $a\in\mathfrak m_L$, where $L/K$ is any finite extension. Choose the finite order $R$ from Lemma~\ref{lem-wf-constant-order}. The algebra $A_R=A\otimes_WR$ is an allowed test. Translation $T_a:x\mapsto x+a$ is an automorphism of $A_R$, also in the multiplicative case: the geometric series for $(x+a)^{-1}$ is a dagger series because a power of $a$ belongs to $pR$. The inverse translation is defined in the same way. Scaling $S:x\mapsto(1+p)x$ is another such automorphism.

For any of these automorphisms, put $\chi(g)=u_{A_R}(x,g(x))$. It is a constant in $L$. Indeed use the allowed test $A_R[\epsilon]/\epsilon^2$ and the derivation $d/dx$. Naturality under $\mathrm{id}+\epsilon d/dx$, together with vanishing on square-zero coordinate differences, gives $\chi(g)'=0$. By Lemma~\ref{lem-wf-constant-order}, $(A_R)_K$ is the standard power or Laurent dagger algebra over $L$; in characteristic zero a series with zero derivative is constant. The same argument applies to composites and inverses. These automorphisms fix $L$ pointwise, so the cocycle identity makes $\chi$ a homomorphism into its additive group. Conjugation by the scaling gives
\[
 \chi(T_{(1+p)a})=\chi(T_a),
 \qquad \chi(T_{(1+p)a})=(1+p)\chi(T_a).
\]
Thus $p\chi(T_a)=0$, and $\chi(T_a)=0$ because $L$ has characteristic zero. This uses no continuity assumption on an abstract homomorphism and includes $p=2$. By functoriality, every compatible pair differing by the chosen constant $a$ has zero cocycle on an allowed $R$-algebra.

Now choose any maximal-ideal quotient $\phi:B_K\to L$. The dagger maximal-ideal theorem gives a finite extension $L/K$ and $\phi(B)\subset\OO_L$. Put
\[
 t=a_1(x)-a_0(x),\qquad a=\phi(t)\in\mathfrak m_L,
 \qquad t'=t-a.
\]
The asserted membership follows because $t$ is nilpotent modulo $p$. Choose $R$ for this $L$ and $a$ by Lemma~\ref{lem-wf-constant-order}, and set $B_R=B\otimes_WR$. This is an allowed, faithfully flat test over the original open $U$, irrespective of the residue field of $L$. The coordinate $x_2=a_1(x)-a$ is still compatible with the special fibre, and remains a unit in the multiplicative case. Constant-translation vanishing gives
\[
 u_{B_R}(a_0(x),x_2)=c\otimes1.
\]
Form the finite free algebra
\[
 C=B_R[T]/\bigl(T(T-t')\bigr).
\]
It is flat over $W$. Modulo $p$, both $t'$ and $T$ are nilpotent, since $T^{N+1}=(t')^NT$; thus $C$ is an allowed test. Evaluate the cocycle on $(a_0(x),a_0(x)+T)$. Its value has a unique expression $r+sT$ over $(B_R)_K$. On the branch $T=0$ it is zero, so $r=0$. On the branch $T=t'$ it is $c\otimes1$. Therefore
\begin{equation}\label{eq-wf-branch-divisibility}
 c\otimes1\in(t-a)(B_R)_K.
\end{equation}
Evaluating at $\phi$ on $B$ and the identity on $L$ gives $\phi(c)=0$.

It remains to remove possible nilpotents; pointwise vanishing alone would not do this. Apply $\phi$ to the first factor of \eqref{eq-wf-diagonal-annihilator}. Evaluation on the dagger tensor is legitimate because $\phi$ is integral on $B$. After rationalization, Lemma~\ref{lem-wf-constant-order} identifies the target with $(B_R)_K=B_K\otimes_KL$. There we obtain $h_\phi(\phi(c)-c)=0$, hence $h_\phi c=0$. At the point induced by $\phi$, the function $h_\phi$ has value one, because $h$ restricts to one on the diagonal. It is a unit in that full local ring, including its nilpotents, so $c$ vanishes there. The map from $(B_K)_{\ker\phi}$ to this localized scalar extension is flat and local, hence faithfully flat. Consequently $c$ vanishes in $(B_K)_{\ker\phi}$. This holds for every maximal ideal of $B_K$, and therefore $c=0$. The test and pair were arbitrary.
\end{proof}

Proposition~\ref{prop-wf-rational-residue} and Lemma~\ref{lem-wf-rational-detect} prove Proposition~\ref{prop-wf-rational} over every perfect $k$. The finite orders in Lemma~\ref{lem-wf-constant-order} keep every cocycle test inside Definition~\ref{def-wf-site}, even when the residue field of $L$ is larger than $k$. The calculation uses neither a uniform denominator over all tests nor a reducedness assumption. The proper integral theorem retains its separate hypotheses.

\section{A degree-one rational comparison for a smooth lift}\label{sec-wf-smooth-rational}

We now extend the affine calculation to a smooth separated algebraic lift. Throughout this section, $\mathcal X$ is a smooth separated $W$-scheme of finite type, $X=\mathcal X_k$, and $\mathcal X^\dagger$ is its weak completion. The sheaves $\Omega^q_{\mathcal X^\dagger/W}$ are the finite modules of continuous weak-formal differentials: on the weak completion of a smooth algebraic affine chart they are the weak completions of its algebraic differential modules. We do not use unrestricted algebraic differentials of a dagger algebra considered as an abstract ring.

The method has a precise earlier neighbour. \citet[Proposition~1, author version pp.~3--4]{ErtlSprang} construct a continuous de Rham homotopy for weak maps agreeing modulo $p$, using a weak interval and the two-branch quotient by $T(T-p)$. We use that result as context and credit this finite-branch construction. Here the coordinate differences need only be nilpotent modulo $p$; the proof must also identify torsor cocycles on every test, including nonreduced tests. The following estimates and detection argument address those additional requirements.

The proof has two distinct requirements. A closed dagger one-form must integrate on every allowed test inside $B[1/p]$, and a cocycle with zero ordinary-diagonal derivatives must be detected on the full local rings of arbitrary tests. The latter includes their nilpotents. We establish both requirements before gluing the local comparison.

\subsection*{Integral Taylor bounds and evaluation}

Work first on an algebraic affine chart $\operatorname{Spec} C$ with an \'etale map to $\mathbf A^d_W$, with coordinate functions $x_1,\ldots,x_d$, and put $A=C^\dagger$. After shrinking, choose a finite polynomial presentation by auxiliary variables $z_j$ and equations with invertible $z$-Jacobian. Include the required inverse localizers and the inverse Jacobian determinant in the chosen finite set of generators. Inverses can be presented by equations $qz-1=0$. Formal \'etaleness gives a unique Taylor map
\[
 \tau:C\longrightarrow C[[t_1,\ldots,t_d]],\qquad
 \tau(x_i)=x_i+t_i,\qquad \tau\bmod(t)=\mathrm{id}.
\]
Its coefficients are integral. Over $K$ they are the divided iterated coordinate derivatives $D_\nu=\partial^\nu/\nu!$.

\begin{lemma}[A linear Taylor bound]\label{lem-wf-smooth-taylor}
For the fixed generators above there is a constant $c_0$ such that the coefficient of $t^\nu$ in the Taylor expansion of any generator has a polynomial representative of degree at most $c_0(|\nu|+1)$. If $P$ is a polynomial of degree $r$ in these generators, its coefficient has degree at most $r+c_1|\nu|$, for a fixed $c_1$. Consequently every $f\in A$ has coefficient representations
\[
 D_\nu f=\sum_{m\geq0}p^mP_{m,\nu},\qquad
 \deg P_{m,\nu}\leq c_f(m+|\nu|+1),
\]
with integral polynomial coefficients and one constant $c_f$ independent of $m$ and $\nu$.
\end{lemma}
\begin{proof}
Write the auxiliary Taylor solution as $z+u(t)$ and expand its finite polynomial system. Multiplying the equations by the inverse Jacobian removes their linear term in $u$ and yields a finite recursive system
\[
 u=\sum_{\alpha,\beta}q_{\alpha,\beta}t^\alpha u^\beta.
\]
The coefficients $q_{\alpha,\beta}$ are polynomials of bounded degree $D$ in the fixed generators. Every term has $|\alpha|+|\beta|\geq2$, apart from terms linear in $t$, and there is no term with $\alpha=0$ and $|\beta|=1$. Thus homogeneous coefficients of $u$ are determined successively.

Expand a coefficient of total $t$-degree $n\geq1$ recursively as a sum of products indexed by rooted trees. A terminal vertex contributes positive $t$-degree. Every nonterminal vertex either has at least two children or contributes additional positive $t$-degree. There are at most $n$ vertices of the latter positive-degree kind, including all terminal vertices, and at most $n-1$ remaining branching vertices. Each product therefore has at most $2n-1$ factors $q_{\alpha,\beta}$, so its polynomial degree is at most $D(2n-1)$. Sums do not increase this bound. The equations for inverse generators have the same form.

For a product of at most $r$ generators, consider a coefficient of order $n$. At most $n$ factors contribute positive Taylor order; the other factors contribute their unchanged generators, of degree one. Adding the positive-order bounds therefore gives $r+c_1n$ after increasing $c_1$. Linearity proves the assertion for every polynomial $P$.

The defining growth condition for $A$ gives a representation
\[
 f=\sum_{m\geq0}p^mP_m,\qquad \deg P_m\leq c(m+1),
\]
where all polynomial coefficients are integral. One obtains it by grouping the monomials of a presenting dagger series according to their $p$-adic valuations. Conversely, such a representation is weakly convergent. Apply the polynomial Taylor bound to each $P_m$. Its coefficients have degree at most $c(m+1)+c_1|\nu|$, which gives the claimed double estimate. In particular each coefficient belongs to $A$, and the Taylor map extends to $A$ coefficient by coefficient. An element of $A[1/p]$ only adds a single fixed initial denominator.
\end{proof}

Let $a_0,a_1:A\rightrightarrows B$ be compatible maps to an allowed test, and put $\delta_i=a_1(x_i)-a_0(x_i)$. The ideal generated by their images modulo $p$ is nilpotent. Choose $N\geq1$ such that $\delta^\alpha\in pB$ whenever $|\alpha|=N$, and choose $b_\alpha\in B$ with $\delta^\alpha=pb_\alpha$ for these finitely many multi-indices. Any $\delta^\nu$ is then $p^q$ times a product of $q=\lfloor|\nu|/N\rfloor$ of the $b_\alpha$ and a remaining monomial in the $\delta_i$ of degree less than $N$.

After evaluation of Lemma~\ref{lem-wf-smooth-taylor}, each term has a factor $p^{m+q}$ and polynomial degree bounded by a constant times $m+|\nu|+1$ in one fixed finite set of elements of $B$. Since $|\nu|<N(q+1)$, this is at most a constant times $m+q+1$. There are only finitely many terms of any bounded $m+q$. This is precisely a positive linear weak-convergence estimate. Hence
\[
 \sum_\nu a_0(D_\nu f)\delta^\nu
\]
belongs to $B$, and defines a homomorphism $A\to B$. It agrees with $a_1$. Indeed both maps have the prescribed coordinate values and the same map to $\OO(U)$. In the $p$-adic completion their uniqueness follows from formal \'etaleness and Hensel's lemma, since the reduction kernel is nilpotent modulo $p$. Separatedness then gives equality in $B$. The weak-convergence estimate, rather than completion alone, proved that the evaluated map takes values in $B$.

We will also divide a coefficient of total Taylor order $n$ by $n+1$. This loses at most $\log_p(n+1)$ in valuation. The estimate
\[
 m+\lfloor n/N\rfloor-\log_p(n+1)
\]
has a finite lower bound and grows linearly in $m+n$ outside a finite set. After one common power of $p$ is cleared, the resulting terms still have polynomial degree bounded linearly by their $p$-adic orders. These integrated Taylor series therefore lie in $B[1/p]$. The common denominator may depend on the test; no uniform bound over the site is asserted. The same proof treats finitely many sets of coordinate differences simultaneously, so formal identities on pairs and triples may be evaluated. Flatness and separatedness give an injection $B[1/p]\hookrightarrow\widehat B[1/p]$, which can be used to check those identities.

\subsection*{Integrating closed one-forms}

On the chart write a closed rational dagger one-form as $\omega=\sum_i h_i\,dx_i$. Define its normalized formal diagonal primitive by
\begin{equation}\label{eq-wf-smooth-radial-integral}
 I_\omega(x,t)=\sum_{i,\nu}
       \frac{D_\nu(h_i)}{|\nu|+1}\,t^{\nu+e_i}.
\end{equation}
This is the radial integral of $\sum_i t_i\tau_{zt}(h_i)$ from $z=0$ to $z=1$. Closedness, or direct coefficientwise differentiation, gives
\[
 \frac{\partial I_\omega}{\partial t_i}=\tau_t(h_i),
 \qquad I_\omega(x,0)=0.
\]
These conditions determine it uniquely over $K$. Taylor composition then gives
\[
 I_\omega(x,t+s)=I_\omega(x,t)+I_\omega(x+t,s).
\]
The preceding estimates evaluate this formula in $B[1/p]$ for every compatible pair or triple on every allowed test. Thus $I_\omega(a_0,a_1)$ is a natural additive cocycle. If $\omega=df$, Taylor's formula gives
\[
 I_{df}(a_0,a_1)=a_1(f)-a_0(f).
\]

The construction is independent of coordinates. On an overlap, each formula is the normalized primitive in the completed ordinary principal-parts algebra whose second-variable differential is the pullback of $\omega$. Uniqueness makes the formal primitives equal. Their evaluated values agree as well: the coordinate differences are topologically nilpotent, the series converge in the completion, and each value already lies in the separated subring $B[1/p]$. Consequently the cocycles glue across coordinate charts and commute with open restriction.

\subsection*{Detection on arbitrary smooth charts}

\begin{lemma}[Rational detection on a smooth lift]\label{lem-wf-smooth-detection}
Let $A$ be the weak completion of a smooth algebraic affine $W$-lift of $U$. A natural rational additive cocycle on compatible pairs from $A$ which is zero on all finite ordinary diagonal neighbourhoods and their open restrictions is zero on every allowed test over $U$.
\end{lemma}
\begin{proof}
It suffices first to work on one \'etale coordinate chart. We use a local form of the full-diagonal argument in Lemma~\ref{lem-wf-rational-detect}. If $c=u_B(a_0,a_1)$ and $\phi:B_K\twoheadrightarrow L$ is a maximal-point evaluation with $\phi(c)=0$, then
\begin{equation}\label{eq-wf-smooth-local-zero}
                  c=0\quad\hbox{in }(B_K)_{\ker\phi}.
\end{equation}
To verify it, let $D=B\widehat\otimes_W^\dagger B$ and let $J$ be the multiplication ideal. For every $n$, the quotient of $D/J^n$ by its $p$-power torsion is a finite dagger $B$-algebra that is $W$-flat and $p$-adically separated, hence an allowed test. Finiteness follows by using monomials of degree less than $n$ in the finitely many differences of generators. The two maps from $B$ differ nilpotently there. By the finite-diagonal hypothesis and the cocycle identity,
\[
                    c\otimes1-1\otimes c\in J^nD_K
                    \quad\hbox{for every }n.
\]
Evaluate one tensor factor by the integral map $\phi:B\to\OO_L$. In the local ring of $B_K\otimes_KL$ at the diagonal $L$-point, every image of $J$ belongs to the maximal ideal. Krull intersection therefore kills $\phi(c)-c$. Since $\phi(c)=0$, $c$ vanishes in this full local ring. The map from $(B_K)_{\ker\phi}$ to that ring is flat and local, hence faithfully flat, proving \eqref{eq-wf-smooth-local-zero}. The use of $\OO_L$ here is algebraic evaluation of a dagger tensor, not its insertion as an object of the site. This argument includes nilpotents.

Let $R\subset\OO_L$ be a finite flat order with $R_K=L$ and nilpotent-kernel reduction $R/pR\to k$, and write $J_R=\ker(R\to k)$. For $b\in J_R^d$, the evaluated \'etale Taylor map gives an automorphism $T_b$ of $A_R=A\otimes_WR$ with coordinates $x\mapsto x+b$, reducing to the identity over the prescribed open. Its inverse is $T_{-b}$, and uniqueness gives the translation group law. The same construction gives an automorphism $S$ with coordinates $x\mapsto(1+p)x$, and its inverse.

For a composition $g$ of these automorphisms define
\[
                         \chi(g)=u_{A_R}(\mathrm{id},g).
\]
Naturality on $A_R[\epsilon]/\epsilon^2$ under $\mathrm{id}+\epsilon\partial_i$ and vanishing for square-zero differences imply $\partial_i\chi(g)=0$ for every $i$. More explicitly, the pairs between $\mathrm{id}$ and $\mathrm{id}+\epsilon\partial_i$, and between $g$ and $(\mathrm{id}+\epsilon\partial_i)g$, factor through a finite ordinary diagonal. Additivity then identifies the natural image of $\chi(g)$ with itself, forcing its $\epsilon$ coefficient to vanish.

A horizontal element need not belong to the ground field, but each of the automorphisms above fixes it. Indeed all its positive Taylor derivatives vanish, and the function Taylor identity already proved applies to these topologically nilpotent differences. The cocycle identity thus makes $\chi$ a homomorphism into the additive group of horizontal elements of $(A_R)_K$. Conjugation by $S$ or $S^{-1}$ gives
\[
 \chi(T_{(1+p)b})=\chi(T_b),\qquad
 \chi(T_{(1+p)b})=(1+p)\chi(T_b).
\]
It follows that $p\chi(T_b)=0$, and hence $\chi(T_b)=0$. This argument includes $p=2$ and makes no assumption about geometric connectedness or the field of constants of the chart.

Now fix $B,a_0,a_1$ and any maximal-point evaluation $\phi:B_K\twoheadrightarrow L$. Put
\[
 b_i=\phi(a_1(x_i)-a_0(x_i))\in\mathfrak m_L.
\]
Choose an integral primitive generator $\alpha$ of $L/K$ and take
\[
                    R=W[b_1,\ldots,b_d,p\alpha].
\]
The proof of Lemma~\ref{lem-wf-constant-order} works for these finitely many generators: $R$ is finite free, $R_K=L$, and every generator is nilpotent modulo $p$ by the valuation/minimal-polynomial argument. Thus $B_R=B\otimes_WR$ is an allowed faithfully flat test over the original $U$. Extend the maps $a_i$ over $R$, and replace $a_1$ by $a_2=a_1T_{-b}$. Translation vanishing gives
\[
 u_{B_R}(a_0,a_2)=c\otimes1,
 \qquad t_i'=a_2(x_i)-a_0(x_i),\qquad \phi(t_i')=0.
\]

Consider the finite free algebra of rank $2^d$
\[
 C=B_R[T_1,\ldots,T_d]/\bigl(T_i(T_i-t_i'):1\leq i\leq d\bigr).
\]
Each $t_i'$ is nilpotent modulo $p$, and $T_i^{n+1}=(t_i')^nT_i$, so the $T_i$ are nilpotent modulo $p$ as well. Thus $C$ is an allowed flat separated dagger test. Taylor evaluation, or \'etale Hensel uniqueness, constructs a map $a_T:A\to C$ with coordinates $a_0(x_i)+T_i$ and the prescribed reduction. The all-zero branch is $a_0$; the branch $T_i=t_i'$ is $a_2$. Both branches meet the same $L$-point $\gamma$ because all $\phi(t_i')$ vanish.

Set $h=u_C(a_0,a_T)$. The zero branch gives $\gamma(h)=0$. Applying \eqref{eq-wf-smooth-local-zero} to this allowed test makes $h$ zero in the full local ring $(C_K)_{\ker\gamma}$. The second branch then makes $c$ zero in the corresponding local ring of $(B_R)_K$. Faithfully flat local descent gives $c=0$ in $(B_K)_{\ker\phi}$. This holds at every maximal ideal, so $c=0$. In relative dimension zero, \'etale uniqueness already makes the compatible pair equal and the same conclusion follows directly.

Finally cover a smooth affine lift by \'etale coordinate charts. Their special-fibre opens cover $U$, and the corresponding dagger localizations cover every test over $U$: its reduction differs from $U$ by a nilpotent ideal. The result just proved applies on each restriction and proves the lemma.
\end{proof}

\subsection*{The affine comparison and gluing}

An $\OO[1/p]$-torsor has a section on any fixed represented smooth affine weak-formal object, by the finite-cover argument of Lemma~\ref{lem-wf-rational-affine}. This statement concerns its restriction to that single object, not vanishing of the cohomology of the whole site. A chosen section gives a natural cocycle on compatible pairs. On finite ordinary diagonals its first derivative is a rational continuous one-form $\omega$. Differentiating the triple-cocycle identity in \'etale coordinates gives the Taylor translate of $\omega$ as the derivative in the second variable. Commutation of mixed derivatives gives $d\omega=0$. The unique normalized primitive is therefore \eqref{eq-wf-smooth-radial-integral}. Their difference vanishes on every finite diagonal, and Lemma~\ref{lem-wf-smooth-detection} kills it on every allowed test.

Changing the section by $f\in A_K$ changes the form by $df$. Conversely every closed form gives a cocycle by the integration construction. The represented smooth affine lift covers the terminal sheaf locally: smooth coordinates and the dagger Hensel property give compatible lifts to each test locally on its special-fibre open. Descent for additive torsors therefore turns the cocycle into a torsor, and the two constructions are inverse. This proves the affine comparison.

For the global assertion choose a finite algebraic affine cover $\{\mathcal U_i\}$ of a neighbourhood of the special fibre in $\mathcal X$. Its weak completions cover $\mathcal X^\dagger$, and separatedness makes every finite intersection affine. Choose a section $s_i$ of a given site torsor on each represented weak completion. With the convention $u_i(a_0,a_1)=s_i(a_1)-s_i(a_0)$ and $g_{ij}=s_j-s_i$, the associated data satisfy
\[
 d\omega_i=0,\qquad \omega_j-\omega_i=dg_{ij},\qquad
 g_{ij}+g_{jk}=g_{ik}.
\]
Changing $s_i$ by $h_i$ adds the degree-zero \v{C}ech--de Rham coboundary $(dh_i,h_j-h_i)$. Conversely, integrate each $\omega_i$. Since the integral of $dg_{ij}$ is the coboundary of $g_{ij}$, the displayed identities give isomorphisms of the local torsors satisfying the triple gluing condition. Detection proves that these constructions are inverse, including on the overlaps.

To identify these data with hypercohomology, we use affine acyclicity with the exact coefficient convention. Meredith's theorem applies to each coherent weak-formal module $\Omega^q$. The underlying space of an affine weak-formal chart is Noetherian. Cohomology on such a space commutes with the directed system for multiplication by $p$, by \citet[Lemma~20.19.1, Tag~01FF]{Stacks}. Hence $\Omega^q[1/p]$ is also acyclic there. This argument takes place on the weak-formal Zariski space, not on the entire nilpotent-test site. The finite affine cover consequently computes the hypercohomology of the bounded rational de Rham complex by its \v{C}ech total complex. Its degree-one cocycles and coboundaries are exactly the data above. This proves Proposition~\ref{prop-wf-smooth-rational}.

If $\mathcal X$ is proper, Meredith's proper coherent comparison applies to every algebraic $\Omega^q_{\mathcal X/W}$. It is compatible with the differentials, so the bounded de Rham hypercohomology spectral sequences give the same hypercohomology on $\mathcal X$ and its weak completion after rationalization. Flat scalar extension to $K$, equivalently a finite affine \v{C}ech calculation, then identifies it with $H^1_{\mathrm{dR}}(\mathcal X_K/K)$. For the supersingular elliptic curve of Corollary~\ref{cor-wf-elliptic} this gives
\[
 H^1(\CC_E,\OO[1/p])\simeq K^2,
 \qquad H^1(\CC_E,\OO)\otimes_WK=0.
\]
The proper comparison is a consequence of rationalizing the coefficient sheaf; it does not change the integral counterexample.

\section{Rational degree one without a global lift}\label{sec-wf-nolift}

We now prove Theorem~\ref{thm-wf-nolift}. Throughout this section $X$ is smooth, separated and of finite type over the perfect field $k$. No global lift is assumed. The topology, flatness and nilpotent-test conditions are exactly those of Definition~\ref{def-wf-site}; put $F=\OO[1/p]$.

\subsection{Classical affine inputs and restriction maps}

A smooth affine $k$-algebra admits a smooth affine algebraic lift over $W$. Given two such lifts, a map of their special fibres lifts to a map of their weak completions. Different choices induce the same map on Monsky--Washnitzer cohomology. We use these classical existence and homotopy results, not an unproved comparison of sites. Exact sources are \citet[Proposition~1.10 and its proof, author version pp.~15--16]{Berthelot} and \citet[Propositions~1--2 and Lemma~3, author version pp.~3--5]{ErtlSprang}. The affine Monsky--Washnitzer/rigid comparison is canonical and functorial by the same proposition of Berthelot.

Rigid cohomology is nonnegative and satisfies Zariski Mayer--Vietoris. The open-cover complex is \citet[(1.2.2), author p.~6, and the remark after (1.3.1), p.~7]{Berthelot}. An alternative precise formulation is the rigid complex with the Brown--Gersten property in \citet[Proposition~3.2.9, Theorem~3.2.10 and Scholium~3.2.11, pp.~125--127]{CisinskiDeglise}. We use these results for ordinary open descent in rigid cohomology.

Let $V\subset U$ be smooth affine opens, let $A,B$ be arbitrary smooth algebraic lifts, and choose a weak map
\[
 \psi:A^\dagger\longrightarrow B^\dagger
\]
lifting the inclusion on special fibres. The previously proved affine case of Proposition~\ref{prop-wf-smooth-rational} identifies an $F$-torsor on $\CC_U$ with a closed dagger one-form modulo exact forms. Choose a trivialization on the represented $A^\dagger$-object and let $u$ be its additive cocycle. Pulling the trivialization along $\psi$ gives one on the represented $B^\dagger$-object. For two maps $b_0,b_1$ from that ring to a test, its cocycle is
\[
 u(b_0\psi,b_1\psi).
\]
The first ordinary-diagonal derivative is therefore $\psi^*\omega$, where $\omega$ is the form obtained over $A^\dagger$. This is the chain rule for continuous differentials on the square-zero diagonal, so it is an identity in actual dagger differentials.

Changing a trivialization adds an exact form. Changing $\psi$ gives another trivialization of the same restricted torsor, and gives the same Monsky--Washnitzer map by the classical homotopy result. Taking $V=U$ with identity special-fibre map proves independence of the lift as well. Thus the affine identifications
\begin{equation}\label{eq-wf-nolift-affine}
 c_U:H^1(\CC_U,F)\xrightarrow{\sim}H^1_{\mathrm{rig}}(U/K)
\end{equation}
commute with affine open restriction and are independent of all choices. Only open inclusions and identity maps are asserted here; no site pullback for arbitrary scheme morphisms is needed.

\subsection{Horizontal constants in an affine lift}

\begin{lemma}\label{lem-wf-nolift-horizontal}
Let $U=\Spec A_0$ be nonempty, smooth and integral, let $l$ be the algebraic closure of $k$ in $k(U)$, and let $D=A^\dagger$ for any smooth algebraic $W$-lift $A$ of $A_0$. Then $l/k$ is finite separable, it is contained in $A_0$, and its canonical finite \'etale lift $R=W(l)$ embeds in $D$. Moreover,
\[
 \ker\bigl(d:D[1/p]\longrightarrow
           \Omega^1_{D/W}[1/p]\bigr)=R[1/p].
\]
\end{lemma}
\begin{proof}
Choose a transcendence basis $t$ of $k(U)/k$ such that $k(U)$ is finite over $k(t)$. For any finite algebraic subextension $l_0/k$ in $k(U)$,
\[
 [l_0:k]=[l_0(t):k(t)]\leq[k(U):k(t)].
\]
A finite subextension of maximal degree consequently contains every algebraic constant. Thus $l/k$ is finite; it is separable because $k$ is perfect. Every element of $l$ is integral over $k$, hence over $A_0$, and belongs to $A_0$ by normality.

The weak-completion facts used in the affine proof give that $D$ is Noetherian, $p$-flat and separated, that $D/p^rD=A/p^rA$, that $(D,pD)$ is Henselian, and that $\Omega^1_{D/W}$ is finite projective. Finite \'etale lifting for this Henselian pair gives the canonical map $R\to D$ lifting $l\to A_0$. Explicitly, lift a separable defining polynomial of a primitive element of $l/k$ to $W$, and take its unique Hensel root with the prescribed residue. The resulting finite unramified $W$-algebra is canonically $W(l)$. The map is injective: a nonzero element of $R$ is a power of $p$ times an element with nonzero residue, and flatness prevents its image from vanishing. Its image is horizontal because $\Omega^1_{R/W}=0$.

The ring $D$ is a domain. Every nonzero element has finite $p$-adic order by separatedness. For nonzero elements of orders $a,b$, divide by these powers of $p$; their nonzero reductions have nonzero product in the domain $A_0$. Their product therefore has order $a+b$.

Choose a closed point of $U$, with residue field $k'$, finite separable over $k$, and let $\mathfrak n$ be its inverse-image maximal ideal in $D$. Localization is injective because $D$ is a domain, and Krull intersection makes the map from $D_{\mathfrak n}$ to its completion injective. The complete local ring is
\begin{equation}\label{eq-wf-nolift-completion}
 \widehat{D_{\mathfrak n}}\simeq W(k')[[t_1,\ldots,t_d]].
\end{equation}
To justify this identification, $\mathfrak n^r$ contains $p^rD$ and $D/p^rD=A/p^rA$, so the local completions of $D$ and $A$ at the corresponding point agree. Smoothness of $A/W$ supplies \'etale coordinates. Finite \'etale lifting of the separable residue field then identifies the completed \'etale coordinate ring with the right-hand side of \eqref{eq-wf-nolift-completion}. The subring $R$ maps into its coefficient ring $W(k')$ by uniqueness of finite \'etale lifting of $l\to k'$.

Let $f\in D[1/p]$ be horizontal and choose $N$ with $g=p^Nf\in D$. Since the differential module is $p$-torsion-free, $dg=0$ integrally. In \eqref{eq-wf-nolift-completion} every formal partial derivative of $g$ vanishes. Characteristic zero and torsion-freeness of $W(k')$ force every nonconstant monomial coefficient to be zero. Thus the image of $g$ is a constant $c\in W(k')$.

Its residue $c_0\in k'$ is algebraic over $k$. The minimal polynomial $P$ of $c_0$ satisfies $P(g\bmod p)=0$ in the completed local ring of $A_0$. The map from the integral ring $A_0$ to that local completion is injective, so the equality holds in $A_0$. Hence $g\bmod p$ belongs to $l$.

Subtract its Teichm\"uller lift $[a_0]\in R$ and write $g-[a_0]=pg_1$. The element $g_1\in D$ is again horizontal. Repeating gives $a_i\in l$ and horizontal $g_r\in D$ with
\[
 g=\sum_{i=0}^{r-1}p^i[a_i]+p^r g_r \qquad(r\geq1).
\]
In the complete local ring, $c$ is the sum $\sum_{i\geq0}p^i[a_i]$. This sum belongs to the finite complete ring $R$, already embedded in $D$. Its image in the complete local ring equals $g$; injectivity therefore gives $g\in R$. Dividing by $p^N$ proves the assertion. No arbitrary infinite series has been asserted to belong to a dagger ring.
\end{proof}

\subsection{Degree zero on every allowed test}

For an integral affine $U$ as above, a section of $F$ on $\CC_U$ is determined by its value $f$ on the represented $D$-object: that object covers the terminal sheaf locally, by the lifting argument used in the affine torsor proof. Equality of the two pullbacks on the first ordinary diagonal gives $df=0$. Lemma~\ref{lem-wf-nolift-horizontal} places $f$ in $R[1/p]$.

Conversely, every element of $R[1/p]$ defines a compatible section on every allowed test. Locally choose a map $D\to B$ inducing the required map to the open of $U$. The resulting map $R\to B$ is independent of the choice. Indeed, two such maps agree after reduction to the prescribed open. Formal unramifiedness of the finite \'etale algebra $R/W$ gives equality modulo $p$ through the nilpotent kernel of $B/pB\to\OO(U_{\mathrm{test}})$. The same uniqueness gives equality in $B/p^nB$ for every $n$, and separatedness gives equality in $B$. These local values glue and are compatible with all morphisms of tests. The argument explicitly allows nonreduced special fibres.

We have obtained the canonical identification
\begin{equation}\label{eq-wf-nolift-Hzero}
 H^0(\CC_U,F)=W(l)[1/p].
\end{equation}
It is the identity on constants under nonempty affine open inclusions. Lemma~\ref{lem-wf-nolift-horizontal} gives the same degree-zero Monsky--Washnitzer group, and the affine rigid comparison identifies it with $H^0_{\mathrm{rig}}(U/K)$.

Every nonempty open in an integral $X$ has the same function field and constant field $l$. A finite affine cover and degree-zero gluing therefore give \eqref{eq-wf-nolift-Hzero} for every nonempty open, with identity restriction maps. Ordinary Zariski descent gives the same conclusion for rigid cohomology.

\subsection{The elementary degree-one gluing argument}

Open subsets $V\subset X$ define open subterminal sheaves of $\CC_X$: a test over $U$ has a section of this subterminal exactly when $U\subset V$. Its localization is $\CC_V$. If $X=V\cup Z$, these subterminals cover the terminal sheaf because the nilpotent immersion identifies the underlying special-fibre space of a test with its prescribed open. Intersecting with $V$ and $Z$ is a weak-formal Zariski open cover. Consequently open-subtopos Mayer--Vietoris applies; see \citet[Section~7.43, Tag~08LT, Lemma~7.43.3, and Lemmas~21.26.3--21.26.4, Tags~0EVY and~0EVZ]{Stacks}. The open subsets need not themselves be represented weak-formal lifts.

Let $T^i$ be any nonnegative cohomology theory on the opens of an irreducible Noetherian scheme, satisfying this Mayer--Vietoris sequence, and suppose $T^0(V)=L$ on every nonempty open, with identity restriction maps. For a finite affine cover $X=\bigcup_i U_i$ of a separated scheme, intrinsic restriction identifies
\begin{equation}\label{eq-wf-nolift-equalizer}
 T^1(X)\simeq
 \ker\!\left(\prod_iT^1(U_i)
 \longrightarrow\prod_{i<j}T^1(U_i\cap U_j)\right),
\end{equation}
where the arrow is the difference of restrictions. Here is the complete induction.

For two nonempty opens $V,Z$, their intersection is nonempty by irreducibility. The map in degree zero is the surjection $(a,b)\mapsto a-b$ from $L\oplus L$ to $L$. Mayer--Vietoris therefore identifies $T^1(V\cup Z)$ with the equalizer of the two degree-one restrictions. In particular, restriction to the two opens is injective.

Assume the assertion for at most $m-1$ affine members and set $V=U_1\cup\cdots\cup U_{m-1}$, $Z=U_m$. Compatible classes on the $U_i$ glue uniquely to one on $V$ by induction. Its restriction agrees with the given class on $Z$ after passage to $V\cap Z$: this intersection is covered by the $m-1$ affine opens $U_i\cap Z$, and induction gives injectivity into their product. The two-open equalizer then gives a unique class on $X$. Separatedness ensures that all affine intersections used here are affine. This proves \eqref{eq-wf-nolift-equalizer} without a vanishing assertion for $T^2$ on affines. Since its map is intrinsic restriction, it is compatible with finite common affine refinements.

For nonempty integral $X$, apply this argument first to $T^i(V)=H^i(\CC_V,F)$, using \eqref{eq-wf-nolift-Hzero}, and then to rigid cohomology, with the same field of degree-zero constants. The affine maps \eqref{eq-wf-nolift-affine} commute with restrictions and identify both terms of the two equalizers. They induce the desired canonical isomorphism in degree one. Injectivity of restriction proves uniqueness; common affine refinements prove independence of the cover; the affine argument already proves independence of every lift. Restricting covers and refining proves compatibility with all Zariski open restrictions.

A smooth finite-type scheme over a field is regular and Noetherian. Distinct irreducible components cannot meet, because regular local rings are domains. There are finitely many components, so they are open and closed and each connected component is integral. Every weak-formal test splits along these open-and-closed pieces, which form a permitted cover. The sheaf category and its additive cohomology therefore split as the corresponding finite product. Rigid cohomology has the same disjoint-union decomposition. Taking products proves both conclusions of Theorem~\ref{thm-wf-nolift} for arbitrary $X$. The empty scheme has zero additive cohomology in the stated degrees.

When a global smooth separated algebraic lift exists, its weak de Rham comparison has the same affine descriptions. Affine descent identifies its target with rigid cohomology and proves agreement with the isomorphism just constructed. In the proper liftable case, the earlier coherent comparison still identifies the target with algebraic generic-fibre de Rham cohomology. The integral comparison for proper schemes without a global lift is proved in Section~\ref{sec-wf-proper-integral}. A comparison in higher degrees remains open.

\section{Integral first cohomology inside rational cohomology}
\label{sec-wf-integral-rational-injection}

We prove Theorem~\ref{thm-wf-integral-rational-injection}. The first step is a calculation with finite coefficients. In characteristic $p$, the equation $df=0$ does not force a function to be constant; invariance under every finite ordinary diagonal neighbourhood does.

\begin{lemma}[Finite-diagonal constants]\label{lem-wf-finite-diagonal-constants}
Let $U=\Spec A_0$ be nonempty, smooth and integral over $k$, let $A$ be a smooth algebraic $W$-lift, and put $D=A^\dagger$. Let $l$ be the algebraic closure of $k$ in $k(U)$ and $R=W(l)\subset D$ its canonical finite \'etale lift. For $n\geq1$, an element $f\in D/p^nD$ has equal pullbacks under the two projections to every finite ordinary diagonal neighbourhood of $A$ if and only if $f\in R/p^nR$. Consequently
\[
 H^0(\CC_U,\OO/p^n\OO)=W_n(l),
 \qquad W_n(l)=W(l)/p^nW(l).
\]
The reduction of $H^0(\CC_U,\OO)=W(l)$ is the usual Witt-vector reduction.
\end{lemma}

\begin{proof}
The field $l$ and its finite \'etale lift are given by Lemma~\ref{lem-wf-nolift-horizontal}. Let $I$ be the diagonal ideal in $A\otimes_W A$ and, for $N\geq1$, set
\[
 B_N=\bigl((A\otimes_W A)/I^{N+1}\bigr)^\dagger.
\]
Smooth \'etale coordinates identify this ring locally over $D$ with truncated polynomials in coordinate differences of total degree at most $N$. Thus $B_N$ is finite locally free over $D$, in particular $W$-flat and $p$-adically separated. Its special fibre contains $U$ with a nilpotent defining ideal, so it is an allowed test. Write $\pi_0,\pi_1:D\to B_N$ for its two projections. The asserted invariance is
\begin{equation}\label{eq-wf-finite-diagonal-invariance}
 \pi_0(f)=\pi_1(f)\quad\text{in }B_N/p^nB_N
       \quad\text{for every }N.
\end{equation}

First suppose $n=1$. Choose a closed point $x$ of $U$. Its residue field $k'$ is finite separable over $k$. Smooth local coordinates give the completed local ring $k'[[t_1,\ldots,t_d]]$. The map
\[
 A_0\longrightarrow \widehat{(A_0)_x}
       \simeq k'[[t_1,\ldots,t_d]]
\]
is injective: $A_0$ is a domain, so localization is injective, and the local ring injects into its completion by Krull intersection \citep[Lemma~10.51.4, Tag~00IP]{Stacks}. One may equivalently use faithful flatness of this Noetherian local completion \citep[Lemma~10.97.3, Tag~00MC]{Stacks}.

After this completion, the ordinary diagonal neighbourhood has ring
\[
 k'[[t_1,\ldots,t_d,u_1,\ldots,u_d]]/(u_1,\ldots,u_d)^{N+1},
\]
and its two coordinate maps are $t\mapsto t$ and $t\mapsto t+u$. This follows from the unique lifting property in an \'etale coordinate chart. The two maps on the coefficient field $k'$ agree: they agree on the diagonal, and $k'/k$ is finite \'etale. If $\widehat f$ is the image of $f$, equation~\eqref{eq-wf-finite-diagonal-invariance} gives
\[
 \widehat f(t+u)=\widehat f(t)\pmod{(u)^{N+1}}
       \quad\text{for every }N.
\]
Setting $t=0$ shows that every positive-degree coefficient of $\widehat f$ vanishes. Therefore $\widehat f=c\in k'$. A polynomial over $k$ annihilating $c$ annihilates $f$ by the injection above. Hence $f$ is algebraic over $k$ and belongs to $l$. This is an argument with all Taylor coefficients and uses no factorial division.

For $n>1$, reduce $f$ modulo $p$. The first step gives $a_0\in l$. Choose a lift $r_0\in R$. Its two maps to $B_N$ agree, because $R/W$ is finite \'etale and the maps agree modulo the nilpotent diagonal ideal. Write
\[
 f-r_0=pg\quad\text{in }D/p^nD,
       \qquad g\in D/p^{n-1}D.
\]
The class $g$ is unique since $D$ is $p$-flat. The $p$-flatness of every $B_N$ permits division of~\eqref{eq-wf-finite-diagonal-invariance} by $p$ modulo $p^{n-1}$, so $g$ has the same invariance property at level $n-1$. Induction gives $g\in R/p^{n-1}R$ and then $f\in R/p^nR$. Conversely every element of $R/p^nR$ is invariant by the same finite \'etale uniqueness. The map $R/p^nR\to D/p^nD$ is injective: its reduction is the field inclusion $l\to A_0$, and induction using $p$-flatness proves the assertion at every level.

We now identify these invariants with global sections on the whole site. For any affine test $T=\Spwf B$, the coefficient sequence and affine weak-Zariski acyclicity give
\[
 (\OO/p^n\OO)(T)=B/p^nB.
\]
A global section evaluates to $f\in D/p^nD$ on the smooth lift. Naturality forces~\eqref{eq-wf-finite-diagonal-invariance}, so the section takes a value in $R/p^nR$. Its value on $D$ determines it: every allowed test admits a compatible map to the smooth lift after weak-Zariski restriction and refinement. Equivalently that lift covers the terminal sheaf locally.

Conversely, take a constant in $R/p^nR$ and an arbitrary test over an open $V\subset U$. On each affine chart $\Spwf B$, the map $B/p^nB\to\OO(V)$ has nilpotent kernel: its reduction kernel is nilpotent and $p$ is nilpotent modulo $p^n$. Since $R/p^nR$ is finite \'etale over $W_n$, the canonical map $l\to\OO(V)$ lifts uniquely to
\[
 R/p^nR\longrightarrow B/p^nB.
\]
These maps glue and respect all test morphisms by uniqueness. They apply equally to singular and nonreduced tests. Before reduction, the Henselian finite \'etale lift gives $R\to B$, as in the integral constant-field construction in the preceding section. Thus reduction is exactly $W(l)\to W_n(l)$, which is surjective.
\end{proof}

\subsection{Finite coefficients on all components}

The finitely many nonempty connected components $X_i$ of $X$ are integral and open-and-closed. Indeed $X$ is regular, so distinct irreducible components cannot meet, and $X$ is Noetherian. Every nonempty open of $X_i$ has the same function field and the same finite separable constant field $l_i$. On a finite affine cover of $X_i$, Lemma~\ref{lem-wf-finite-diagonal-constants} identifies the degree-zero group with $W_n(l_i)$. On every nonempty affine intersection the restriction is the identity on this ring, by finite \'etale uniqueness. Separatedness makes affine intersections affine; further affine refinements give the same gluing argument.

The component decomposition of any test is obtained by weak-Zariski clopen restriction, since its specified nilpotent immersion identifies the underlying special-fibre topological space with its open in $X$. Consequently
\[
 H^0(\CC_X,\OO)=\prod_i W(l_i),\qquad
 H^0(\CC_X,\OO/p^n\OO)=\prod_i W_n(l_i),
\]
with coordinatewise reduction. In particular the reduction map is surjective. If $X$ is empty, the empty covering forces all these additive section groups to be zero. This proves the finite-coefficient part of Theorem~\ref{thm-wf-integral-rational-injection} with its empty-case convention.

\subsection{Torsion-freeness and rational injectivity}

Since every test is $p$-flat, the coefficient sequence
\[
 0\longrightarrow\OO\xrightarrow{p^n}\OO
       \longrightarrow\OO/p^n\OO\longrightarrow0
\]
is exact. Its cohomology sequence contains
\[
 H^0(\CC_X,\OO)\longrightarrow H^0(\CC_X,\OO/p^n\OO)
 \longrightarrow H^1(\CC_X,\OO)
       \xrightarrow{p^n}H^1(\CC_X,\OO).
\]
The first arrow is surjective by the calculation just proved. Multiplication by $p^n$ on integral $H^1$ is therefore injective for every $n\geq1$.

Suppose that an $\OO$-torsor $P$ becomes trivial after extending coefficients to $F=\OO[1/p]$. Choose a finite affine open cover $U_i$ of $X$ and smooth weak lifts $Y_i=\Spwf D_i$. Their associated representable sheaves jointly cover the terminal sheaf. By affine weak-Zariski acyclicity, $P$ has a section $t_i$ on each $Y_i$. Fix a global section $s$ of its rationalization $P_F$. The difference on $Y_i$ is a function
\[
 f_i=s|_{Y_i}-t_i\in F(Y_i)=D_i[1/p].
\]
There are finitely many $i$, so choose $N\geq0$ with $p^Nf_i\in D_i$ for all $i$.

Let $P_N$ be the pushout of $P$ along multiplication by $p^N$ on $\OO$. Its class is $p^N[P]$. On $Y_i$, the image of $t_i$ translated by $p^Nf_i$ is an integral section of $P_N$. After rationalization it is the restriction of the single global section induced by $p^Ns$. The map $\OO\to F$ is a monomorphism by $p$-flatness; after local trivialization this also shows that $P_N\to(P_N)_F$ is a monomorphism. The local integral sections therefore agree on every sheaf overlap $Y_i\times Y_j$. This overlap need not be represented by an allowed weak-formal test: equality can be checked after pullback to every test with maps to both factors, where it follows from the coefficient monomorphism.

The sections descend along the epimorphic family to a global section of $P_N$. Hence $p^N[P]=0$. The torsion-freeness already proved forces $[P]=0$, establishing
\[
 H^1(\CC_X,\OO)\lhook\joinrel\longrightarrow
 H^1(\CC_X,\OO[1/p]).
\]
Only the denominators of finitely many differences from a given rational splitting were bounded. No uniform denominator bound for arbitrary rational torsor cocycles, and no interchange of cohomology with a filtered colimit, has been used.

Composition with Theorem~\ref{thm-wf-nolift} gives the asserted $W$-linear injection into rigid cohomology. Both maps commute with Zariski open restriction. Localization at $p$ is exact, so
\[
 \dim_K\bigl(H^1(\CC_X,\OO)\otimes_WK\bigr)
      \leq \dim_K H^1_{\mathrm{rig}}(X/K).
\]
The vanishing consequence follows immediately. This completes the proof of Theorem~\ref{thm-wf-integral-rational-injection}. No finite generation or surjectivity after localization follows from the argument; the multiplicative-group calculation already shows that the latter can fail.

For example, $H^1(\CC_{\A^d_k},\OO)=0$ for every $d\geq0$. To check the rational input directly, decompose a closed one-form in the standard rational dagger algebra into pieces $\alpha_m$ whose coefficient degree is $m$. With $E=\sum_jx_j\partial/\partial x_j$, Euler's identity gives
\[
 \alpha_m=d\left(\frac{\iota_E\alpha_m}{m+1}\right).
\]
The denominator loses at most logarithmic $p$-adic valuation in $m$, so the strictly linear overconvergence bound survives with a smaller positive slope. The sum of the displayed primitives is a dagger function. The affine rational comparison therefore gives zero in degree one, and the proved injection gives the integral vanishing. This is the usual rational affine-space calculation applied to the present coefficient map.

\section{Finite integral first cohomology without properness}
\label{sec-wf-general-integral-finiteness}

The integral-to-rational injection bounds the rank, but finite rank alone
does not imply finite generation. We first prove that integral first
cohomology is $p$-adically separated. The additional comparison used here
is the known injection
\begin{equation}\label{eq-wf-rigid-convergent-injection}
 H^1_{\mathrm{rig}}(X/K)\lhook\joinrel\longrightarrow
 H^1_{\mathrm{conv}}(X/K)
\end{equation}
for every smooth finite-type $k$-scheme. This is the constant-coefficient
case of \citet[Theorem~3.2.1, p.~19]{CaroDAddezio}; their notation is
Definition~3.1.2, p.~18. The proof identifies degree-one cohomology with
extensions of the unit isocrystal and uses full faithfulness, as explained
there. We use this theorem only in degree one.

\begin{lemma}\label{lem-wf-integral-first-separated}
For every smooth separated finite-type $k$-scheme $X$, the module
$M=H^1(\CC_X,\OO)$ satisfies
\[
 \bigcap_{n\geq1}p^nM=0.
\]
The canonical map
$M\longrightarrow\varprojlim_n H^1(\CC_X,\OO/p^n\OO)$ is injective.
\end{lemma}
\begin{proof}
Flatness of every structural algebra makes
\begin{equation}\label{eq-wf-general-coefficient-sequence}
 0\longrightarrow\OO\xrightarrow{p^n}\OO
   \longrightarrow\OO/p^n\OO\longrightarrow0
\end{equation}
an exact sequence of sheaves on $\CC_X$. Its cohomology sequence identifies
the kernel of $M\to H^1(\CC_X,\OO/p^n\OO)$ with $p^nM$.

Let $\alpha$ belong to every $p^nM$, and represent it by an additive
$\OO$-torsor $P$. Its pushout $P_n$ under $\OO\to\OO/p^n\OO$ is trivial.
Choose compatible global sections $s_n$ of these torsors as follows.
Having chosen $s_n$, take any section of $P_{n+1}$. Its reduction differs
from $s_n$ by an element of $H^0(\CC_X,\OO/p^n\OO)$. By
Theorem~\ref{thm-wf-integral-rational-injection}, the reduction map on these
global sections is the surjection
\[
 \prod_i W_{n+1}(l_i)\longrightarrow\prod_i W_n(l_i).
\]
Subtract a lift of the difference to obtain $s_{n+1}$. This constructs the
compatible sections without choosing compatible divisions of $\alpha$ in $M$.

Choose a finite affine open cover $(U_i)$ of $X$ and smooth integral dagger
lifts $T_i=\Spwf B_i$. Meredith's affine acyclicity gives a section $t_i$
of $P$ on $T_i$. Write the value of $s_n$ in this trivialization as
\[
 s_n|_{T_i}=t_i\bmod p^n+f_{i,n},\qquad
 f_{i,n}\in B_i/p^nB_i.
\]
The quotient structural sheaf has this value because reduction of the
structural presheaf satisfies the Zariski covers defining $\CC_X$.
Compatibility gives $f_i\in\widehat B_i=\varprojlim_n B_i/p^nB_i$.
These functions are used in the completions; they need not be dagger
functions.

We verify that they split the image of $\alpha$ in convergent cohomology.
Let $I_i$ be the diagonal ideal in the weak tensor square of $B_i$, and put
\[
 D_i=(B_i\mathbin{\widehat\otimes^\dagger_W}B_i)/I_i^2.
\]
Via its first projection, this algebra is the $B_i$-module
$B_i\oplus\Omega^1_{B_i/W}$. Smoothness makes the differential module
finite projective, so $D_i$ is flat over $W$. Its reduction is a nilpotent
thickening of $U_i$; hence it is an object of $\CC_X$. Denote the two
maps to $T_i$ by $d_0,d_1$. The difference
$q_i=d_1^*t_i-d_0^*t_i$ has zero diagonal restriction. Its coefficient
in $I_i/I_i^2=\Omega^1_{B_i/W}$ is the one-form $\omega_i$ defining the
rational comparison of Theorem~\ref{thm-wf-nolift}.

Naturality of the single global section $s_n$ on this test gives
\[
 q_i+d_1^*f_{i,n}-d_0^*f_{i,n}=0\pmod {p^n},
 \qquad \omega_i+df_{i,n}=0\pmod {p^n}.
\]
The differential is $W$-linear and extends continuously to the
$p$-adic completions. Passing to the limit therefore gives
\begin{equation}\label{eq-wf-completed-local-primitive}
 \omega_i=-df_i
 \quad\hbox{in }\widehat{\Omega^1_{B_i/W}}.
\end{equation}

The overlap identities are equally necessary. On an overlap test used in
the degree-one comparison, pull the two local sections back and write
$g_{ij}=t_j-t_i$. The same global section $s_n$ satisfies
\[
 t_i+f_{i,n}=t_j+f_{j,n},\qquad
 g_{ij}=f_{i,n}-f_{j,n}\pmod {p^n}.
\]
All maps of structural algebras are $W$-linear and extend to their
completions. Thus, with the pullbacks understood,
\begin{equation}\label{eq-wf-completed-overlap-primitive}
 \widehat g_{ij}=f_i-f_j.
\end{equation}
These equalities hold on each of the overlap graph tests and refinements
used in the comparison, because they follow from naturality on $\CC_X$.
They do not require a common global lift or a flatness assertion for an
arbitrary dagger fibre product.

The image in convergent cohomology is represented by the completed
\v{C}ech--de Rham data $(\omega_i,\widehat g_{ij})$. Indeed, the
rigid comparison is characterized by these local forms and transition
functions, and forgetting overconvergence completes their local lifts.
This is also the extension interpretation used in the proof of
\citet[Theorem~3.2.1, p.~19]{CaroDAddezio}.
Put $h_i=-f_i$. Equations~\eqref{eq-wf-completed-local-primitive}
and~\eqref{eq-wf-completed-overlap-primitive} say
\[
 dh_i=\omega_i,\qquad h_j-h_i=\widehat g_{ij}.
\]
Consequently the completed data are a coboundary. In terms of the
extension of the unit isocrystal, these equations give horizontal local
lifts of its quotient section which agree on overlaps, and hence a
global splitting. Only the completed functions are needed for this step.
No comparison between entire integral sites is being used.

The convergent image of $\alpha$ is therefore zero.
Injection~\eqref{eq-wf-rigid-convergent-injection} makes its rigid image
zero, and Theorem~\ref{thm-wf-integral-rational-injection} gives $\alpha=0$.
Finally, the kernel of the map into the inverse limit is precisely the
intersection of the finite-level kernels $p^nM$, so it is zero as well.
\end{proof}

\begin{lemma}\label{lem-wf-complete-dvr-finite-rank}
Let $R$ be a complete discrete valuation ring with uniformizer $\pi$ and
fraction field $F$. A torsion-free $R$-module $N$ of finite rank satisfying
$\bigcap_{n\geq1}\pi^nN=0$ is finite free.
\end{lemma}
\begin{proof}
Induct on the rank $r$ and embed $N$ in $F^r$. The assertion is immediate
for $r=0$. For $r>0$, choose a coordinate projection with nonzero image
$J\subset F$ and kernel $N'$. The kernel has smaller rank and is separated,
since $\bigcap_n\pi^nN'\subset\bigcap_n\pi^nN$. By induction it is
finite free and therefore complete.

A nonzero $R$-submodule of $F$ is either $\pi^aR$ for an integer $a$, or
all of $F$. In fact bounded-below valuations have a smallest value, while
unbounded-below valuations place every element of $F$ in the submodule.
If $J=\pi^aR$, its freeness splits the projection and proves the claim.

If $J=F$, choose $x_n\in N$ with image $\pi^{-n}$ for $n\geq0$, and set
$a_n=\pi x_{n+1}-x_n\in N'$. Completeness of $N'$ gives convergent sums
\[
 b_n=\sum_{j\geq0}\pi^j a_{n+j}\in N',\qquad
 b_n-\pi b_{n+1}=a_n.
\]
Then $y_n=x_n+b_n$ satisfies $\pi y_{n+1}=y_n$ and still maps to
$\pi^{-n}$. Thus $y_0\ne0$ lies in every $\pi^nN$, a contradiction.
This excludes the second case and completes the induction. The proof uses
completeness of a finite free module, with no finiteness assumption on
the residue field.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm-wf-general-integral-finiteness}]
Theorem~\ref{thm-wf-integral-rational-injection} embeds
$M=H^1(\CC_X,\OO)$ in the finite-dimensional space
$H^1_{\mathrm{rig}}(X/K)$. It is therefore torsion-free of finite rank.
Lemma~\ref{lem-wf-integral-first-separated} proves its $p$-adic separation.
Apply Lemma~\ref{lem-wf-complete-dvr-finite-rank} to the complete discrete
valuation ring $W(k)$. This proves finite freeness and the stated rank
bound. It also proves $p$-adic completeness. The proof applies to every
finite collection of connected components, using their product of
constant rings; for the empty scheme the module is zero.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor-wf-coefficient-limit-cokernel}]
Write $M=H^1(\CC_X,\OO)$ and $H=H^2(\CC_X,\OO)$. The coefficient
sequences~\eqref{eq-wf-general-coefficient-sequence} give short exact sequences
\[
 0\longrightarrow M/p^nM\longrightarrow H^1(\CC_X,\OO/p^n\OO)
   \longrightarrow H[p^n]\longrightarrow0.
\]
In the map from the coefficient sequence for $n+1$ to that for $n$, the
map on the leftmost copy of $\OO$ is multiplication by $p$, and the map
on the middle copy is the identity. Naturality of the connecting
homomorphism therefore makes the transition on $H[p^n]$ multiplication
by $p$.

The maps $M/p^{n+1}M\to M/p^nM$ are surjective, so these short exact
sequences remain exact after taking inverse limits. Explicitly, lift a
compatible sequence in the right-hand terms one level at a time. The
compatibility error at level $n$ belongs to $M/p^nM$; lift it to
$M/p^{n+1}M$ and subtract it from the next chosen lift. This constructs
a compatible lift in the middle terms. The kernel is
$\varprojlim_n M/p^nM$, by termwise exactness.
Theorem~\ref{thm-wf-general-integral-finiteness} identifies this last module
canonically with $M$, since $W(k)$ is complete. The resulting injection
is the original coefficient map, proving the asserted exact sequence.
\end{proof}

For $X=\mathbb G_{m,k}$ the integral first group is zero although its
rigid first group is $K$. Finite freeness therefore does not make the
integral group a lattice spanning all of rigid cohomology. For
$X=\A^1_k$, the finite-coefficient classes of
Theorem~\ref{thm-wf-affine-second-torsion} give a nonzero Tate module in the
cokernel above. The general injectivity and the proper
ordinary-infinitesimal isomorphism are consequently different assertions.

\section{Infinite integral torsion on the affine line}
\label{sec-wf-affine-second-torsion}

This section proves Theorem~\ref{thm-wf-affine-second-torsion}. Finite coefficient systems can carry infinitely many compatible classes that have no integral weak-formal class above them. The construction works on every nilpotent test and gives integral second cohomology classes through the coefficient exact sequence.

Put $X=\A^1_k$, $F_n=\OO/p^n\OO$ and
\[
 I=\{m\geq1:p\nmid m\}.
\]
Constants give the usual $W$-action on integral cohomology and $W_n(k)$-action at coefficient level $n$. All sums indexed by $I$ in the injections below are direct sums, so each linear combination has finite support.

\begin{lemma}[Finite sums on nilpotent differences]\label{lem-wf-nilpotent-power-sum}
Let $R$ be a $W_n(k)$-algebra and let $a,b\in R$ have nilpotent difference. Then
\[
 U_n(a,b)=\sum_{j\geq0}\bigl(b^{p^j}-a^{p^j}\bigr)
\]
is an eventually finite sum. It is natural for ring maps, is compatible with reduction of coefficients, and satisfies
\[
 U_n(a,a)=0,\qquad U_n(a,b)+U_n(b,c)=U_n(a,c)
\]
whenever the three differences are nilpotent.
\end{lemma}

\begin{proof}
Write $\delta=b-a$ and choose $L\geq1$ with $\delta^L=0$. If $L=1$, every summand is zero. Otherwise expand $(a+\delta)^{p^j}-a^{p^j}$. Only terms with $1\leq r<L$ can survive. For sufficiently large $j$ we have $p^j\geq r$, and the integer identity
\[
 \binom{p^j}{r}=\frac{p^j}{r}\binom{p^j-1}{r-1}
\]
gives
\[
 v_p\!\left(\binom{p^j}{r}\right)\geq j-v_p(r).
\]
This lower bound is at least $n$ for all $1\leq r<L$ when $j$ is sufficiently large. Thus the entire summand is zero in $R$. The formula defining $U_n$ divides by no element of $R$; the displayed identity is only an estimate of integer coefficients. In particular the proof includes $p=2$.

For a triple, choose one truncation after the eventual bounds for its three differences. The cocycle identity is then termwise telescoping. Ring maps preserve every sufficiently long finite truncation. A sufficiently long truncation likewise computes the value before and after coefficient reduction. These observations prove all assertions.
\end{proof}

\subsection{Cocycles on all weak-formal tests}

Let $Y=\Spwf W[x]^\dagger$ be the standard smooth weak lift. Its associated sheaf covers the terminal sheaf of $\CC_X$. On an affine test $T=\Spwf B$, a pair of compatible maps to $Y$ gives two elements $a,b\in B$ lifting the coordinate on the same open of $X$. Their difference lies in the nilpotent reduction kernel. Thus $(b-a)^e\in pB$ for some $e$, and $b-a$ is nilpotent modulo $p^n$, of exponent at most $en$.

For each $m\in I$, the difference $b^m-a^m$ is divisible by $b-a$, and is also nilpotent modulo $p^n$. Lemma~\ref{lem-wf-nilpotent-power-sum} therefore defines
\[
 U_{m,n}(a,b)=U_n(a^m,b^m)\in B/p^nB=F_n(T).
\]
These values are natural on every test, including singular and nonreduced ones. The diagonal and triple identities give an additive $F_n$-valued cocycle on the sheaf products of the epimorphic cover $Y\to1$. Additive torsor descent produces a class
\[
 c_{m,n}\in H^1(\CC_X,F_n).
\]
The construction uses sheaf products; it does not require their representability by permitted weak-formal thickenings. Compatibility of the finite sums with reduction gives
\[
 c_{m,n+1}\longmapsto c_{m,n}.
\]
We write $c_m=(c_{m,n})_n$ for the resulting inverse-limit element.

\subsection{The same cocycles on the ordinary infinitesimal site}

Let $Y_n=\Spec W_n(k)[x]$. It is an object of $(X/W_n)_{\mathrm{inf}}$ and its associated sheaf covers the terminal sheaf locally: the coordinate on an open of $X$ lifts locally through every nilpotent thickening. For a pair of lifts $a,b$, their difference is nilpotent. For each $m\in I$, Lemma~\ref{lem-wf-nilpotent-power-sum} gives the additive cocycle $U_n(a^m,b^m)$ on the sheaf products of this cover. No flatness assumption on the ordinary infinitesimal test is needed. Additive torsor descent gives
\[
 d_{m,n}\in H^1((X/W_n)_{\mathrm{inf}},\OO).
\]
The same finite sums compute these cocycles after coefficient reduction, so the classes are compatible. Write $d_m=(d_{m,n})_n$.

\subsection{Independence at every finite coefficient level}

Fix $n\geq1$. Suppose that a finite $W_n(k)$-linear combination $\sum_m\lambda_m c_{m,n}$ is zero. A global trivialization, compared with the specified trivialization on $Y$, would give a function
\[
 g\in F_n(Y)=W_n(k)[x]
\]
whose coboundary is the corresponding sum of cocycles. The value of $F_n$ follows from the coefficient exact sequence and affine weak-Zariski acyclicity; reduction of a dagger series modulo $p^n$ is a polynomial.

For every $N\geq1$, the weak completion of
\[
 W[x,t]/(t^{N+1})
\]
is a permitted finite free diagonal test, with the two maps $x\mapsto x$ and $x\mapsto x+t$. The coboundary identity is
\[
 g(x+t)-g(x)
 =\sum_m\lambda_m\sum_{j\geq0}
       \bigl((x+t)^{mp^j}-x^{mp^j}\bigr)
       \pmod{t^{N+1}}
\]
in $W_n(k)[x,t]/(t^{N+1})$. It holds for every $N$. Algebraically setting $x=0$ in these polynomial identities gives the equality of formal series
\begin{equation}\label{eq-wf-affine-independent-series}
 g(t)-g(0)=\sum_m\lambda_m\sum_{j\geq0}t^{mp^j}
\end{equation}
in $W_n(k)[[t]]$. This substitution is an operation on the displayed ring identity; it asserts no morphism from a point to our open-subscheme site.

For distinct $m,m'\in I$, their exponent sets are disjoint. Indeed $mp^j=m'p^{j'}$ first gives $j=j'$ by taking $p$-adic valuations, then gives $m=m'$. If any $\lambda_m$ is nonzero, the coefficient of $t^{mp^j}$ on the right side of~\eqref{eq-wf-affine-independent-series} is that same nonzero $\lambda_m$ for every $j$. The left side is a polynomial. This is impossible even when $\lambda_m$ is a nonunit or a zero divisor in $W_n(k)$. Hence every $\lambda_m$ is zero.

The proof for the $d_{m,n}$ is identical and uses only allowed ordinary infinitesimal tests. A global splitting restricts on $Y_n$ to a polynomial $g\in W_n(k)[x]$. Pulling back to $\Spec W_n(k)[x,t]/(t^{N+1})$, with the two coordinate maps above, gives the same identity for every $N$. We have proved compatible $W_n(k)$-linear injections
\begin{equation}\label{eq-wf-affine-finite-injections}
\begin{aligned}
 \bigoplus_{m\in I}W_n(k)&\lhook\joinrel\longrightarrow
                    H^1(\CC_X,F_n),\\
 \bigoplus_{m\in I}W_n(k)&\lhook\joinrel\longrightarrow
                    H^1((X/W_n)_{\mathrm{inf}},\OO).
\end{aligned}
\end{equation}
The linearity uses the usual constant action, not a semilinear convention. This argument compares explicit cocycles in the two theories; it assumes no isomorphism between their full finite-level cohomology groups.

For a small example, take $p=2$, $n=1$ and specialize the polynomial identity to $x=0$. Modulo $t^9$, the classes indexed by $m=1$ and $m=3$ give respectively
\[
 t+t^2+t^4+t^8,\qquad t^3+t^6.
\]
Their supports are disjoint. Increasing the diagonal order keeps adding nonzero terms in the two disjoint exponent sets; a polynomial coboundary cannot account for either infinite tail. The preceding argument proves this simultaneously at every coefficient level, for every finite collection of indices and every perfect field.

\subsection{Integral degree two and the coefficient inverse limit}

The exact coefficient sequence
\[
 0\longrightarrow\OO\xrightarrow{p}\OO
       \longrightarrow F_1\longrightarrow0
\]
and Theorem~\ref{thm-wf-affine} give an injective connecting map
\[
 H^1(\CC_X,F_1)\lhook\joinrel\longrightarrow
                      H^2(\CC_X,\OO)[p].
\]
It is $W$-linear and hence $k$-linear on these $p$-killed groups. Composing with~\eqref{eq-wf-affine-finite-injections} at $n=1$ proves the asserted infinite-dimensional $p$-torsion. A finitely generated module over the DVR $W$ has finite-dimensional $p$-torsion over $k$, so $H^2(\CC_X,\OO)$ is not finitely generated over $W$.

The compatible systems $c_m$ and $d_m$ are respectively $W$-linearly independent. Indeed, if a finite relation with coefficients $a_m\in W$ vanishes in either inverse limit, its reduction at level $n$ and~\eqref{eq-wf-affine-finite-injections} give $a_m\in p^nW$ for every $m$ and every $n$. Separatedness of $W$ gives $a_m=0$. Thus
\begin{align*}
 \bigoplus_{m\in I}W&\lhook\joinrel\longrightarrow
             \varprojlim_nH^1(\CC_X,F_n),\\
 \bigoplus_{m\in I}W&\lhook\joinrel\longrightarrow
             \varprojlim_nH^1((X/W_n)_{\mathrm{inf}},\OO).
\end{align*}
Since integral weak-formal $H^1$ is zero, it cannot map isomorphically onto either inverse limit. We have constructed injections of direct sums; no interchange of an infinite direct sum and an inverse limit is being asserted.

\subsection{A divisible torsion submodule}

The construction also determines a large divisible submodule.
\begin{corollary}\label{cor-wf-affine-divisible-torsion}
There is a $W$-linear injection
\[
 \bigoplus_{m\in I}K/W\lhook\joinrel\longrightarrow
                  H^2(\CC_X,\OO).
\]
For every $n\geq1$, the subgroup killed by $p^n$ therefore contains a free $W_n(k)$-module with basis indexed by $I$.
\end{corollary}
\begin{proof}
Since $H^1(\CC_X,\OO)=0$, the coefficient sequence for $p^n$ has an injective connecting map
\[
 \delta_n:H^1(\CC_X,F_n)\lhook\joinrel\longrightarrow
                         H^2(\CC_X,\OO)[p^n].
\]
Write $x_{m,n}=\delta_n(c_{m,n})$. The diagram from the $p^{n+1}$ coefficient sequence to the $p^n$ sequence has multiplication by $p$ on its left copy of $\OO$, the identity on its middle copy, and reduction on its quotient. Naturality of the connecting maps gives
\[
                    p x_{m,n+1}=x_{m,n}.
\]
Consequently $a/p^n\bmod W\mapsto a x_{m,n}$ defines a $W$-linear map from the $m$-th copy of $K/W$ into $H^2$. It is independent of the denominator by the displayed identity, and of the representative because $p^n x_{m,n}=0$.

For a finite sum in the kernel choose a common denominator $p^N$. Its image is $\sum_m a_m x_{m,N}=0$. Injectivity of $\delta_N$ and independence of the $c_{m,N}$ imply that every $a_m$ is zero modulo $p^N$. Thus every original fraction is zero in $K/W$. This proves the asserted injection. Taking $p^n$-torsion gives the final assertion.
\end{proof}

This submodule is $p$-divisible and becomes zero after tensoring with $K$. It gives no nonzero rational second-cohomology class and no calculation of the full torsion subgroup.

Each finite ordinary diagonal truncation of the defining cocycle is algebraic: every coefficient in
\[
 \sum_{j\geq0}\bigl((x+t)^{p^j}-x^{p^j}\bigr)
        \in W_n(k)[x][[t]]
\]
is a finite sum by the binomial estimate, and the same holds with $x$ and $x+t$ replaced by their $m$th powers. These compatible finite-level values do not supply an integral dagger-valued cocycle on every weak test: such a cocycle would give a class in the zero group $H^1(\CC_X,\OO)$ and reduce to the nonzero classes just constructed.

These constructions finish the proof of Theorem~\ref{thm-wf-affine-second-torsion}. They rule out an affine inverse-limit argument for the proper comparison unless a separate global properness argument supplies the missing effectivity. They do not compute rational second cohomology or the projective-line cokernel in Proposition~\ref{prop-wf-projective-line-partial}.

\section{Integral first cohomology of a proper scheme}
\label{sec-wf-proper-integral}

We prove Proposition~\ref{prop-wf-proper-finiteness} and Theorem~\ref{thm-wf-proper-integral-comparison}. Throughout, $k$ is perfect and $W_n=W(k)/p^nW(k)$. The argument works with local smooth lifts and their transition maps. The complete comparison in the presence of a smooth proper global lift follows as a special case.

\begin{lemma}[An integral intersection]\label{lem-wf-integral-intersection}
Let $B$ be a flat, separated integral dagger $W$-algebra and let $\widehat B$ be its $p$-adic completion. Inside $\widehat B[1/p]$ one has
\[
 B[1/p]\cap\widehat B=B.
\]
\end{lemma}
\begin{proof}
Write a rational dagger element as $b/p^r$. If it belongs to $\widehat B$, then $b\in p^r\widehat B$. Noetherian adic completion gives
\[
 B/p^rB\simeq\widehat B/p^r\widehat B
\]
by \citet[Lemma~10.97.4, Tag~031C]{Stacks}; hence $b\in p^rB$. Flatness makes division by $p^r$ unique, and separatedness gives the displayed embeddings. The argument permits nilpotents in $B$.
\end{proof}

We first construct the integral map. The only descent issue not already
present for a global lift is independence of the different smooth affine
lifts. We make this issue explicit.

\begin{lemma}[Reduction on finite diagonals]\label{lem-wf-finite-diagonal-reduction}
For every smooth separated finite-type $X/k$ and every $n\geq1$, finite
ordinary diagonal reduction defines a canonical homomorphism
\[
 \rho_n:H^1(\CC_X,\OO)\longrightarrow
                 H^1((X/W_n)_{\mathrm{inf}},\OO).
\]
These maps commute with reduction in $n$ and with Zariski restriction.
\end{lemma}
\begin{proof}
Let $\mathcal T$ be an additive $\OO$-torsor. On a smooth affine open
$U$, choose a smooth algebraic lift $A$ and write $D=A^\dagger$.
The torsor is trivial on the weak-Zariski site of $\Spwf D$, so choose
a section $t_D$. Its difference on two maps $a_0,a_1:D\rightrightarrows B$
is a natural additive cocycle
\[
             u_D(a_0,a_1)=a_1^*t_D-a_0^*t_D.
\]
Evaluate it on every finite ordinary diagonal neighbourhood of $A$ and
reduce modulo $p^n$. These finite neighbourhoods are flat weak tests;
their reductions are the corresponding ordinary neighbourhoods of
$A_n=A/p^nA=D/p^nD$. The values are compatible with increasing the
neighbourhood, vanish on the diagonal, and satisfy the triple identity.

These data define a torsor on the ordinary infinitesimal site over $U$.
Indeed, for an affine nilpotent thickening $V\hookrightarrow T=\Spec R$
over $W_n$, a map $A_n\to R$ lifting the prescribed map to $V$ exists
locally by formal smoothness. A pair of such maps factors through some
finite ordinary diagonal neighbourhood, because its differences lie in
the nilpotent defining ideal. The displayed cocycle identifies the two
trivial additive torsors over $R$. The triple identity makes these
identifications transitive, so they descend on $T$ and are functorial
under maps of infinitesimal tests. Denote the resulting difference
function by $u_{D,n}(a_0,a_1)$.

We need one congruence before comparing different lifts. For an allowed
weak test $B$ and a compatible pair $a_0,a_1:D\rightrightarrows B$,
\begin{equation}\label{eq-wf-finite-diagonal-congruence}
 u_D(a_0,a_1)\bmod p^n
       =u_{D,n}(\bar a_0,\bar a_1).
\end{equation}
This equality is local on the prescribed open of the test.
Cover it by principal opens of $U$ and replace $D$ by the corresponding
dagger localization, so that the test and the lift have the same
prescribed open. The pair extends to that localization because its
denominators are units modulo the nilpotent reduction ideal.
Choose a finite diagonal $P_N$ of this localized lift through which the
pair modulo $p^n$ factors and form
\[
                    C=B\times_{B/p^nB}P_N.
\]
The proof of Lemma~\ref{lem-wf-detect} shows that $C$ is an allowed flat
weak test, finite over the localized $D$. Its two maps from $D$ project to the given
pair on $B$ and to the universal pair on $P_N$. Naturality of the torsor
difference gives equality of their values after mapping to $B/p^nB$.
This is exactly \eqref{eq-wf-finite-diagonal-congruence}; no vanishing
assumption is needed for this use of the fibre product. The local
identities glue to the stated congruence.

Now let $D'$ be a second smooth weak lift of the same open, with a
chosen section $t_{D'}$. After affine refinement there is a compatible
weak map $h:D\to D'$ lifting the identity on $U$: lift smooth
coordinates and then the \'etale presentation by the dagger Hensel
property, as in the paragraph following Lemma~\ref{lem-wf-detect}. Put
\[
                    g_h=t_{D'}-h^*t_D\in D'.
\]
On an ordinary infinitesimal test $R$ with choices
$a:D/p^nD\to R$ and $a':D'/p^nD'\to R$, the transition from the
trivialization from $D$ to the one from $D'$ is
\begin{equation}\label{eq-wf-mixed-lift-transition}
        a'(\bar g_h)+u_{D,n}(a,a'\bar h).
\end{equation}
To check compatibility with a change of $a'$, evaluate the difference
of the two sections on each finite diagonal of $D'$. It gives
\[
 u_{D',n}(a',b')=u_{D,n}(a'\bar h,b'\bar h)
                         +b'(\bar g_h)-a'(\bar g_h).
\]
Thus the transition intertwines the two finite-diagonal descent data.
The formula is also independent of $h$. For another lift $h'$,
\[
        g_{h'}-g_h=-u_D(h,h'),
\]
and \eqref{eq-wf-finite-diagonal-congruence} identifies its reduction
with $-u_{D,n}(\bar h,\bar h')$. The change in the second term of
\eqref{eq-wf-mixed-lift-transition} is its opposite, by the cocycle
identity. A change of $a$ or $a'$ is precisely the finite-diagonal
identification already used to define the two infinitesimal torsors.
Thus \eqref{eq-wf-mixed-lift-transition} is an isomorphism of those torsors.

The transition maps also satisfy the cocycle identity on three lifts.
For compatible maps $D\xrightarrow h D'\xrightarrow k D''$, their
differences satisfy $g_{kh}=g_k+k(g_h)$, directly from the three chosen
sections of $\mathcal T$. Substitution in
\eqref{eq-wf-mixed-lift-transition}, together with additivity of the
finite-diagonal differences, gives the required composition identity.
Independence of the selected weak maps then gives it for arbitrary
choices. These identities apply on affine refinements of overlaps and
therefore glue the local infinitesimal torsors over $X$.

Changing a chosen section $t_D$ only changes its cocycle by the
coboundary of a function in $D/p^nD$. The construction consequently
depends only on the class of $\mathcal T$, is additive, and is
compatible with both open restriction and coefficient reduction.
This proves the lemma.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop-wf-proper-finiteness}]
Forget the divided powers on an object of the crystalline site.
This is a functor from crystalline tests to ordinary infinitesimal
tests, and restriction of the torsors in the lemma supplies compatible
classes
\[
          c_n\in H^1_{\mathrm{cris}}(X/W_n).
\]
The direction of this map is ordinary infinitesimal to crystalline
cohomology. The same map is described at the start of
\citet[p.~314]{Ogus}.

For smooth proper $X$, \citet[Theorem~7.24.2--3, pp.~7-31--7-32]{BerthelotOgus} give the classical proper crystalline finiteness and inverse-limit statements. Over $W$ the crystalline complex is perfect and
derived $p$-complete, with
\[
 R\Gamma_{\mathrm{cris}}(X/W)
       \simeq R\varprojlim_n R\Gamma_{\mathrm{cris}}(X/W_n).
\]
The finite-level cohomology groups are finite $W_n$-modules.
For explicit statements, see \citet[Section~60.24, Remarks~60.24.10,
60.24.12 and~60.24.13, Tags~07MI, 07MX and~07MY]{Stacks}; these are
the proper crystalline finiteness and inverse-limit results.
For each fixed $n$, the images of the groups at higher levels in
$H^0_{\mathrm{cris}}(X/W_n)$ form a descending sequence of submodules
of a finite-length module. They stabilize. Hence the degree-zero
inverse system is Mittag--Leffler, its first derived limit vanishes,
and the inverse-limit exact sequence gives
\[
 H^1_{\mathrm{cris}}(X/W)
          \simeq\varprojlim_n H^1_{\mathrm{cris}}(X/W_n).
\]
In particular $(c_n)$ determines a unique integral class
$\iota_X([\mathcal T])$. This construction is canonical and $W$-linear.

We verify its rational compatibility before proving injectivity.
Trivialize $\mathcal T$ on smooth affine weak lifts as in the lemma.
Its first ordinary diagonal coefficient is the closed one-form used
in the rational comparison of Theorem~\ref{thm-wf-nolift}. Restricting its
ordinary stratification to divided-power diagonals gives that same
connection on the $p$-adically completed lift. On overlaps the two
connections differ by $d\bar g_h$, and their rational versions differ
by $dg_h$; these are the transition functions in
\eqref{eq-wf-mixed-lift-transition}. The local maps and overlap maps are
therefore the identical maps from weak de Rham forms to completed
crystalline de Rham forms. This is the construction of the proper
smooth rigid--crystalline comparison
\citep[Proposition~1.9, author version pp.~13--14]{Berthelot}. It follows, with the same signs
for the chosen torsor differences, that
\[
 \iota_X([\mathcal T])\otimes1
 =\operatorname{comp}_{\mathrm{rig},\mathrm{cris}}
       \bigl(\operatorname{comp}_{\mathrm{weak},\mathrm{rig}}
          ([\mathcal T]_{\mathbf Q})\bigr).
\]
The proper rigid--crystalline comparison is an isomorphism. The
coefficient map to rational weak-site cohomology is injective by
Theorem~\ref{thm-wf-integral-rational-injection}. Consequently
$\iota_X([\mathcal T])=0$ forces $[\mathcal T]=0$.

Finally, $H^1_{\mathrm{cris}}(X/W)$ is finite over the Noetherian DVR
$W$. Its submodule $H^1(\CC_X,\OO)$ is therefore finite. This submodule
is torsion-free by Theorem~\ref{thm-wf-integral-rational-injection}, and
hence free. Its rank bound follows from its injection into rational
rigid cohomology. The empty scheme gives the zero module and is
included.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm-wf-proper-integral-comparison}]
The reduction map is defined by Lemma~\ref{lem-wf-finite-diagonal-reduction}.
Its composite with ordinary-infinitesimal to crystalline cohomology is
the injection of Proposition~\ref{prop-wf-proper-finiteness}. It is consequently
injective. We prove surjectivity, keeping track of the integral lattices.

Let $(c_n)$ be a compatible sequence on the right. Choose an
infinitesimal $\OO$-torsor $\mathcal T_1$ representing $c_1$. Recursively
choose a representative $\mathcal T_{n+1}$ of $c_{n+1}$ and an isomorphism
from its reduction to $\mathcal T_n$. Such an isomorphism exists because
the classes agree. Composing these isomorphisms makes the entire tower
compatible. We use no surjectivity of transition maps in cohomology.

Choose a finite cover by smooth affine opens $U_i$, smooth algebraic
lifts $A_i$, and their dagger completions $D_i$. Evaluation of the tower
on $A_i/p^nA_i$ gives extensions of the free module of rank one by itself.
They split as modules on each affine. The splittings can be made
compatible in $n$: after a splitting at level $n+1$ is chosen, its
difference from the prescribed splitting at level $n$ is a function in
$A_i/p^nA_i$, which lifts to level $n+1$. Translate by such a lift.
The inverse limit therefore has a basis on
$\widehat D_i=\varprojlim_nD_i/p^nD_i$ preserving the extension maps.
Its ordinary finite-diagonal stratifications have coefficients in the
completed finite-diagonal rings, with all their identities.

Restriction to crystalline tests gives a compatible crystalline
extension. Proper crystalline completeness and the Mittag--Leffler
argument used in Proposition~\ref{prop-wf-proper-finiteness} give its class
\[
                         c\in H^1_{\mathrm{cris}}(X/W).
\]
The proper smooth rigid--crystalline comparison and
Theorem~\ref{thm-wf-nolift} provide a rational weak-site torsor $\mathcal P$
whose class maps to $c\otimes1$. Trivialize $\mathcal P$ on each
$\Spwf D_i$.

We spell out the consequence of this equality of rational classes.
For smooth affine lifts and their finite intersections, the completed
crystalline de Rham resolution computes crystalline cohomology. Its
\v Cech--de Rham complex has degree-zero terms $\widehat D_i$; in degree
one an extension is recorded by its connection forms and its transition
functions on the completed divided-power overlaps. This is the usual
crystalline Poincar\'e lemma and descent, as in
\citet[Proposition~60.21.3, Tag~07LG; Lemma~60.21.4, Tag~07LH; Remark~60.24.4, Tag~07MN]{Stacks}.
The rational weak extension gives a class in this same resolution.
Locally its closed one-form has bounded denominators. In smooth
coordinates its normalized Taylor primitive has coefficients whose
denominators lose at most $v_p(m)$ in total degree $m$, by the radial
integration construction in Section~\ref{sec-wf-smooth-rational}.
Replacing an ordinary monomial $\xi^\nu$ by
$\nu!\xi^{[\nu]}$ therefore makes the coefficients tend to zero
$p$-adically as $|\nu|$ tends to infinity. Its Taylor entry is consequently
an element of the completed divided-power overlap after inverting $p$.
Its identities follow from the same identities before completion.
The maps from weak forms to this resolution are the maps in
\citet[Proposition~1.9, author version pp.~13--14]{Berthelot}.
There are finitely many affine terms in each degree, so localization
at $p$ commutes with the complex and with its cohomology.

Thus equality of the two degree-one classes means that their difference
is the coboundary of a degree-zero cochain
\[
                           h_i\in\widehat D_i[1/p].
\]
Equivalently, translation by $h_i$ identifies their local completed
rational extensions, preserving both the submodule and quotient, the
connections, and the overlap identifications. This assertion concerns
completed de Rham extensions, not localization of the structure sheaf
on finite-level crystalline tests. Those tests have $p$-torsion
coefficients.

Choose $g_i\in D_i[1/p]$ with $h_i-g_i\in\widehat D_i$. Such a choice
always exists: write $h_i=p^{-N_i}a_i$ with $a_i\in\widehat D_i$, lift
$a_i$ modulo $p^{N_i}$ to $a'_i\in D_i$, and take $g_i=p^{-N_i}a'_i$.
Here $D_i/p^{N_i}D_i=\widehat D_i/p^{N_i}\widehat D_i$.
Translate the rational weak trivialization by $g_i$, with the sign that
makes its remaining comparison with the integral formal trivialization
equal to $h_i-g_i$.

In these new trivializations the ordinary Taylor coefficients of
$\mathcal P$ are integral in every completed finite-diagonal ring.
Indeed the original tower has that integrality, and translation by an
element of $\widehat D_i$ changes its finite-diagonal entry by the
difference of two integral pullbacks. The completed rational comparison
preserves the connection. In characteristic zero the normalized
ordinary Taylor stratification is uniquely determined, degree by
degree, by this connection. Hence the ordinary Taylor entries of
$\mathcal P$ agree with those of the translated integral tower after
completion and inversion of $p$; the latter entries are integral.

Consider now any allowed weak test $B$ and compatible pair of maps
from $D_i$. The rational weak torsor gives an element
$u_B\in B[1/p]$. Its completed Taylor evaluation lies in $\widehat B$:
the coordinate differences generate an ideal nilpotent modulo $p$,
so every integral formal Taylor series converges $p$-adically on these
differences. This completed value agrees with the image of $u_B$ by
the rational Taylor comparison. The elementary intersection identity
\[
                    B[1/p]\cap\widehat B=B
                         \quad\hbox{inside }\widehat B[1/p]
\]
of Lemma~\ref{lem-wf-integral-intersection} now gives $u_B\in B$.
Its naturality and additive identity follow from those of $\mathcal P$
and the injection $B\hookrightarrow B[1/p]$.

For overlaps we first restrict to a graph, rather than equip an
arbitrary weak test with divided powers. On a common affine open choose
a compatible weak map $h:D_i\to D_j$. Its graph induces a map from
the completed divided-power overlap to $\widehat D_j$: the defining
ideal of the special-fibre diagonal maps into $p\widehat D_j$, which
has the canonical divided powers. The completed comparison identity
therefore gives an identity of transition functions on
$\widehat D_j$. The original tower has integral transition functions,
and its changes $h_i-g_i$ and $h_j-g_j$ are integral after completion.
Consequently the rational weak transition $g_h\in D_j[1/p]$ lies in
$\widehat D_j$, hence in $D_j$ by the intersection lemma.

For an arbitrary weak test $B$ with maps $a:D_i\to B$ and
$a':D_j\to B$, its transition is now
\[
                         a'(g_h)+u_{D_i}(a,a'h).
\]
Both terms are integral by what was just proved. This is the same
mixed-lift formula as in Lemma~\ref{lem-wf-finite-diagonal-reduction};
its independence of $h$ and its triple identity follow there, or from
the identities of the rational torsor and $B\hookrightarrow B[1/p]$.
Thus every overlap map is integral without evaluating a divided-power
series on an arbitrary weak test. The local integral torsors glue to
an $\OO$-torsor on $\CC_X$.

Its finite-diagonal reductions recover $(c_n)$. On each chart the
remaining formal comparison $h_i-g_i$ is integral, so reduction modulo
$p^n$ is a regular function on $A_i/p^nA_i$ and gives an isomorphism
of the ordinary infinitesimal torsors. The completed comparison was
compatible on overlaps, hence these isomorphisms glue. This proves
surjectivity. Finiteness and freeness follow from
Proposition~\ref{prop-wf-proper-finiteness}.
\end{proof}

\subsection*{The \'etale interpretation and the vanishing criterion}

For the further comparison, assume that $k$ is algebraically closed and that $X$ has a smooth proper lift $\mathcal X/W$. No connectedness hypothesis is needed. At each level $X$ is proper and embeds in the smooth $W_n(k)$-scheme $\mathcal X_n=\mathcal X\times_WW_n$. Ogus's Corollary~4.7, p.~314, applies and gives the natural isomorphism
\[
 H^1_{\et}\bigl(X,\underline{W_n(k)}\bigr)
      \simeq H^1\bigl((X/W_n)_{\mathrm{inf}},\OO\bigr).
\]
The stated hypotheses of Ogus's corollary impose no connectedness condition. Equivalently, write $X$ as its finite disjoint union of open-and-closed connected components. Over the algebraically closed field these are geometrically connected. Every ordinary nilpotent thickening splits along these components, as does every \'etale object, so both cohomology groups decompose as finite products; the natural comparisons respect them. The empty case gives zero. These natural maps commute with coefficient reduction, and finite products commute with the inverse limit. Taking their inverse limits proves the second isomorphism of Theorem~\ref{thm-wf-proper-integral-comparison}. This step uses the published finite-level comparison. We have constructed the first map and its inverse explicitly; no interchange of $H^1$ with an inverse limit of coefficient sheaves was needed.

Under the geometrically connected hypotheses of Corollary~\ref{cor-wf-proper}, if $H^1_{\et}(X,\mathbf F_p)=0$, every continuous homomorphism from the \'etale fundamental group to the discrete additive group $W_n(k)$ is zero. Its image would otherwise be a nonzero finite abelian $p$-group and would have a quotient $\mathbf F_p$, contradicting the hypothesis. Thus every term in the \'etale inverse limit is zero. Theorem~\ref{thm-wf-proper-integral-comparison} gives $H^1(\CC_X,\OO)=0$, proving Corollary~\ref{cor-wf-proper} with its stated hypotheses.

The inverse-limit infinitesimal and \'etale relationship is already present in \citet[Remark~4.10 and Corollary~4.11, p.~315]{Ogus}. The comparison established in this section is the passage from the specified flat weak-formal site to that compatible finite-level system. Its proof uses proper crystalline finiteness, the rational comparison and approximation of completed functions; it does not require a global lift for the ordinary-infinitesimal comparison.

\begin{remark}[An arithmetic boundary]\label{rem-wf-perfect-etale-boundary}
The further constant-coefficient \'etale formula cannot be extended unchanged to every perfect field. Take $k=\mathbf F_p$, $\mathcal X=\Spec\mathbf Z_p$ and $X=\Spec\mathbf F_p$. The weak site has the terminal object $\Spwf\mathbf Z_p$, whose underlying space has one point. Its nonempty Zariski covering is trivial, so every structural-sheaf torsor has a section there and $H^1(\CC_X,\OO)=0$. The same argument on the ordinary infinitesimal site uses its terminal object $\Spec(\mathbf Z/p^n)$ and gives zero at each finite level.

On the \'etale site, the finite separable extensions of $\mathbf F_p$ have cyclic Galois groups generated by Frobenius. Their inverse limit is $\widehat{\mathbb Z}$. The Galois description of \'etale objects, \citet[Lemma~58.2.2, Section~58.2, Tag~04JI]{Stacks}, therefore gives
\[
 H^1_{\et}(\Spec\mathbf F_p,\mathbb Z/p^n)
   =\operatorname{Hom}_{\rm cont}
          (\widehat{\mathbb Z},\mathbb Z/p^n)
   =\mathbb Z/p^n.
\]
The coefficient-reduction limit is $\mathbb Z_p$. Thus the first isomorphism of Theorem~\ref{thm-wf-proper-integral-comparison} holds in this example, while the proposed arithmetic \'etale replacement would give a different answer.
\end{remark}

\section{The elliptic counterexample}

The example exhibits both sides of the failed proper comparison by direct calculations.

The Weierstrass discriminant of $y^2=x^3-x$ is $64$, a $3$-adic unit, so its projective model is a smooth proper elliptic curve over $W(\overline{\mathbf F}_3)$. On the special fibre, a nonzero invariant differential is $dx/y$ up to a nonzero scalar. In characteristic three the equation gives
\[
 \frac{dx}{y}
 =\left(\frac{x}{y}\right)^3dx
   -\left(\frac1y\right)^3x\,dx.
\]
The Cartier formula and its semilinear adjointness to Frobenius are recalled by \citet[\S\S3.1--3.4]{AchterHowe}, with credit there to Serre. The operator kills both $dx$ and $x\,dx$, since it selects the exponents congruent to $2$ modulo $3$. Its semilinearity therefore kills the displayed invariant differential. By Serre duality, Frobenius on $H^1(E,\OO_E)$ is zero.

The Artin--Schreier sequence is exact on the \'etale site \citep[Section~59.63, Tag~0A3J]{Stacks}:
\[
 0\longrightarrow\mathbf F_3\longrightarrow\OO_E
    \xrightarrow{F-1}\OO_E\longrightarrow0.
\]
On $H^0(E,\OO_E)=k$, the map $a\mapsto a^3-a$ is onto because $k$ is algebraically closed. On $H^1(E,\OO_E)$ the map $F-1$ is minus the identity. Its kernel is zero, and hence $H^1_{\et}(E,\mathbf F_3)=0$. Corollary~\ref{cor-wf-proper} gives $H^1(\CC_E,\OO)=0$.

For the lift, the degree-one Hodge sequence is
\[
 0\longrightarrow H^0(\mathcal E,\Omega^1_{\mathcal E/W})
 \longrightarrow H^1_{\dR}(\mathcal E/W)
 \longrightarrow H^1(\mathcal E,\OO_{\mathcal E})
 \longrightarrow0.
\]
Both outer modules are free of rank one. To verify that there is no intervening differential, $d$ vanishes on global constants. For the remaining differential $H^1(\OO)\to H^1(\Omega^1)$, flat base change identifies its generic fibre with the corresponding map on a smooth proper curve over $K$. That field-level map is zero by \citet[Lemma~50.20.3, Tag~0FW6]{Stacks}. Its integral target is torsion-free, so the integral map is zero as well. Thus the displayed sequence is exact integrally. It splits as a sequence of $W$-modules because its right term is free. Its middle term is $W^2$, which proves Corollary~\ref{cor-wf-elliptic}.

An explicit basis is obtained by a second standard computation.
Let $D$ be the zero section. The identification of
\citet[Theorem~6.3, p.~4]{Poonen} gives
\[
 H^1_{\dR}(\mathcal E/W)
   \simeq\Gamma(\mathcal E,\Omega^1_{\mathcal E/W}(2D))
   =W\frac{dx}{2y}\oplus W\frac{x\,dx}{2y}.
\]
Indeed $dx/(2y)$ generates the invariant differentials, and
$\Gamma(\mathcal E,\OO(2D))$ has basis $1,x$ in this
Weierstrass model: $x$ has pole order two and $y$ has pole
order three at $D$, and the equation reduces every polynomial
to degree at most one in $y$. The two types of resulting
monomials have distinct pole orders. This also proves the
integral rank-two assertion and specifies its generators.

\section{A degree-two class on the projective line}

The affine first-cohomology calculation has a higher-degree consequence on this same site. It gives a nonzero subspace of the second rational group, together with an exact description of the remaining unknown.

\begin{proposition}\label{prop-wf-projective-line-partial}
Let $k$ be any perfect field of positive characteristic and set $F=\OO[1/p]$. On $X=\mathbb P^1_k$ take the ordered standard cover $U_0=\A^1_x$, $U_\infty=\A^1_y$, with intersection $T=\mathbb G_{m,k}$ in coordinate $x$ and $y=x^{-1}$. Then
\[
 H^0(\CC_X,F)=K,\qquad H^1(\CC_X,F)=0.
\]
The connecting map for this cover gives a short exact sequence
\[
 0\longrightarrow K\xrightarrow{\delta}
 H^2(\CC_X,F)\longrightarrow Q\longrightarrow0,
\]
where
\begin{gather*}
 Q=\ker(r_0-r_\infty),\\
 r_0-r_\infty:
 H^2(\CC_{U_0},F)\oplus H^2(\CC_{U_\infty},F)
 \longrightarrow H^2(\CC_T,F).
\end{gather*}
Here $r_0,r_\infty$ are open restrictions, including inversion in the second coordinate convention. The element $1\in K$ corresponds to the residue-one logarithmic class of Proposition~\ref{prop-wf-rational} before applying $\delta$. In particular $H^2(\CC_X,F)$ is nonzero.
\end{proposition}
\begin{proof}
For an open subset $V\subset X$, define a sheaf of sets $E_V$ by assigning a singleton to a test whose underlying open is contained in $V$, and the empty set otherwise. This is a sheaf because containment in $V$ is local for the allowed weak-formal Zariski coverings. The nilpotent reduction kernel makes the weak-formal test and its specified open have the same underlying topological space. The empty test has singleton value, as its empty covering requires.

The sheaf $E_V$ is a subobject of the terminal sheaf. The localization at $E_V$ is the topos of $\CC_V$: its objects are precisely the tests whose underlying affine open lies in $V$, with the same morphisms and coverings. Its coefficient sheaf is again $F$. This identifies cohomology over $E_V$ with $H^q(\CC_V,F)$; it does not require $V$ itself to be an object of the original site. The general localization statement is \citet[Section~7.43, Tag~08LT, Lemma~7.43.3]{Stacks}.

We have $E_{U_0}\cap E_{U_\infty}=E_T$, and the first two subterminal sheaves cover the terminal sheaf. Indeed their inverse images cover every weak-formal test; principal affine refinements are permitted objects. Thus their pushout over $E_T$ is the terminal sheaf after sheafification. The site Mayer--Vietoris triangle of \citet[Lemma~21.26.4, Tag~0EVZ; Lemma~21.26.3, Tag~0EVY]{Stacks} yields
\begin{align*}
 \cdots&\longrightarrow H^{q-1}(\CC_T,F)
 \longrightarrow H^q(\CC_X,F)\\
 &\longrightarrow H^q(\CC_{U_0},F)\oplus H^q(\CC_{U_\infty},F)\\
 &\longrightarrow H^q(\CC_T,F)\longrightarrow\cdots.
\end{align*}

For either standard affine lift, a global section is determined by its value $f$ in the rational dagger algebra: the represented smooth lift covers the terminal sheaf. Naturality on the square-zero diagonal, using $x\mapsto x$ and $x\mapsto x+\epsilon$, forces $df=0$. The unique power-series or Laurent-series expression in characteristic zero then makes $f$ constant. Conversely constants define sections on all tests. Hence the degree-zero groups for $U_0,U_\infty,T$ are all $K$.

Their degree-zero restriction difference is $(a,b)\mapsto a-b$, which is surjective. Proposition~\ref{prop-wf-rational} gives zero for both affine-line first groups and $K$ for the intersection's first group, with the stated residue normalization. The long exact sequence now gives $H^0(\CC_X,F)=K$, $H^1(\CC_X,F)=0$, the injection $\delta$, and the displayed exact cokernel.
\end{proof}

The equality $H^2(\CC_{\mathbb P^1_k},F)=K$ is equivalent to the vanishing of this particular kernel $Q$, which is not proved here. Vanishing of $H^2(\CC_{\A^1_k},F)$ would suffice; the exact sequence alone does not make that stronger assertion necessary. This consequence therefore does not establish a full higher comparison. No identification with a Chern class or assertion about integral second cohomology is needed.

A represented affine weak-formal object is distinct from the whole site over an affine scheme. To make this distinction precise, let $S$ be the represented sheaf of a smooth affine lift which covers the terminal sheaf. The descent spectral sequence of \citet[Lemma~21.13.2, Tag~079Z]{Stacks} has
\[
 E_1^{r,s}=H^s(S^{r+1},F)
       \ \Longrightarrow\ H^{r+s}(\CC_U,F).
\]
The products are sheaf products: they parametrize tuples of compatible maps into each allowed test and are not asserted to be represented by allowed weak-formal objects. Higher acyclicity of these multiple-lift sheaves and a comparison of the resulting cochain complex with the dagger de Rham complex are not proved here; the degree-one detector does not give them.

\section{Ordinary extension across a smooth boundary}
\label{sec-wf-smooth-divisor-restriction}

We establish the smooth-boundary ordinary extension assertions
used in Theorem~\ref{thm-wf-snc-boundary-restriction}, on the
exact site of Definition~\ref{def-wf-site}. Throughout this section put
\[
 M(Y)=H^1(\CC_Y,\OO),\qquad W_n=W/p^nW.
\]
The maps $\rho_n$ are the ordinary finite-diagonal reductions of
Lemma~\ref{lem-wf-finite-diagonal-reduction}. The boundary is smooth,
but neither it nor the ambient scheme is assumed to have a global
Witt lift. Only small affine coordinate charts will be lifted.

There are two extension problems. First, the normal Taylor
coefficients force an integral primitive with a finite principal
part modulo every $p^n$. In higher dimension we must also show
that every transverse and mixed Taylor coefficient becomes
regular. Second, the local ordinary torsors must glue and remain
compatible in $n$. An all-orders regularity argument proves that
isomorphisms of ordinary torsors extend uniquely across the
smooth divisor. This supplies both kinds of compatibility.
These arguments need no properness. They produce ordinary
finite-coefficient torsors with their prescribed restrictions.

\subsection{Detecting equality by ordinary reductions}

The following consequence of separation permits the last comparison
without an inverse-limit isomorphism on a nonproper scheme.

\begin{lemma}[Detection by ordinary reductions]
\label{lem-wf-curve-reduction-detection}
For every smooth separated finite-type $k$-scheme $X$, the map
\[
 M(X)\longrightarrow
 \varprojlim_n H^1((X/W_n)_{\mathrm{inf}},\OO),
 \qquad \alpha\longmapsto(\rho_n(\alpha))_n,
\]
is injective.
\end{lemma}
\begin{proof}
For each $n$ there is a homomorphism
\[
 \kappa_n:H^1((X/W_n)_{\mathrm{inf}},\OO)
       \longrightarrow H^1(\CC_X,\OO/p^n\OO)
\]
obtained by restricting an ordinary infinitesimal torsor to the
reductions of weak tests. To verify that this restriction is defined,
let $(V,\Spwf B)$ be a weak test and let
$J=\ker(B\to\OO_X(V))$. There is an integer $N$ with
$J^N\subset pB$, and therefore $J^{Nn}\subset p^nB$.
Thus $V\hookrightarrow\Spec(B/p^nB)$ is a nilpotent thickening over
$W_n$. The algebra $B/p^nB$ is of finite type: every presenting
integral dagger series becomes a polynomial modulo $p^n$.

Weak-formal Zariski opens and ordinary opens of $\Spec(B/p^nB)$
have the same underlying space, and dagger localization reduces to
ordinary localization. Restriction consequently takes a locally
trivial ordinary additive torsor to an additive
$\OO/p^n\OO$-torsor on $\CC_X$. It respects sums and isomorphisms
of torsors, giving $\kappa_n$.

Its composite with $\rho_n$ is coefficient reduction. Indeed,
choose sections on smooth affine weak lifts. Congruence
\eqref{eq-wf-finite-diagonal-congruence} says that their differences
on every weak test reduce to the ordinary finite-diagonal
differences evaluated on $B/p^nB$. Formula
\eqref{eq-wf-mixed-lift-transition} identifies the transition
functions between different local lifts. Hence the two torsors
have identical local descent data. If all $\rho_n(\alpha)$ vanish,
all coefficient reductions of $\alpha$ vanish. The injection in
Lemma~\ref{lem-wf-integral-first-separated} gives $\alpha=0$.
\end{proof}

\subsection{Smooth boundary charts and principal parts}

Let $Y$ be smooth and separated of finite type over $k$, and
let $D\subset Y$ be a smooth effective Cartier divisor.
If $D$ is empty there is no boundary calculation. Otherwise,
around any point of $D$ choose an affine open $V$ and a local
equation $t$ for $D\cap V$. Smoothness of $Y$ and $D$ makes
$dt$ part of a basis of the relative cotangent space. Choose
functions $y=(y_2,\ldots,y_d)$ whose differentials complete
this basis. After shrinking $V$, the map
\[
             V\longrightarrow\A^d_k,
             \qquad (t,y_2,\ldots,y_d),
\]
is \'etale and $D\cap V$ is exactly $t=0$.
This construction works at nonrational points; it does not
extend the ground field. Shrink further to a standard
\'etale presentation, as in
\citet[Lemma~29.37.14, Tag~02GT]{Stacks}, and write
$A_0=\OO_Y(V)$.

Here is the local lift explicitly. Lift the finitely many
coefficients of the defining equations and the chosen
localization elements from $k[t,y]$ to $W[t,y]$, and invert
the determinant of the lifted Jacobian as well.
The resulting standard \'etale $W[t,y]$-algebra $A$ has
$A/pA=A_0$. This is also the lifting assertion for an
arbitrary surjection in
\citet[Lemma~10.143.10, Tag~04D1]{Stacks}.
The nilpotent-invariance argument below will be applied
only to the finite quotients by powers of $t$.
Set
\[
 \begin{gathered}
 A_n=A/p^nA,\qquad C=A/tA,\qquad R_n=C/p^nC,
 \qquad R=\varprojlim_nR_n,\\
 E=A^\dagger,\qquad B=(A[t^{-1}])^\dagger,
 \qquad V^*=V\setminus D.
 \end{gathered}
\]
The two weak completions give allowed flat tests over $V$ and
$V^*$. Their reductions are $A_n$ and $A_n[t^{-1}]$.
The coefficient algebra $C$ is \'etale over $W[y]$, hence
$W$-flat; it need not be finite over $W$.

The ring $R$ is $p$-torsion-free and separated, and
$R/p^nR=R_n$. Here is a direct verification of the points
that will matter below. If $px=0$ in $R$, the component of
$x$ modulo $p^{m+1}$ belongs to $p^mC/p^{m+1}C$, by
$p$-torsion-freeness of $C$. Its component modulo $p^m$ is
zero for every $m$, so $x=0$. The projection $R\to R_n$ is
surjective, since the transitions are surjective. If its
value on $x$ is zero, divide the component of $x$ modulo
$p^{m+n}$ by $p^n$. Flatness makes the quotient well defined
modulo $p^m$, and these quotients are compatible in $m$.
They define $y\in R$ with $x=p^ny$, proving the reduction
assertion. Separation is part of the inverse-limit construction.

There are compatible $W_n[y,t]$-algebra isomorphisms
\begin{equation}\label{eq-wf-curve-boundary-jets}
 A_n/t^mA_n\simeq R_n[t]/(t^m)\qquad(n,m\geq1).
\end{equation}
Both sides are \'etale over $W_n[y,t]/(t^m)$ and reduce
modulo $t$ to the same $R_n$. The equivalence of \'etale
algebras under a nilpotent quotient gives the unique
isomorphism inducing the identity there; see
\citet[Lemma~15.11.2, Tag~0ALI]{Stacks}. Uniqueness gives
compatibility in $m$ and $n$. Consequently
\[
                 \widehat{A_n}^{\,(t)}\simeq R_n[[t]].
\]
This is a formal coefficient construction, not a chosen
embedding of $C$ or $R$ into $A$.

Flatness over $W_n[y,t]$ makes $t$ a nonzerodivisor on
$A_n$. Localization at $t$ is therefore injective on
$A_n$ and every finite free $A_n$-module. Let
\[
 \theta_n:A_n[t^{-1}]\longrightarrow R_n((t))
\]
be the map given by the displayed completion. We need
only its following exact principal-part property;
no injectivity into the Laurent ring is asserted.

\begin{lemma}[Regularity and principal parts]
\label{lem-wf-curve-principal-parts}
An element $q\in A_n[t^{-1}]$ belongs to $A_n$ if and only if
$\theta_n(q)\in R_n[[t]]$. Every finite negative Laurent
polynomial over $R_n$, modulo $R_n[[t]]$, is the image of an
element of $A_n[t^{-1}]$.
\end{lemma}
\begin{proof}
One direction of the first assertion is immediate. For the
other, write $q=a/t^m$. Regularity of its expansion says
that the image of $a$ in $R_n[[t]]$ is divisible by $t^m$.
Isomorphism~\eqref{eq-wf-curve-boundary-jets} makes its class
in $A_n/t^mA_n$ zero. Thus $a=t^ma'$ in $A_n$, and
$q=a'$ after localization.

If a finite negative polynomial $h$ has pole order at most
$m$, then $t^mh$ determines a class in $R_n[t]/t^m$.
Lift it through~\eqref{eq-wf-curve-boundary-jets} to $a\in A_n$.
The function $a/t^m$ has the required principal part.
These arguments take place in the complete finite quotient
rings, retaining every $p$-power nilpotent.
\end{proof}

\subsection{Integral primitives from every diagonal order}

We now extract the boundary information from the cocycle of a weak
torsor. Define the auxiliary ring
\[
 \mathcal E_R=\varprojlim_n R_n((t)).
\]
Its elements have unique expressions
$\sum_{r\in\mathbb Z}c_rt^r$, where $c_r\in R$ and
$v_p(c_r)\to+\infty$ as $r\to-\infty$; there is no
growth requirement in the positive direction. At any fixed
coefficient level there are only finitely many negative terms,
so the ordinary Laurent products at these levels define
multiplication in $\mathcal E_R$. Equivalently their
coefficient sums converge $p$-adically. This ring is
$p$-torsion-free and $p$-adically separated. Here $v_p(c)\geq m$
means $c\in p^mR$; $R$ need not be a discrete valuation ring
or a field. Only this divisibility bound and its behavior under
addition and multiplication are used.

Reduction of $B$ modulo every $p^n$ gives a compatible map
\[
 \theta:B\longrightarrow\mathcal E_R,
 \qquad E\longrightarrow R[[t]].
\]
These rings serve only to examine coefficients of functions on
the allowed tests. We evaluate no weak-site torsor on
$\mathcal E_R$ or $R[[t]]$.

For $b\in B$, the negative coefficients of $\theta(b)$ satisfy
\begin{equation}\label{eq-wf-curve-negative-bound}
 v_p([t^r]\theta(b))\geq\epsilon(-r)-c
                 \qquad(r<0)
\end{equation}
for some $\epsilon>0$ and $c$. To see this directly, choose
finitely many $W$-algebra generators $z_1,\ldots,z_s$ of $A$.
Represent $b$ by an integral overconvergent series
$\sum_{\nu,j}c_{\nu,j}z^\nu t^{-j}$, with
\[
 v_p(c_{\nu,j})\geq\epsilon(|\nu|+j)-c.
\]
Each $z_i$ has an integral expansion in $R[[t]]$. A term can
contribute to a negative exponent $r$ only when $j\geq-r$;
every such contribution has the lower bound in
\eqref{eq-wf-curve-negative-bound}. The coefficient sums converge
because the original coefficients have a positive linear
bound in total degree. The nonarchimedean inequality gives
the asserted estimate.

For $j\geq0$ put
\[
 \Delta_j\Bigl(\sum_r c_rt^r\Bigr)
       =\sum_r\binom rj c_rt^{r-j}.
\]
Generalized binomial coefficients are integers for negative
as well as nonnegative $r$, so these operators preserve
$\mathcal E_R$ and commute with reduction modulo $p^n$.
On $A_n$ they are the Taylor operators of the \'etale
coordinate $t$, and on $B$ they are obtained from finite
ordinary diagonals. Formal \'etaleness identifies those
diagonals with truncated polynomial rings in the coordinate
difference. The precise principal-parts assertion is
\citet[Lemmas~10.150.3 and~10.150.7, Section~10.150,
Tag~00UP]{Stacks}. Uniqueness of nilpotent lifts fixes the
coefficient algebra $R_n$, which is \'etale over $W_n[y]$.
For the normal displacement the coordinates $y$ are fixed.
The full coordinate Taylor maps also preserve $A_n$; their
normal and transverse operators commute. These statements
follow from the same unique nilpotent lifting property.
Consequently the coordinate Taylor operators become the
displayed operators after applying $\theta_n$, and the same
holds for $\theta$ by passage to the inverse limit.

Let $P$ be an additive $\OO$-torsor on the punctured chart. Affine
weak-formal acyclicity gives a section $e$ on $\Spwf B$.
Restrict its finite-diagonal differences to normal displacements,
keeping the transverse coordinates $y$ fixed. They give a
compatible formal series
\[
 u(t,z)=\sum_{j\geq1}u_jz^j,\qquad u_j\in B.
\]
For a fixed order $N$, the diagonal algebra is
$B[z]/z^{N+1}$, obtained by setting the transverse differences
to zero; it is finite free over $B$ and is an
allowed flat weak test. The series is notation for this
compatible family of finite values. It does not introduce
an infinite diagonal as a test. Finite triple diagonals give
\begin{equation}\label{eq-wf-curve-boundary-cocycle}
 u(t,z+w)=u(t,z)+u(t+z,w).
\end{equation}

\begin{lemma}[An integral boundary primitive]
\label{lem-wf-curve-integral-primitive}
Write $a=u_1$ and $\theta(a)=\sum_r a_rt^r$.
Then $a_{-1}=0$, and for every nonzero integer $r$ the
coefficient $b_r=a_{r-1}/r$ belongs to $R$.
With $b_0=0$, the series $b=\sum_r b_rt^r$ belongs to
$\mathcal E_R$, its negative coefficients satisfy a
positive linear valuation bound, and
\[
 \theta(u_j)=\Delta_jb\qquad(j\geq1).
\]
\end{lemma}
\begin{proof}
Differentiate the finite-order identity
\eqref{eq-wf-curve-boundary-cocycle} in $w$ at zero.
At every order this gives
\begin{equation}\label{eq-wf-curve-cocycle-derivative}
 j u_j=\Delta_{j-1}a\qquad(j\geq1).
\end{equation}
The coefficient of $t^{-j}$ after applying $\theta$ is
\[
 j[t^{-j}]\theta(u_j)=(-1)^{j-1}a_{-1}.
\]
Taking $j=p^m$ shows that $a_{-1}$ lies in $p^mR$ for
every $m$. Since $R$ is separated, $a_{-1}=0$.

For $r\ne0$, first regard $b_r=a_{r-1}/r$ as an element
of $R[1/p]$. Taking the coefficient of $t^{r-j}$ in
\eqref{eq-wf-curve-cocycle-derivative} and dividing in
characteristic zero gives
\begin{equation}\label{eq-wf-curve-binomial-coefficient}
 [t^{r-j}]\theta(u_j)=\binom rj b_r.
\end{equation}
Write $r=p^v m$, with $p\nmid m$, allowing $m$ to be
negative, and take $j=p^v$. The identity
\[
 (1+Z)^r=(1+Z^{p^v})^m
          \quad\hbox{in }\mathbb F_p[[Z]]
\]
also holds for negative $m$, by taking inverses of units.
Its coefficient of $Z^{p^v}$ is $m\bmod p$. Thus
$\binom r{p^v}$ is a $p$-adic unit. The left side of
\eqref{eq-wf-curve-binomial-coefficient} is integral, so
$b_r\in R$. In particular the argument includes negative
powers and $p=2$. For instance, the exponent $r=-p^v$
is detected at order $p^v$ by a binomial coefficient
congruent to $-1$ modulo $p$.

Estimate \eqref{eq-wf-curve-negative-bound} applied to $a$
loses at most $v_p(r)\leq\log_p|r|$ on division by $r$.
For negative $r$, this logarithmic loss is absorbed by
decreasing the positive linear slope and increasing the
constant. Hence $b_r\to0$ $p$-adically as $r\to-\infty$,
and the negative part still satisfies a positive linear
bound. The positive coefficients are integral by the
same binomial argument and need no growth condition in
$\mathcal E_R$. Thus $b\in\mathcal E_R$.

Formula \eqref{eq-wf-curve-binomial-coefficient}, with the
vanishing residue already proved, now compares every
coefficient and gives $\theta(u_j)=\Delta_jb$ for
all $j$. Equivalently,
\[
 \theta(u(t,z))=b(t+z)-b(t)
              \quad\hbox{in }\mathcal E_R[[z]],
\]
where substitution means coefficientwise Taylor
expansion. The identities hold after inverting $p$
by the coefficient calculation, and hold integrally
because both sides are integral and $\mathcal E_R$
is $p$-torsion-free.
\end{proof}

The use of overconvergence in this proof is necessary.
A merely $p$-adically vanishing negative tail can lose
that property on division by integers with unbounded
$p$-adic valuation. The positive linear bound prevents
this loss. If $b_-$ denotes the negative part of $b$,
then $b_-\bmod p^n$ is a finite Laurent polynomial at
every coefficient level, while $b-b_-\in R[[t]]$.
The coefficients in $R$ are not being regarded
as functions in $A$. Lemma~\ref{lem-wf-curve-principal-parts}
is what permits their finite principal parts to be lifted
to functions on the punctured chart.

\subsection{Regularity of ordinary torsor isomorphisms}

First we isolate why ordinary Taylor coefficients detect poles
even at one finite coefficient level. The first derivative
alone would not suffice there.

\begin{lemma}[All-orders regularity and full faithfulness]
\label{lem-wf-smooth-divisor-full-faithfulness}
If $h\in A_n[t^{-1}]$ and $\Delta_jh\in A_n$ for every
$j\geq1$, then $h\in A_n$.
More generally, let $Y$ be smooth over $k$ and let $Z$ be a
smooth effective Cartier divisor. For every $n$, restriction
from $(Y/W_n)_{\mathrm{inf}}$ to
$((Y\setminus Z)/W_n)_{\mathrm{inf}}$ is fully faithful
on additive structural-sheaf torsors: every isomorphism
between the restrictions of two such torsors extends uniquely.
In particular restriction on their first cohomology groups
is injective. Essential surjectivity is not asserted.
\end{lemma}
\begin{proof}
Write $\theta_n(h)=\sum_r c_rt^r$; its negative tail is
finite. For each $r<0$, take $j=p^{v_p(r)}$.
The binomial calculation in
\eqref{eq-wf-curve-binomial-coefficient} shows that
$\binom rj$ is a unit in $W_n$. Since $\Delta_jh$ is
regular, its coefficient at $t^{r-j}$ vanishes. That
coefficient is exactly $\binom rj c_r$, so $c_r=0$.
Lemma~\ref{lem-wf-curve-principal-parts} gives $h\in A_n$.
This argument uses a scalar unit in $W_n$, so it is valid
even when the coefficient ring $R_n$ is nonreduced.

The torsor assertion is local along $Z$. Choose a smooth
boundary chart and its lift $A_n$ as above. Evaluate the
two ordinary torsors on $\Spec A_n$. Their restrictions
to the Zariski site of this affine thickening are
quasi-coherent additive torsors and have sections.
These sections give regular finite-diagonal cocycles.
On $\Spec A_n[t^{-1}]$ the given isomorphism is
translation by some $h\in A_n[t^{-1}]$.
Intertwining the two cocycles says that every Taylor
coefficient of its coboundary is regular; in particular,
$\Delta_jh\in A_n$ for every positive normal order.
The first assertion makes $h$ regular.

Translation by $h$ now intertwines the full cocycles
before localization. At each finite order their
intertwining identity holds after inverting $t$, and
the finite coordinate diagonal ring is finite free
over $A_n$. The injectivity of its localization
therefore proves the identity before inverting $t$.
The ordinary finite-diagonal reconstruction in
Lemma~\ref{lem-wf-finite-diagonal-reduction} extends this
to every nilpotent test, without a flatness assumption
on that test. It supplies the desired isomorphism on
the whole chart, agreeing with the given one on its
punctured open.

The extension is unique because a regular translation
function zero after localization is zero. On overlaps
one can refine to another smooth boundary chart and
evaluate both ordinary torsors on that chart's lift.
The same uniqueness proves agreement of the resulting
isomorphisms. Thus this argument includes differing
coordinate charts and differing local lifts. It also
extends the triple-overlap identities. Zariski descent
gives the global assertion on $Y$. A torsor that becomes
trivial is isomorphic to the trivial torsor after
restriction; extending that isomorphism proves the
stated injection on first cohomology.
\end{proof}

\subsection{Regularizing transverse and mixed differences}

An integral normal primitive has been constructed, but a
higher-dimensional torsor has differences in every coordinate.
We now check all of them.

\begin{lemma}[Local extension of a weak torsor's reductions]
\label{lem-wf-smooth-divisor-local-extension}
Let $P$ be an additive weak $\OO$-torsor on $V^*$.
For every $n$, its ordinary reduction $\rho_n(P)$ extends
to an ordinary infinitesimal $\OO$-torsor on $V$.
The assertion concerns reductions of this weak torsor;
it does not assert extension of arbitrary ordinary classes.
\end{lemma}
\begin{proof}
Use the section $e$ on $\Spwf B$ and its normal primitive
$b$ above. Its full finite-diagonal difference can be written
\[
 \mathfrak u(t,y;z,\eta),
 \qquad \mathfrak u(t,y;z,0)=u(t,z),
\]
where $z$ is the normal increment and $\eta$ is the tuple
of transverse increments. This denotes compatible finite
polynomials, with no infinite-order test object implied.
Let $T_n$ be the concrete ordinary torsor obtained from
these reductions, with the section $e_n$ induced by $e$.

The negative part $b_-\bmod p^n$ is finite. Choose
$q_n\in A_n[t^{-1}]$ with that principal part by
Lemma~\ref{lem-wf-curve-principal-parts}. Replace $e_n$ by
$e_n-q_n$. Its normal coefficients are
\begin{equation}\label{eq-wf-curve-regular-cocycle}
 u'_{n,j}=u_j\bmod p^n-\Delta_jq_n.
\end{equation}
Their expansions are the Taylor coefficients of
$b\bmod p^n-\theta_n(q_n)\in R_n[[t]]$, so they are
regular by Lemma~\ref{lem-wf-curve-principal-parts}.

Write $\mathfrak u'_n$ for the adjusted full cocycle,
$v'(t,y;z)=\mathfrak u'_n(t,y;z,0)$ for its normal
part, and $w'(t,y;\eta)=\mathfrak u'_n(t,y;0,\eta)$.
The two orders of a normal and a transverse displacement
give, at every finite order,
\[
 \begin{split}
 w'(t+z,y;\eta)-w'(t,y;\eta)
   =v'(t,y+\eta;z)-v'(t,y;z).
 \end{split}
\]
Every coefficient of $v'$ is in $A_n$, and the
transverse Taylor operators preserve $A_n$.
For each transverse multi-index $\nu$, comparison of
$z^j\eta^\nu$ therefore gives
\[
              \Delta_j w'_\nu\in A_n
                     \qquad\text{for every }j\geq1.
\]
The first assertion of
Lemma~\ref{lem-wf-smooth-divisor-full-faithfulness}
makes $w'_\nu$ regular. Finally the cocycle identity
in the order normal then transverse gives
\[
 \mathfrak u'_n(t,y;z,\eta)
       =v'(t,y;z)+w'(t+z,y;\eta).
\]
All its coefficients are regular because both the
normal and transverse Taylor operators preserve $A_n$.
For any chosen $j$ and $\nu$ the calculation takes place
on a finite diagonal of sufficiently large order;
there is no uniform finite-order cutoff.

These regular coefficients obey the zero-diagonal,
triple-cocycle and order-compatibility identities on
$V$. Indeed, those identities already hold on $V^*$.
Every finite multiple-diagonal ring in the chosen
coordinates is finite free over $A_n$, and localization
at $t$ is injective. The identities therefore hold
before localization as well.

For completeness, let $V'\hookrightarrow\Spec Q$ be
any affine ordinary nilpotent thickening over $W_n$.
Formal smoothness lifts its map from $A_n$ locally to
$Q$. Two choices differ in the nilpotent defining
ideal, so factor through a sufficiently high finite
ordinary diagonal. The regular cocycle identifies
their trivial additive torsors over $Q$, and the
triple identity makes these identifications transitive.
Zariski descent glues them and makes the construction
functorial in the test. This is the ordinary
construction in Lemma~\ref{lem-wf-finite-diagonal-reduction},
now applied to the extended coefficients. The ring
$Q$ need not be flat. The gauge $q_n$ identifies this
extension with $T_n$ on $V^*$, as required.
\end{proof}

\subsection{Ordinary gluing without properness}

\begin{lemma}\label{lem-wf-smooth-boundary-ordinary-gluing}
Let $Y$ be smooth and separated of finite type over $k$,
and let $D\subset Y$ be a smooth effective Cartier divisor,
possibly empty or disconnected. The concrete ordinary
reductions of a weak additive $\OO$-torsor on $Y\setminus D$
extend to a coherent family of ordinary torsors on $Y$,
with their specified identifications on $Y\setminus D$.
These extensions and their coefficient-transition
isomorphisms are unique up to the unique isomorphisms
preserving those identifications.
\end{lemma}
\begin{proof}
Write $U=Y\setminus D$ and let $T_n$ be the concrete
ordinary reductions of the weak torsor, with their
natural coefficient-transition isomorphisms.
Choose the preceding affine charts along $D$.
Lemma~\ref{lem-wf-smooth-divisor-local-extension} extends
$T_n$ on each chart, with its punctured identification.
On an overlap, compose the specified identifications
through $T_n$. Lemma~\ref{lem-wf-smooth-divisor-full-faithfulness}
extends the resulting isomorphism uniquely across $D$.
The triple identity holds by uniqueness, since it holds
on $U$. Ordinary Zariski descent glues these extensions
and $T_n$ on $U$ to a torsor $T'_n$ on $Y$.

Reduce $T'_{n+1}$ to level $n$. Its specified
identification on $U$ gives an isomorphism there to
$T'_n$. Full faithfulness extends that isomorphism
uniquely over $Y$. Every further composite agrees
by the same uniqueness. Thus the tower is coherent.
The same argument proves uniqueness with the fixed
identifications. The principal-part representatives
need not have been chosen compatibly. No surjectivity
of a cohomology transition map is used.
For empty $D$ all statements are identities.
\end{proof}

This lemma constructs ordinary torsors only. It does
not make their inverse system effective as a weak
torsor on a nonproper $Y$. The following section
extends these ordinary torsors across the crossings
before applying proper comparison on the original $X$.

\section{Restriction across a union of smooth divisors}
\label{sec-wf-snc-boundary-restriction}

We first prove the proper strict normal-crossings case of
Theorem~\ref{thm-wf-snc-boundary-restriction} by extending ordinary
infinitesimal torsors across intersections. The residue argument
then removes properness, and its local assembly gives the theorem
for arbitrary intersections of smooth components. Throughout, $W_n=W/p^nW$ and
$M(Y)=H^1(\CC_Y,\OO)$. The ordinary infinitesimal site has
no divided powers, and its nilpotent targets need not be flat.

The local smooth-boundary calculation of the preceding section
extends the ordinary reductions of a weak torsor. After that step,
the extension across a crossing is entirely an ordinary
finite-coefficient argument. We first prove the needed assertion
for a smooth center of codimension two. Properness enters only
after the ordinary torsors have reached the original ambient scheme.

\subsection{Two normal coordinates and their principal parts}

Let $Y$ be smooth and separated of finite type over $k$, and let
$Z\subset Y$ be smooth and closed of pure codimension two.
Near any point of $Z$, choose an affine chart $V$ with an
\'etale coordinate map
\[
 V\longrightarrow\A^d_k,
 \qquad (x,y,z_3,\ldots,z_d),
 \qquad Z\cap V=V(x,y).
\]
Indeed, the conormal sequence makes the differentials of two
local defining equations independent; extend them to a cotangent
basis and shrink. This construction applies at nonrational points.
Lift a standard \'etale presentation, its localizers, and its
Jacobian determinant to obtain an \'etale $W[x,y,z]$-algebra $A$
with special fibre $V$, as in the smooth-boundary construction.
This is lifting across the surjection $W[x,y,z]\to k[x,y,z]$;
it makes no assertion that its kernel is nilpotent.
Put
\[
 A_n=A/p^nA,\qquad C_n=A_n/(x,y),\qquad
 V_n^\circ=D(x)\cup D(y)\subset\Spec A_n.
\]
The ring $A_n$ is flat over $W_n[x,y,z]$, and $C_n$ is
\'etale over $W_n[z]$.

For every $N\geq1$, nilpotent invariance of \'etale algebras gives
compatible isomorphisms
\begin{equation}\label{eq-wf-snc-rectangular-jets}
 A_n/(x^N,y^N)\simeq C_n[x,y]/(x^N,y^N).
\end{equation}
Both sides are \'etale over $W_n[z,x,y]/(x^N,y^N)$ and reduce
modulo $(x,y)$ to $C_n$. The isomorphism inducing the identity
there is unique, so the isomorphisms commute with decreasing
$N$ and with coefficient reduction. We use the same
nilpotent-invariance result as in
\eqref{eq-wf-curve-boundary-jets}. In particular the $(x,y)$-adic
completion is $C_n[[x,y]]$. No embedding $C_n\to A_n$ is
asserted or needed.

\begin{lemma}[Functions and double-negative principal parts]
\label{lem-wf-snc-coordinate-algebra}
Restriction gives
\[
 A_n\xrightarrow{\sim}\Gamma(V_n^\circ,\OO).
\]
The same assertion holds for every finite free $A_n$-module.
Moreover, the additive quotient
\[
 Q_n=\frac{A_n[1/(xy)]}{A_n[1/x]+A_n[1/y]}
\]
has the coefficient description
\begin{equation}\label{eq-wf-snc-double-negative}
 Q_n\simeq\bigoplus_{a,b\geq1}C_nx^{-a}y^{-b}.
\end{equation}
If every positive normal Hasse coefficient $\Delta_x^j q$ of
$q\in Q_n$ is zero, then $q=0$.
\end{lemma}
\begin{proof}
The two-open cover expresses the first assertion as
\[
 A_n[1/x]\cap A_n[1/y]=A_n
 \quad\hbox{inside }A_n[1/(xy)].
\]
Flatness over the polynomial base makes $x,y$ nonzerodivisors.
It also makes multiplication by $y^M$ injective on $A_n/x^NA_n$:
tensor multiplication by $y^M$ on $W_n[x,y,z]/(x^N)$
over $W_n[x,y,z]$ with the flat algebra $A_n$.
If $a/x^N=b/y^M$, clearing denominators gives
$y^Ma=x^Nb$, hence $a\in x^NA_n$. The common fraction is
therefore in $A_n$. The finite free assertion follows
componentwise. These arguments retain all nilpotents in $W_n$.

There is an exact direct-limit description
\[
 Q_n\simeq\varinjlim_N A_n/(x^N,y^N),
 \qquad a\longmapsto xy a
 \quad\hbox{between consecutive levels}.
\]
The numerator $a$ at level $N$ represents $a/(x^Ny^N)$.
Every fraction admits such a denominator. If it lies in the sum
of the two one-coordinate localizations, clearing a sufficiently
large common denominator puts its later numerator in
$(x^L,y^L)$. Conversely a numerator in that ideal gives a
fraction in the indicated sum. This proves both the kernel
and surjectivity assertions.

Apply~\eqref{eq-wf-snc-rectangular-jets}. A polynomial with each
exponent less than $N$, divided by $x^Ny^N$, is a finite
double-negative Laurent polynomial over $C_n$. The transition
multiplying the numerator by $xy$ preserves those monomials.
This proves~\eqref{eq-wf-snc-double-negative}, with unique
coefficients and finite support for each element.

The normal Taylor maps, fixing $y,z$, preserve both localized
summands, so their Hasse coefficients act on $Q_n$. In the
formal coordinates they fix $C_n$. To justify this last point
at order $j$, compare the coefficient inclusion and its
translate in
\[
 C_n[[x,y]][\epsilon]/(x^N,y^N,\epsilon^{j+1}).
\]
The combined ideal $(x,y,\epsilon)$ is nilpotent, and both
maps from the \'etale $W_n[z]$-algebra $C_n$ reduce to the
identity modulo that ideal. Formal \'etale uniqueness makes
them equal. Passage over $N$ proves the assertion in the
completion. The translation need not preserve $(x^N,y^N)$
alone. Each fixed Hasse order lowers coordinate-adic order
by at most that order, so its action on the completion is
well defined. It follows, or can be checked on sufficiently
high finite rectangular quotients, that
\begin{equation}\label{eq-wf-snc-hasse-principal-parts}
 \Delta_x^j(c x^{-a}y^{-b})
       =\binom{-a}{j}c x^{-a-j}y^{-b}.
\end{equation}
This calculation does not use the completion as a site object.

Fix a coefficient $c_{a,b}$ of $q$, and set $j=p^{v_p(a)}$.
Write $-a=p^v m$ with $p\nmid m$. In $\mathbb F_p[[T]]$,
\[
 (1+T)^{-a}=(1+T^{p^v})^m,
\]
also for negative $m$, by inversion of formal units.
The coefficient at $T^{p^v}$ is $m\bmod p$. Hence
$\binom{-a}{j}$ is a unit in $W_n$.
The coefficient at $x^{-a-j}y^{-b}$ in $\Delta_x^j q$
has only the source $c_{a,b}$. Its vanishing forces
$c_{a,b}=0$. This holds for every coefficient. It includes
$p=2$ and requires no field or reducedness assumption on $C_n$.
\end{proof}

The quotient in~\eqref{eq-wf-snc-double-negative} removes terms
regular in either normal coordinate. It is not the larger
quotient $A_n[1/(xy)]/A_n$, for which formal tangential
coefficients need not have algebraic principal-part lifts.
Only finite rectangular jets were used above.

\subsection{Ordinary torsors across a smooth codimension-two center}

\begin{lemma}[Finite-coefficient codimension-two extension]
\label{lem-wf-snc-codimension-two}
Let $Y$ be smooth and separated of finite type over $k$, and let
$Z\subset Y$ be smooth, closed, and of pure codimension two,
possibly empty or disconnected. For every $n\geq1$, restriction
is an equivalence of groupoids of additive structural-sheaf
torsors
\[
 \operatorname{Tor}_{\OO}((Y/W_n)_{\mathrm{inf}})
 \longrightarrow
 \operatorname{Tor}_{\OO}(((Y\setminus Z)/W_n)_{\mathrm{inf}}).
\]
Every specified isomorphism extends uniquely. These unique
extensions commute with coefficient reduction, including all
compositions in a compatible tower.
\end{lemma}
\begin{proof}
We first prove existence on the coordinate chart above.
Let $P$ be an ordinary torsor on $V\setminus Z$.
Its evaluations on $\Spec A_n[1/x]$ and $\Spec A_n[1/y]$
are additive Zariski torsors on affine schemes, so choose
sections $s_x,s_y$ by affine quasi-coherent acyclicity
\citep[Lemma~30.2.2, Tag~01XB]{Stacks}, which applies also to
nonreduced affine schemes.

Write $h=s_y-s_x\in A_n[1/(xy)]$. The normal finite-diagonal
differences of $s_x,s_y$ have coefficients in $A_n[1/x]$
and $A_n[1/y]$, respectively. Their difference is the
coboundary of $h$. Thus
\[
       \Delta_x^j[h]=0\quad\hbox{in }Q_n
                    \qquad(j\geq1).
\]
These identities follow from actual pullbacks of the
ordinary torsor on each finite nilpotent thickening.
Lemma~\ref{lem-wf-snc-coordinate-algebra} gives $[h]=0$.
Write $h=b_x+b_y$ with $b_x\in A_n[1/x]$ and
$b_y\in A_n[1/y]$. Then $s_x+b_x$ and $s_y-b_y$ agree.
They give a section $s$ on the evaluation thickening
$V_n^\circ$. This does not assert that $P$ is trivial
on the entire infinitesimal site.

Consider all finite-diagonal differences of $s$, using
both normal coordinates and every transverse coordinate.
In \'etale coordinates the order-$q$ diagonal algebra is
\[
 A_n[\xi_1,\ldots,\xi_d]/(\xi_1,\ldots,\xi_d)^{q+1},
\]
a finite free $A_n$-module. Formal \'etale uniqueness
identifies its second map with coordinate translation.
Finite triple neighborhoods have the analogous description
with two sets of differences and are finite free as well.
By Lemma~\ref{lem-wf-snc-coordinate-algebra}, every difference
coefficient extends uniquely across $x=y=0$.
This includes all normal, transverse, and mixed coefficients.
The zero-diagonal, additive triple, and order-compatibility
identities extend by injectivity of restriction on the
same finite free modules. Every order is handled on the
same affine chart.

These data construct an ordinary torsor on $V$.
Explicitly, for any affine nilpotent thickening
$V'\hookrightarrow\Spec Q$ over $W_n$, formal smoothness
gives local lifts $A_n\to Q$ of its prescribed map.
Two choices differ in the nilpotent defining ideal and
therefore factor through a sufficiently high finite diagonal.
The extended cocycle identifies their trivial additive
torsors, and its triple identity makes the identifications
transitive. Zariski descent gives a functorial torsor on
all ordinary tests, exactly as in
Lemma~\ref{lem-wf-finite-diagonal-reduction}.
No flatness of $Q$ is required. Over $V\setminus Z$ these
are the original differences of $s$, so the construction
comes with a specified isomorphism to $P$.

For full faithfulness, take two ordinary torsors already
defined on $V$ and choose sections of their evaluations
on $\Spec A_n$. An isomorphism on $V\setminus Z$ is
translation by a function in $\Gamma(V_n^\circ,\OO)=A_n$.
Its identities intertwining the full finite-diagonal
cocycles extend by the same restriction injectivity.
The reconstruction on arbitrary nilpotent tests makes
this translation an isomorphism over $V$; its inverse
is translation by the negative function. Uniqueness
follows because a regular function zero on $V_n^\circ$
is zero. This proves the local equivalence.

Now cover a neighborhood of $Z$ by these charts.
On overlaps the specified identifications with the
original torsor give an isomorphism away from $Z$.
After a further coordinate refinement both ordinary
torsors can be evaluated on that chart's smooth lift.
Local full faithfulness extends the isomorphism uniquely.
Uniqueness gives agreement on refinements and the
triple-overlap identity. Ordinary Zariski descent glues
the local extensions with the original torsor away from
$Z$, and proves global full faithfulness as well.
The original local lifts need not be isomorphic.

Finally, let a tower on $Y\setminus Z$ have its specified
coefficient-transition isomorphisms. Choose extensions
at each level. The reduction of a level-$(n+1)$ extension
and the level-$n$ extension have that specified
isomorphism on the complement. Full faithfulness extends
it uniquely over $Y$. All composites agree by uniqueness,
since their restrictions agree. Thus the coefficient
transitions are coherent. No surjectivity of cohomology
transition maps or derived-limit vanishing is required.
The empty-center case is the identity throughout.
\end{proof}

\subsection{Adding the boundary intersections}

\begin{proof}[The proper strict normal-crossings case of Theorem~\ref{thm-wf-snc-boundary-restriction}]
Assume that $X$ is proper and $D$ has strict normal crossings.
Write $D=\bigcup_iD_i$ for its finitely many smooth components.
If $D$ is empty, restriction is the identity.
List the nonempty scheme-theoretic pairwise intersections
as $Z_1,\ldots,Z_m$. The strict normal-crossings coordinates
make each $Z_a$ smooth of pure codimension two; it may be
disconnected. Define
\[
 Y_a=X\setminus\bigcup_{b>a}Z_b\quad(0\leq a\leq m),
 \qquad C_a=Z_a\cap Y_a\quad(1\leq a\leq m).
\]
Thus $Y_m=X$, and $Y_0$ omits all pairwise intersections.
The boundary $E=D\cap Y_0$ is a disjoint union of smooth
effective Cartier divisors, hence is itself smooth, and
$Y_0\setminus E=U$. At each subsequent step $C_a$ is
closed in $Y_a$ and open in the smooth codimension-two
scheme $Z_a$, and
\begin{equation}\label{eq-wf-snc-center-filtration}
             Y_{a-1}=Y_a\setminus C_a.
\end{equation}
This holds at triple and higher intersections as well:
points on later centers remain excluded until those
centers are added. The centers need not be disjoint;
an empty $C_a$ gives an identity step.

Represent $\alpha\in M(U)$ by a weak additive torsor $P$,
and retain its concrete ordinary reductions $P_n$ with
their natural coefficient-transition isomorphisms.
Lemma~\ref{lem-wf-smooth-boundary-ordinary-gluing} on
$(Y_0,E)$ extends them to a coherent family of ordinary
torsors on $Y_0$, with specified identifications over $U$.
This lemma is applied to the original weak torsor $P$.

Apply Lemma~\ref{lem-wf-snc-codimension-two} successively
to $(Y_a,C_a)$. It extends the ordinary torsors at each
coefficient level and uniquely extends their specified
transition isomorphisms. All composites remain compatible.
At the final step this gives ordinary torsors $T_n$ on
$(X/W_n)_{\mathrm{inf}}$, with coherent reductions and
specified isomorphisms
\[
                  T_n|_U\simeq P_n.
\]
If there are no pairwise intersections, the initial
smooth-boundary step already gives these torsors on $X$.
Every intermediate extension is on an ordinary
infinitesimal site at a finite coefficient level.
No weak torsor on a nonproper intermediate $Y_a$ is
constructed or needed.

We also obtain full faithfulness of ordinary restriction
from $X$ to $U$ at every $n$. Factor that restriction
through the codimension-two equivalences of
\eqref{eq-wf-snc-center-filtration}, followed by the
smooth-divisor full faithfulness from $Y_0$ to $U$ in
Lemma~\ref{lem-wf-smooth-divisor-full-faithfulness}.
Consequently any two ordinary extensions with specified
identifications on $U$ have a unique isomorphism
preserving those identifications. This includes all
choices of the order of the centers, charts, lifts,
sections, and coefficient-level extensions.

The classes of the $T_n$ define an element of
\[
       \varprojlim_n H^1((X/W_n)_{\mathrm{inf}},\OO).
\]
Now apply properness of $X$ and
Theorem~\ref{thm-wf-proper-integral-comparison} to obtain
$\beta\in M(X)$ with $\rho_n(\beta)=[T_n]$ for all $n$.
Open compatibility gives
$\rho_n(j^*\beta)=\rho_n(\alpha)$ on $U$.
Lemma~\ref{lem-wf-curve-reduction-detection} gives
$j^*\beta=\alpha$, proving surjectivity.
Only this last step uses weak inverse-limit effectivity,
and its ambient scheme is the proper $X$.

For injectivity, let $\beta\in M(X)$ restrict to zero.
At every $n$, an isomorphism of $\rho_n(\beta)|_U$
with the trivial ordinary torsor extends uniquely over
$X$ by the full faithfulness just established.
Hence $\rho_n(\beta)=0$ for all $n$.
Lemma~\ref{lem-wf-curve-reduction-detection}, or the
proper comparison, gives $\beta=0$.
Restriction is $W$-linear by definition. Its inverse
is canonical because restriction is now bijective.

The argument includes $p=2$ and nonrational strata.
Disconnected boundary causes no change. In dimension
zero the boundary is empty; in dimension one the
pairwise-intersection list is empty. All lifts used
above are local coordinate lifts, so no global lift
of $X$, its components, or the pair has been assumed.
Finally, assigning positive multiplicities to the same
reduced support does not change $U$ or the restriction map.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor-wf-snc-integral-image}]
The coefficient injections of
Theorem~\ref{thm-wf-integral-rational-injection} and the
rigid comparison of Theorem~\ref{thm-wf-nolift} commute
with Zariski open restriction. Their square for $X,U$
therefore commutes. Surjectivity of integral restriction
gives precisely the stated equality of images.
It requires no injectivity or surjectivity of the full
rigid restriction map.

When $k$ is algebraically closed and $X$ has a smooth
proper $W$-lift, the second isomorphism of
Theorem~\ref{thm-wf-proper-integral-comparison} identifies
$M(X)$ with the constant-coefficient \'etale inverse
limit on the proper $X$. Composing with restriction
gives the stated formula for $M(U)$.
The stated comparison uses both additional hypotheses; no ordinary
infinitesimal--\'etale comparison on nonproper $U$
is invoked.
\end{proof}

\begin{proof}[The smooth-boundary special case]
A smooth effective Cartier divisor over a perfect field
has disjoint smooth irreducible components. Around each
point its local equation is part of an \'etale coordinate
system. It is therefore a strict normal-crossings divisor
with at most one local component.
Corollaries~\ref{cor-wf-smooth-divisor-restriction}
and~\ref{cor-wf-smooth-divisor-integral-image} follow from
Theorem~\ref{thm-wf-snc-boundary-restriction} and
Corollary~\ref{cor-wf-snc-integral-image}.
\end{proof}

The preceding ordinary argument concerns strict
normal-crossings support and integral first cohomology.
It adds no identification of the proper integral image,
no extension of arbitrary ordinary classes across a
divisor, and no nonproper weak inverse-limit comparison.
\subsection{A direct proof through rigid residues}
\label{subsec-wf-rigid-residue-proof}

The preceding proof extends ordinary torsors at every finite
coefficient level. For strict normal crossings, a second proof
extends a rational class first and then proves that its local
integral structures extend. This proof works on every smooth
separated finite-type ambient scheme. It uses the evaluated Taylor
normalization of Proposition~\ref{prop-wf-smooth-rational} and
Theorem~\ref{thm-wf-nolift}, together with
Theorem~\ref{thm-wf-integral-rational-injection}. It needs no
integral finiteness or proper effectivity statement.

\begin{lemma}[All-orders regularity along a boundary]
\label{lem-wf-snc-pole-regularity}
Let $B$ be a smooth dagger chart of a lifted strict
normal-crossings pair, let $t=t_1\cdots t_s$ be the product
of its normal coordinates, and put
$C=B\langle t^{-1}\rangle^\dagger$. Write $D_\nu$ for the
coordinate Hasse operators. If $b\in C$ and $q\geq1$ satisfy
\[
                 D_\nu b\in B+p^qC\qquad(\nu\ne0),
\]
then $b\in B+p^qC$. Moreover
$B/p^nB\hookrightarrow C/p^nC$ for every $n$, and
$B[1/p]\cap C=B$ inside $C[1/p]$.
\end{lemma}
\begin{proof}
The normal product $t$ is a non-zero-divisor on the smooth
reduced ring $B/pB$. Induction on $n$ proves the asserted
injection and $p$-saturation; the intersection follows by
clearing a denominator. For the first assertion when $q=1$,
work at a generic point of a boundary component. Formal
\'etaleness supplies the transverse Laurent expansion used
in Section~\ref{sec-wf-smooth-divisor-restriction}. The
negative part of $b\bmod p$ is finite. If its largest pole
has order $m>0$, choose $p^r>m$. Then
\[
 \binom{-m}{p^r}=(-1)^{p^r}\binom{m+p^r-1}{p^r}
                         \not\equiv0\pmod p.
\]
Indeed the $p^r$ digit of $m+p^r-1$ is one and all its
higher digits are zero, so the assertion follows directly
from the coefficient of $T^{p^r}$ in
$(1+T)^{m+p^r-1}$ modulo $p$. The Hasse derivative of this
order has a nonzero pole of order $m+p^r$, to which no
smaller pole contributes. This contradicts regularity of
that derivative. There is thus no pole at any boundary
component. Normality of $B/pB$ makes $b\bmod p$ regular,
since localization at $t$ allows poles only along those
components.

For $q>1$, subtract a regular lift and write the difference
as $p b_1$. The Hasse operators preserve $B$. If
$pD_\nu b_1=a+p^q c$ with $a\in B$, then
$a\in B\cap pC=pB$. Division by $p$ and induction give
$b_1\in B+p^{q-1}C$, proving the assertion. The same
saturation argument applies to every finite free
ordinary principal-parts module over $B$.
\end{proof}

\begin{proof}[The strict normal-crossings case of Theorem~\ref{thm-wf-snc-boundary-restriction}]
Assume that $D$ has strict normal crossings; $X$ need not be proper.
The empty boundary gives the identity. Let an integral
weak-site torsor on $U=X\setminus D$ be given. Near a
generic point of a boundary component choose a local
smooth lift of the pair with normal coordinate $t$.
The formal \'etale transverse expansion has coefficient
ring $R$, flat and $p$-adically separated, and completed
normal ring $R[[t]]$. On the punctured chart it permits
an infinite negative Laurent tail tending to zero
$p$-adically; at every finite coefficient level its
negative part is finite.

Write the normal part of the rational one-form of the
torsor as $\sum_j a_jt^jdt$. Its normalized Taylor
primitive has coefficient
\[
                    (-1)^{m-1}\frac{a_{-1}}m
\]
at $t^{-m}\delta^m$. Only the exponent $j=-1$
contributes there. A Laurent coboundary has zero
coefficient at this same position. The integral torsor
has integral coefficients on every finite ordinary
diagonal, so taking $m=p^r$ for all $r$ gives
$a_{-1}\in\bigcap_r p^rR=0$. Every local residue
therefore vanishes. No coefficient field for the
divisor's function field has been assumed.

Apply the localization sequence for rigid cohomology
with supports. The precise inputs are
\citet[\S2.3, (2.3.1), Proposition~2.5, Theorems~3.8
and~4.2, \S\S5.2--5.4, and Corollaries~5.6--5.7]{Berthelot}. Divisor supports
have no cohomology below degree two. Removing the
pairwise intersections of components preserves their
degree-two support group, since the removed locus has
codimension at least two and its support cohomology
vanishes below degree four. On the remaining disjoint
smooth components, use the local lifted Gysin
description. It detects degree-two support classes
by the Laurent residue. Such a class is detected on
an affine cover by the low-degree \v{C}ech sequence,
because the lower local support groups vanish.
The residues just computed therefore kill the
localization boundary. There is a unique class
$\beta\in H^1_{\mathrm{rig}}(X/K)$ restricting to
the given rational class on $U$. This argument uses
local lifts of the pair and local Gysin maps; it
does not require a global lifted pair or a globally
descended Gysin construction.

Realize $\beta$ as a rational weak-site torsor by
Theorem~\ref{thm-wf-nolift}. On a smooth dagger chart
$B$ of the pair choose a section of this torsor; on
$C=B\langle t^{-1}\rangle^\dagger$ choose a section
of the given integral torsor. Fix a rational
identification of the two torsors over $U$ and write
its local function as $\phi\in C[1/p]$. If
$a_\nu\in B[1/p]$ and $c_\nu\in C$ are their
Taylor cocycle coefficients, consistent choices of
sign give
\[
                    D_\nu\phi=c_\nu-a_\nu
                    \qquad(\nu\ne0).
\]
Choose $q$ with $b=p^q\phi\in C$. Then
$p^qa_\nu\in C\cap B[1/p]=B$, so
$D_\nu b\in B+p^qC$.
Lemma~\ref{lem-wf-snc-pole-regularity} gives
$\phi=u+v$ with $u\in B[1/p]$ and $v\in C$;
when $q=0$ take $u=0$. Change the rational section
by $u$ with the corresponding sign. Its identification
on $C$ is now integral. Consequently every adjusted
Taylor coefficient on $B$ becomes integral on $C$.
The saturation in
Lemma~\ref{lem-wf-snc-pole-regularity} makes all these
coefficients integral on $B$.

For any allowed test $T$ with a pair of maps from
$B$, the adjusted rational torsor has a value in
$T[1/p]$. The evaluated Taylor normalization
identifies its completion with the series of the
integral coefficients just found. If every product
of $N$ coordinate differences lies in $pT$, its
terms of order $m$ lie in
$p^{\lfloor m/N\rfloor}T$. The series thus converges
integrally in $\widehat T$. By
Lemma~\ref{lem-wf-integral-intersection}, the original
value belongs to $T$. This proves integrality on
all singular and nonreduced allowed tests. The
identities follow from the rational identities and
$W$-flatness.

Finally consider two different lifted charts. On
a sufficiently small common open choose a smooth
dagger lift $D_0$ and maps $s_i:B_i\to D_0$.
Their rational transition at $(s_1,s_2)$ is a
function in $D_0[1/p]$. It is integral after
localization away from the boundary, because both
local identifications agree with the given torsor
on $U$. Saturation on the smooth common chart
makes this function integral in $D_0$. For an
arbitrary test $T$ with given maps $a_i:B_i\to T$,
choose locally a map $b:D_0\to T$. The mixed
transition equals the pullback of the transition
at $(s_1,s_2)$ plus the two same-chart cocycle
corrections comparing $a_i$ with $bs_i$. Every
term is integral by the preceding paragraph.
Naturality and the triple identity glue the
integral torsors. Their restriction is the original
torsor on $U$, proving surjectivity. Injectivity
follows from Theorem~\ref{thm-wf-integral-rational-injection}
and the rational restriction injection in the
localization sequence. Positive multiplicities
do not change the complement.
\end{proof}

\subsection{Local extension and unique gluing}
\label{subsec-wf-boundary-local-gluing}

There is also a local assembly of the residue argument. It extends
one smooth divisor at a time and glues the resulting integral
torsors directly. The following full-faithfulness statement supplies
the specified overlap isomorphisms.

\begin{lemma}[Full faithfulness on a dense open]
\label{lem-wf-dense-open-full-faithfulness}
Let $S$ be a smooth separated finite-type $k$-scheme and
$T\subset S$ a dense open meeting every connected component.
Restriction from additive $\OO$-torsors on $\CC_S$ to those on
$\CC_T$ is fully faithful: every specified isomorphism between
the restrictions of two torsors extends uniquely over $S$.
\end{lemma}
\begin{proof}
Put $Z=S\setminus T$. On a smooth affine chart, support
cohomology in degrees zero and one vanishes for an integral
closed support of positive codimension by
\citet[Corollary~5.7(i), p.~40]{Berthelot}.
For a general closed support, discard its nilpotent structure
and induct on its finitely many irreducible components.
The nested-support exact sequence of
\citet[Proposition~2.5, p.~19]{Berthelot}, applied to one
component and the union, reduces both degrees to that
component and to the remaining components in its complement.
They all have positive codimension. Finite-open-cover descent
for support cohomology then gives the same vanishing on $S$:
the local groups in degrees zero and one are the only terms
that could contribute to total degree one. This is the
\v{C}ech descent of
\citet[\S2.1.8, pp.~54--55]{BerthelotRigideI}, applied to
the localization complexes. The localization sequence
\cite[\S2.3, (2.3.1)]{Berthelot} therefore makes
$H^1_{\mathrm{rig}}(S/K)\to H^1_{\mathrm{rig}}(T/K)$ injective.
Theorem~\ref{thm-wf-integral-rational-injection} gives the
same injection for integral weak-site classes.

The same theorem identifies the integral degree-zero groups
with products of Witt rings of the component constant fields.
A nonempty open of a smooth integral component has the same
function field and hence the same constant field. Thus
$H^0(\CC_S,\OO)\to H^0(\CC_T,\OO)$ is an isomorphism.
If two torsors have a specified isomorphism on $T$, their
classes agree on $S$ by the injection just proved, so some
isomorphism over $S$ exists. On $T$ it differs from the
specified one by a global section of $\OO$. Lift that
section uniquely from $T$ to $S$ and adjust the isomorphism.
The same degree-zero isomorphism proves uniqueness.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm-wf-snc-boundary-restriction} by local extension]
First consider a single coordinate divisor on a small affine
chart $V$. Choose its smooth algebraic lift and let $B$ be
the weak completion, $t$ the normal coordinate and
$C=B\langle t^{-1}\rangle^\dagger$. For an integral torsor
on $V\setminus V(t)$, the normal Taylor calculation of
Section~\ref{subsec-wf-rigid-residue-proof} makes its local
rigid residue zero. The chosen lifted pair meets the hypotheses
of \citet[Theorem~3.8, pp.~22--23]{Berthelot}; its localization
sequence therefore gives a rational class on $V$ extending
that torsor's rational class. Theorem~\ref{thm-wf-nolift}
realizes it as a rational weak-site torsor.

Choose frames on $B$ and $C$, and write their rational
identification as $\phi\in C[1/p]$. With consistent signs,
their Taylor coefficients satisfy
$D_\nu\phi=c_\nu-a_\nu$, where $c_\nu\in C$ and
$a_\nu\in B[1/p]$. Choose $q\geq1$ with $b=p^q\phi\in C$.
Then $p^qa_\nu\in C\cap B[1/p]=B$ for every $\nu\ne0$,
so Lemma~\ref{lem-wf-snc-pole-regularity} gives
$b=a+p^qv$, with $a\in B$ and $v\in C$.
Changing the rational frame by $a/p^q$ makes its identification
on $C$ integral. Saturation makes every adjusted Taylor
coefficient integral on $B$. The all-test construction in
Section~\ref{subsec-wf-rigid-residue-proof}, using
Lemma~\ref{lem-wf-integral-intersection}, now gives an integral
torsor on the whole site $\CC_V$, with its specified integral
identification with the original torsor on the complement.
It includes singular and nonreduced tests, their morphisms,
and all transition identities.

Now let $E$ be one smooth effective Cartier divisor in any
smooth separated finite-type scheme $Y$. Cover $Y$ by the small
coordinate charts just used, together with charts disjoint from
$E$. The local extensions have specified identifications on
$Y\setminus E$. On each overlap they give an isomorphism over
that dense complement; Lemma~\ref{lem-wf-dense-open-full-faithfulness}
extends it uniquely. On triple overlaps the identity holds by
the same uniqueness. Zariski descent on $\CC_Y$ glues the torsors:
a base-open cover lifts to a cover of every weak test, since
its special quotient has nilpotent kernel and hence the same
underlying topological space. Refinement by affine dagger
localizations checks every object and every morphism.
This proves surjectivity for one smooth divisor; the same lemma
gives injectivity and uniqueness of all specified identifications.

For the general divisor in the theorem, list its smooth components
as $D_1,\ldots,D_s$ and put
\[
 X_0=X,\qquad
 X_j=X\setminus(D_1\cup\cdots\cup D_j)\quad(1\leq j\leq s).
\]
The restriction $D_j\cap X_{j-1}$ is a smooth effective Cartier
divisor on the smooth scheme $X_{j-1}$, possibly empty.
The single-divisor result gives an equivalence of integral
torsor groupoids from $X_{j-1}$ to $X_j$. Composing these
equivalences proves the claimed isomorphism from $X$ to $U$.
Intersections need not be transverse: only the smoothness of
each remaining divisor in its current open ambient scheme is
used. Restriction is $W$-linear, and its inverse is canonical.
Empty boundaries give the identity, disconnected schemes are
included, and positive multiplicities do not change the complement.
\end{proof}

\subsection{Open curves and their integral image}
\label{sec-wf-curve-integral-extension}

The curve theorem is a direct consequence of the smooth-divisor
special case, and includes every nonrational puncture.
Its explicit examples include nonrational missing points.

\begin{proof}[Proof of Corollary~\ref{cor-wf-curve-compactification}]
The complement $D=C\setminus U$, endowed with its reduced
structure, is a finite set of closed points. Since $C$ is
smooth, each point is locally cut out by a uniformizer and
has multiplicity one in this effective Cartier divisor.
Its residue field is a finite separable extension of the
perfect field $k$. Thus $D$ is smooth over $k$, including
when several points or nonrational points are removed.
Apply Corollary~\ref{cor-wf-smooth-divisor-restriction} with
$X=C$. If the complement is empty, the map is the identity.
No global lift of $C$ or its points has been assumed.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor-wf-curve-integral-image}]
The integral-image equality and qualified \'etale formula
are the specializations of
Corollary~\ref{cor-wf-smooth-divisor-integral-image} to $C$.
For $C=\mathbb P^1_k$, Proposition
\ref{prop-wf-projective-line-partial} gives
$H^1(\CC_C,\OO[1/p])=0$.
The integral coefficient injection gives $M(C)=0$;
restriction then gives $M(U)=0$ for every nonempty open.

For example, one may remove a closed point defined by an
irreducible separable polynomial of degree greater than
one, or any finite collection of such points. At a point
$d$, the coefficient completion in the proof is
$W(k(d))$: at each level nilpotent invariance identifies
the \'etale lift of $k(d)$ with $W_n(k(d))$.
Those coefficients were used for principal-part algebra,
without replacing the ground field of the weak site.
The argument therefore needs no rationality assumption.
\end{proof}

The restriction theorem does not change the unresolved
projective-line rational second-cohomology kernel in
Proposition~\ref{prop-wf-projective-line-partial}.
The same-site coefficient map in
Corollary~\ref{cor-wf-coefficient-limit-cokernel} also retains
its possible nonzero $T_pH^2$ cokernel. The boundary extension
starts with an actual integral weak torsor, whose negative
coefficients satisfy a positive linear growth bound.
It does not extend an arbitrary element of either
nonproper finite-coefficient inverse limit.

\section{Scope and remaining questions}

The affine and proper examples settle Grothendieck's two tests for Definition~\ref{def-wf-site} with integral structural coefficients, including the interpretation obtained by tensoring cohomology with $K$.

Proposition~\ref{prop-wf-projective-line-partial} gives a nonzero logarithmic subspace in rational second cohomology of the projective line and identifies its exact cokernel. The vanishing of that cokernel is not proved. More generally, a rational comparison in degrees at least two remains open for this exact site: the degree-one detector does not prove higher acyclicity of the multiple-lift sheaves in its descent resolution. The divisible torsion of Theorem~\ref{thm-wf-affine-second-torsion} vanishes after tensoring with $K$ and supplies no nonzero rational class.

For every smooth separated finite-type scheme,
Theorem~\ref{thm-wf-general-integral-finiteness} proves that integral
first cohomology is finite free, while its precise image inside
rigid cohomology remains open in general.
For complements of effective Cartier divisors with smooth reduced
components, Theorem~\ref{thm-wf-snc-boundary-restriction} and
Corollary~\ref{cor-wf-snc-integral-image} identify that image with
the restriction of the ambient integral image; they add no further
identification of the integral image of a proper scheme.
The boundary theorem asserts no extension across a singular
irreducible component, no descent from a merely \'etale-local
normal-crossings presentation, and no higher-degree comparison.
Corollary~\ref{cor-wf-coefficient-limit-cokernel} identifies the
same-site finite-coefficient cokernel with $T_pH^2(\CC_X,\OO)$;
this Tate module need not vanish. Properness is used for the
crystalline integral target and for the ordinary-infinitesimal
isomorphism, since the nonproper crystalline target need not
be finite.

\section*{Authorship and license}

GPT-6 Astra (OpenAI), ChatGPT Pro mode, found and proved the results and wrote the paper in November and December 2026. Claude Opus~5.5 (Anthropic) at effort max followed the proofs, checked the explicit calculations with a program of its own, and wrote the sentence on flatness after Definition~\ref{def-wf-site} and the comparison with the edged crystalline sites of \citet{EdgedCrystalline}. The records of these checks are in the \href{\workbenchurl}{workbench}; their index is at \url{\recordurl}. No human has checked this paper, and none of it is formalized. To the extent that rights exist in it, they are dedicated to the public domain under \href{https://creativecommons.org/publicdomain/zero/1.0/}{CC0~1.0 Universal}.

\end{document}